\documentclass[11pt,a4paper,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{enumitem}
\usepackage{array}
\usepackage[expansion=false]{microtype}
\usepackage{xcolor}
\usepackage{tikz}
\definecolor{OIorange}{HTML}{E69F00}
\definecolor{OIskyblue}{HTML}{56B4E9}
\definecolor{OIbluishgreen}{HTML}{009E73}
\definecolor{OIyellow}{HTML}{F0E442}
\definecolor{OIblue}{HTML}{0072B2}
\definecolor{OIvermilion}{HTML}{D55E00}
\definecolor{OIreddishpurple}{HTML}{CC79A7}
\definecolor{OIblack}{HTML}{000000}
\tikzset{dashdot/.style={dash pattern=on 6pt off 2pt on 1pt off 2pt}}
\usepackage[colorlinks=true,linkcolor=blue!60!black,citecolor=blue!60!black,urlcolor=blue!60!black]{hyperref}

\numberwithin{equation}{section}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\let\ge\geqslant
\let\le\leqslant
\newcommand{\R}{\mathbb{R}}
\newcommand{\dd}{\,\mathrm{d}}
\newcommand{\dv}{\operatorname{div}}
\newcommand{\curl}{\operatorname{curl}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\Dt}{D_t}
\newcommand{\bpd}{\bar{\partial}}
\newcommand{\goodD}{\mathscr{D}}
\newcommand{\En}{\mathscr{E}}
\newcommand{\Diff}{\mathscr{D}_{\mathrm{diff}}}
\newcommand{\Hs}{\mathcal{H}}
\newcommand{\Lgp}{\mathcal{L}_{\mathrm{GP}}}
\newcommand{\Laniso}{L_\nu^{\mathrm{aniso}}}
\newcommand{\norm}[1]{\left\lVert #1 \right\rVert}
\newcommand{\abs}[1]{\left\lvert #1 \right\rvert}

\allowdisplaybreaks[3]
\title[3D Physical-Vacuum Compressible Ideal MHD]{Local Hadamard well-posedness and a continuation criterion for 3D physical-vacuum compressible ideal MHD in Eulerian coordinates}

\author[C. Hao]{Chengchun Hao}
\address{State Key Laboratory of Mathematical Sciences, Academy of Mathematics and Systems Science, Chinese Academy of Sciences, Beijing 100190, China}
\address{School of Mathematical Sciences, University of Chinese Academy of Sciences, Beijing 100049, China}
\email{hcc@amss.ac.cn}
\date{}

\begin{document}
	
	\begin{abstract}
		We prove local Hadamard well-posedness for three-dimensional
		compressible ideal MHD with a physical vacuum boundary on bounded
		moving domains. For $p'(\rho)=\kappa\rho^\kappa$ ($\kappa>0$) with
		density $\rho$, velocity $v$, and magnetic field $B$, set
		$m=1/\kappa$, $r=\rho^\kappa$, and $B=\sqrt{\rho}\,r b$.
		In instantaneous enthalpy coordinates, the height, velocity, and
		normalized field $b$ have weighted Sobolev regularity of integer
		order $N>m+4$. The initial field $B$ is divergence-free, with no
		separate order-$N$ bound on $\dv b$.
		A good unknown for the physical magnetic field yields energy
		estimates before imposing the divergence constraint. Relative
		energy identifies local limits on physical overlaps and gives
		order-zero Lipschitz stability in common enthalpy charts. We also
		prove order-$N$ continuous dependence and a continuation criterion
		in a uniformly admissible atlas.
		For smooth $b$ with nonzero tangential trace somewhere on the
		interface, $\rho^{-1/2}\curl B$ is bounded precisely when $a\ge1$
		in $B=\sqrt{\rho}\,r^a b$ ($a\ge0$). Constrained linearized tests
		and a solid-torus example show that $(\curl v,\curl b)$ alone
		admits no homogeneous estimate. Finally, the strict inequality
		$N>m+4$ is necessary to control $\|b\|_\infty$ by the weighted
		embedding, even for solenoidal physical fields.
	\end{abstract}
	
	\maketitle
	
	\tableofcontents
	
	\section{Introduction}\label{sec:intro}
	
	Compressible ideal magnetohydrodynamics (MHD) describes the motion of an
	inviscid, perfectly conducting, barotropic fluid coupled to a magnetic
	field. The unknowns are the density, the velocity, and the magnetic
	field; the equations are the continuity equation, the momentum balance
	with the Lorentz force, the magnetic induction equation, and the
	divergence-free constraint. The field is frozen into the fluid, the
	Lorentz force splits into a magnetic pressure and a magnetic tension
	along the field lines, and the system governs conducting plasmas in
	astrophysics and in the laboratory, including gaseous stars, stellar
	atmospheres, and magnetically confined plasmas in a bounded region
	surrounded by vacuum.
	
	At a vacuum interface the density and the pressure vanish, and with
	them the sound speed. The interface is a physical vacuum boundary when
	the enthalpy vanishes linearly in the distance to the boundary: the
	normal derivative of the enthalpy stays bounded away from zero, the
	boundary accelerates with finite nondegenerate normal acceleration, and
	the sound speed vanishes like the square root of the distance. This is
	the nondegeneracy condition satisfied by the free boundary of a gaseous
	star. We study an interface with a field-free exterior and impose
	zero magnetic trace on the fluid side. The induction equation
	propagates that trace for smooth flows. The relative rates at which
	the density and the magnetic field vanish matter for stability:
	in the regime studied here the Alfv\'en speed decays
	faster than the sound speed, so the magnetic field is subdominant at
	the interface at leading order while remaining of full strength in the
	interior.
	
	The vanishing coefficients make the boundary characteristic.
	The normalized divergence constraint loses the coefficient of
	its derivative term at the interface but still determines the
	normal trace of the normalized field in our energy class.
	The vorticity and the curl of the normalized field also couple to
	the compressive variables, so the two curls need not remain zero
	even when both vanish initially. The resulting system is a basic
	free-boundary
	problem for a quasilinear hyperbolic system with characteristic
	boundary and degenerate coefficients. This paper studies the
	initial-boundary value problem for the three-dimensional compressible
	ideal MHD system \eqref{eq:mhd-orig} in a bounded moving domain with a
	physical vacuum boundary, where both the density and the magnetic field
	vanish at the interface.
	
	\subsection{The physical-vacuum compressible ideal MHD system}
	A barotropic magnetized gas occupies a bounded moving domain
	$\Omega_t\subset\R^3$ with boundary $\Gamma_t=\partial\Omega_t$.
	The compressible ideal MHD equations are
	\begin{equation}\label{eq:mhd-orig}
		\begin{cases}
			\Dt \rho + \rho \dv v = 0 & \text{in } \Omega_t,\\
			\rho \Dt v + \nabla p(\rho) = (\curl B) \times B & \text{in } \Omega_t,\\
			\Dt B + (\dv v) B - (B \cdot \nabla) v = 0 & \text{in } \Omega_t,\\
			\dv B = 0 & \text{in } \Omega_t,\\
			\rho = 0, \qquad B = 0 & \text{on } \Gamma_t,\\
			\mathcal{V}(\Gamma_t) = v \cdot n & \text{on } \Gamma_t,
		\end{cases}
	\end{equation}
	where $\Dt := \partial_t + v \cdot \nabla$ denotes the material derivative, $\rho \ge 0$ is the density, $p=p(\rho)$ is the pressure, $v : \Omega_t \to \R^3$ is the velocity, $B : \Omega_t \to \R^3$ is the magnetic field, $n$ is the outward unit normal to $\Gamma_t$, and $\mathcal{V}(\Gamma_t)$ is the normal velocity of the moving boundary. We assume the polytropic equation of state with adiabatic exponent
	$\gamma>1$:
	\begin{equation}\label{eq:eos}
		p(\rho) = \frac{\kappa}{\kappa + 1} \rho^{\kappa + 1}, \qquad \kappa := \gamma - 1 > 0, \qquad m := \frac{1}{\kappa} > 0.
	\end{equation}
	Define the rescaled enthalpy and the sound speed $c_s$ by
	\begin{equation}\label{eq:r-def}
		r := \rho^\kappa, \qquad \rho = r^m, \qquad c_s^2 = p'(\rho) = \kappa r.
	\end{equation}
	The \emph{physical vacuum} condition asserts that $\nabla r$ does not vanish at the free boundary $\Gamma_t$: there exists a constant $c_0 > 0$ such that
	\begin{equation}\label{eq:pv}
		r > 0 \quad \text{in } \Omega_t, \qquad r = 0 \quad \text{and} \quad \abs{\nabla r} \ge c_0 \quad \text{on } \Gamma_t,
	\end{equation}
	so that $r(t,x)\asymp\dist(x,\Gamma_t)$ and
	$\rho(t,x)\asymp\dist(x,\Gamma_t)^{1/(\gamma-1)}$ near $\Gamma_t$.
	Here $\dist(x,\Gamma_t)$ is the Euclidean distance to $\Gamma_t$; for nonnegative quantities $A,B$, $A\asymp B$ means $cA\le B\le CA$, $A\lesssim B$ means $A\le CB$, and $A\gtrsim B$ means $A\ge C^{-1}B$ for constants $C,c>0$; a subscript records additional dependence of the constants.
	For the scaling used here, bounded $b$, $r\nabla b$ and $\nabla r$
	imply that the Lorentz acceleration $\mathcal L(r,b)$ defined in \eqref{eq:L-def} satisfies $|\mathcal L(r,b)|\lesssim r$. These
	bounds hold for the solutions of Theorem~\ref{thm:lwp}. The boundary
	acceleration is therefore $-\nabla r$.
	
	\subsection{Polynomial magnetic rescaling and unconstrained Godunov--Powell formulation}
	Introduce the magnetic scaling exponent $\alpha_0$ and the normalized
	magnetic field $b$ by
	\begin{equation}\label{eq:alpha0-def}
		\alpha_0 := \frac{m}{2} + 1 = \frac{1}{2\kappa} + 1 > 1, \qquad B = r^{\alpha_0} b = \rho^{1/2} r b.
	\end{equation}
	Since $2\alpha_0=m+2$, the squared Alfv\'en speed satisfies
	\[
	\frac{|B|^2}{\rho}=r^2|b|^2,\qquad
	\frac{|B|^2}{\rho c_s^2}=\kappa^{-1} r |b|^2 .
	\]
	Thus for bounded $b$ the ratio of the Alfv\'en speed to the
	sound speed tends to zero at the boundary.
	For smooth $b$ with a nonzero tangential trace at a boundary point, the
	general ansatz $B=\rho^{1/2}r^a b$ with $a\ge0$ gives
	$\rho^{-1/2}\curl B=(\frac m2+a)r^{a-1}(\nabla r\times b)+r^a\curl b$,
	which stays bounded at the interface exactly when $a\ge1$. Thus $a=1$ is the smallest exponent for this coefficient
	bound in the stated trace class.
	
	Since $p(\rho) = \frac{\kappa}{\kappa+1} r^{(\kappa+1)/\kappa}$ gives $\rho^{-1}\nabla p(\rho) = \nabla r$, substituting \eqref{eq:r-def} and \eqref{eq:alpha0-def} into \eqref{eq:mhd-orig} (see Lemma~\ref{lem:pullback}) yields the enthalpy-rescaled ideal MHD system
	\begin{equation}\label{eq:mhd-b}
		\begin{cases}
			\Dt r + \kappa r \dv v = 0 & \text{in } \Omega_t,\\
			\Dt v + \nabla r = \mathcal{L}(r, b) & \text{in } \Omega_t,\\
			\Dt b + \left(\frac{1}{2} - \kappa\right)(\dv v) b - (b \cdot \nabla) v = 0 & \text{in } \Omega_t,\\
			r \dv b + \alpha_0 (b \cdot \nabla r) = 0 & \text{in } \Omega_t,
		\end{cases}
	\end{equation}
	where the Lorentz acceleration under the constraint is
	\begin{equation}\label{eq:L-def}
		\mathcal{L}(r, b) := r^2\!\left((b \cdot \nabla) b - \frac{1}{2}\nabla\abs{b}^2 - (\dv b) b\right) - \alpha_0 r \abs{b}^2 \nabla r.
	\end{equation}
	We also use the Godunov--Powell form \cite{Go72,Po99} of the Lorentz
	acceleration. Retaining the material induction equation, we write the
	acceleration for arbitrary magnetic fields as
	\begin{equation}\label{eq:Lgp-def}
		\Lgp(r, b) := \frac{1}{\rho}(\curl B) \times B = r^2\!\left((b \cdot \nabla) b - \frac{1}{2}\nabla\abs{b}^2\right) - \alpha_0 r \abs{b}^2 \nabla r + \alpha_0 r (b \cdot \nabla r) b.
	\end{equation}
	Whenever $\dv B = 0$ (equivalently $r\dv b + \alpha_0 b\cdot\nabla r = 0$), we have $\Lgp(r,b) = \mathcal{L}(r,b)$. Moreover, the induction equation satisfies
	\begin{equation}\label{eq:ind-div-transport}
		\Dt B + (\dv v) B - (B \cdot \nabla) v = \partial_t B + \curl(B \times v) + (\dv B) v = 0,
	\end{equation}
	so the divergence $q=\dv B$ of the physical field satisfies $\partial_t q+\dv(vq)=0$ in the fluid.
	The same identity holds after zero extension of $B$
	(Section~\ref{subsec:physical-I}).
	
	\emph{Magnetic trace and the vanishing rate.}
	For the choice \eqref{eq:alpha0-def}, bounded $b$ gives
	$|B|=O(\dist(x,\Gamma_t)^{\alpha_0})$. The corresponding lower
	bound holds locally where $|b|$ has a strictly positive trace
	and $b$ is continuous. The data class also includes magnetic
	fields supported away from the boundary.
	
	To separate magnetic tension from magnetic pressure, consider
	$B=r^\alpha b$ with $\alpha=m/2+a$, $a\ge0$. For smooth $r,b$
	the constraint reads $\alpha b\cdot\nabla r=-r\dv b$. Hence
	\begin{align*}
		\rho^{-1}(B\cdot\nabla)B
		&=r^{2a}\big((b\cdot\nabla)b-(\dv b)b\big),\\
		-\tfrac1{2\rho}\nabla |B|^2
		&=-\alpha r^{2a-1}|b|^2\nabla r-\tfrac12 r^{2a}\nabla|b|^2 .
	\end{align*}
	The leading power $r^{2a-1}$ occurs in the magnetic pressure
	gradient. The squared Alfv\'en speed is $r^{2a}|b|^2$.
	The stronger requirement $a\ge1$ comes from the weighted curl
	in the linearized energy under the positive trace condition on $|b|$.
	This statement concerns that coefficient and leaves open the
	possibility of other estimates at slower decay rates.
	
	For $\alpha=\alpha_0$ the constraint becomes characteristic at
	the face. In the fixed orthonormal frame $(x',x_3)$ of a boundary chart, write $y_3=r(t,x',x_3)$ and let $x_3=\psi(t,x',y_3)$ be its inverse, $J_\psi=-\partial_{y_3}\psi$, $b'$ the tangential part of $b$, and $\bpd$ the tangential gradient. Then
	\[
	b\cdot\nabla r=J_\psi^{-1}(b'\cdot\bpd\psi-b^3)
	=-(r/\alpha_0)\dv b .
	\]
	Here $b^3$ is the component along the fixed vertical axis.
	At the regularity of Theorem~\ref{thm:lwp}, $r\dv b$ has zero
	trace by approximation and weighted embedding, as proved in
	Section~\ref{subsec:physical-I}. Thus $b\cdot\nabla r=0$ at the
	face is a consequence of the constraint, with no independent
	condition on the tangential trace.
	
	\subsection{Scale invariance}
	The system \eqref{eq:mhd-b}--\eqref{eq:Lgp-def} is invariant under the physical-vacuum scaling
	\begin{equation}\label{eq:scaling}
		(r, v, b)(t, x) \longmapsto \big(\lambda^{-1} r(\lambda^{1/2} t, \lambda x), \; \lambda^{-1/2} v(\lambda^{1/2} t, \lambda x), \; \lambda^{1/2} b(\lambda^{1/2} t, \lambda x)\big), \qquad \lambda > 0,
	\end{equation}
	under which $\partial_t \sim \lambda^{1/2}$, $\nabla \sim \lambda$, and $\rho = r^m \sim \lambda^{-m}$. In this scaling, all three physical zero-order energy densities share the exact same weight:
	\begin{equation*}
		r^{m-1} \abs{r}^2 \sim r^m \abs{v}^2 \sim r^{m+2} \abs{b}^2 \sim \lambda^{-(m+1)}.
	\end{equation*}
	
	\subsection{Relation to earlier results}\label{subsec:comparison}
	
	\emph{Physical vacuum and free boundaries.}
	Coutand and Shkoller \cite{CS11,CS12} and Jang and Masmoudi
	\cite{JM09,JM15} developed Lagrangian theories for the
	physical-vacuum Euler equations. In Eulerian variables Ifrim and
	Tataru \cite{IT24} proved low-regularity well-posedness and a
	continuation criterion, using frequency envelopes to obtain strong
	convergence. Liu and Luo \cite{LL24} treated the full Euler system
	with entropy. For one-dimensional compressible inviscid MHD
	with a physical vacuum, Luo and Wang \cite{LW26} obtain local
	well-posedness by a Lagrangian parabolic approximation. In three
	dimensions the two curl equations are coupled even at the level of the
	constrained linearization, and the initial curls alone do not control
	their subsequent evolution; Section~\ref{sec:obstruction} constructs a
	nonlinear example on a solid torus and a local example inside a ball.
	
	The behavior at the interface also matters. The liquid estimates
	of Lindblad and Luo \cite{LL18} and the compressible ideal MHD
	free-boundary theory of Trakhinin and Wang \cite{TW21} concern
	positive boundary density. Current-vortex sheets \cite{Tr09}
	have fluid on both sides. For incompressible free boundaries, see
	Hao and Luo \cite{HL14}, Gu and Wang \cite{GW19} and Luo and Zhang
	\cite{LZ20} in ideal MHD, and Wang and Xin \cite{WX21} in the
	resistive case. Here both density and magnetic field vanish at
	the interface, with the relative rates fixed by \eqref{eq:alpha0-def}.
	
	\emph{Comparison at the initial time.}
	The closest result is the author's periodic slab theorem
	\cite[Theorem~1.2]{Hao26}. There the initial domain is
	$\mathbb T^2\times(-1,1)$, with $\mathbb T^2$ the two-dimensional torus, $\sigma_0=1-x_3^2$,
	$\rho_0=\sigma_0^m$ and $B_0=\sigma_0^{\alpha_0}\widetilde b_0$.
	Thus $r_0=\sigma_0$ and $b_0=\widetilde b_0$ in our normalization.
	Both problems impose $\dv B_0=0$. The slab also measures
	$q_0=\dv\widetilde b_0$ separately; the initial
	norms in \cite[eqs.~(1.37), (1.41)]{Hao26} are
	\[
	\|v_0\|_{\Hs^N_m}+\|\widetilde b_0\|_{\Hs^N_{m+2}}
	+\|q_0\|_{\Hs^N_{m+2}},
	\qquad N\ge 2\lceil m\rceil+11 ,
	\]
	where $\Hs^N_\nu$ is the anisotropic weighted Sobolev space defined in \eqref{eq:HN-def}, with weight $\sigma_0$. Near either face the substitution
	$z=\sigma_0$ has a smooth inverse with derivative bounded away
	from zero. In a $k$-th normal derivative the terms of lower order
	$\ell\le k$ have an extra factor $z^{(k-\ell)/2}$ in the weighted
	norm. Applying this argument in both directions and using ordinary
	Sobolev norms in the middle shows that the first two norms have
	the same derivative count and weights as our velocity and magnetic
	norms at that fixed initial profile.
	
	Theorem~\ref{thm:lwp} uses
	$N\ge\lfloor m\rfloor+5$ for these components and places the unknown
	boundary height in $\Hs^N_{m-1}$. It requires no order-$N$ bound on
	$\dv b_0$. For instance at $\gamma=5/3$ the two sufficient integer
	orders for the shared components are $6$ here and $15$ on the slab.
	Even at identical order the additional divergence assumption is
	substantive. Section~5.3 of \cite{Hao26} exhibits the distinction on
	the slab. Proposition~\ref{prop:div-data} localizes the example to
	any smooth boundary patch and proves the corresponding bound one
	order lower in the same weight.
	The vertical material label in \cite{Hao26} stays constant along
	particles, whereas $\Dt r=-\kappa r\dv v$ here, so the evolved
	energy topologies differ. Table~\ref{tab:comparison} summarizes the
	comparison. The preprint \cite{Hao26} (arXiv:2612.30144v1) was
	developed in parallel with the present work; the two share the
	magnetic rescaling $B=\rho^{1/2}rb$ and parts of the weighted energy
	method, while the slab geometry, the fixed material vertical label
	and the separate order-$N$ divergence assumption there differ from
	the instantaneous enthalpy coordinates, unknown bounded domains and
	constraint-free energy estimates used here.
	
	\begin{table}[ht]
		\centering
		\caption{Comparison of the periodic slab theory \cite{Hao26} with the present results.}
		\label{tab:comparison}
		\begin{tabular}{|>{\raggedright\arraybackslash}p{2.6cm}|>{\raggedright\arraybackslash}p{5.3cm}|>{\raggedright\arraybackslash}p{5.3cm}|}
			\hline
			& \textbf{Periodic slab \cite{Hao26}} & \textbf{This paper} \\
			\hline
			Geometry & flat slab $\mathbb T^2\times(-1,1)$, vacuum profile $\sigma_0=1-x_3^2$ with flat level sets & bounded moving domain, curved boundary, enthalpy charts \\
			\hline
			Unknowns & vertical material label constant along particles & boundary height $\psi$, velocity $v$ and rescaled field $b$ in enthalpy coordinates; $\Dt r=-\kappa r\,\dv v$ \\
			\hline
			Divergence & order-$N$ bound on $\|q_0\|_{\Hs^N_{m+2}}$ in addition to $\dv B_0=0$ & $\dv B_0=0$ in distributions, with no separate order-$N$ bound on $\dv b_0$ \\
			\hline
			Regularity & $N\ge 2\lceil m\rceil+11$ & $N\ge\lfloor m\rfloor+5$ \\
			\hline
			Method & total-pressure correction, transported normalized divergence, smoothing on the kinematic constraint & magnetic good unknown of \eqref{eq:good-unknowns}, estimates before the constraint \\
			\hline
			Relative energy & three-point extension matching two derivatives at a graph & reflection using the trace and one interior value, matching one derivative \\
			\hline
			Results & local well-posedness (Theorem 1.2 there) & local well-posedness, continuation criterion, weighted curl threshold under a trace hypothesis, non-closure of the curl pair, sharpness of the magnetic embedding threshold \\
			\hline
		\end{tabular}
	\end{table}
	
	\emph{Role of the divergence constraint.}
	The slab construction uses a total-pressure correction, a
	transported normalized divergence and smoothing on the kinematic
	constraint. Here the magnetic good unknown in \eqref{eq:good-unknowns}
	represents the physical magnetic variation in the energy.
	The estimate holds before imposing $\dv B=0$. Sections~\ref{sec:existence}
	and~\ref{sec:envelopes} use this freedom to regularize chart profiles
	independently, identify physical overlaps and propagate the constraint.
	
	Both arguments use two-sided relative energy. The three-point
	extension in \cite[Theorem~8.9 and eq.~(8.9)]{Hao26} matches two
	derivatives at a graph. Our reflection uses the trace and one interior
	value, matches one derivative and preserves the enthalpy Jacobian
	under reflection. A partition built from material boundary points
	gives the weighted exterior errors \eqref{eq:exterior-errors} with a
	collar determined by the geometry and bounded control norms.
	Proposition~\ref{prop:two-compare}
	compares the relative energy with the distance at equal enthalpy,
	including the effect of boundary displacement. In the directed
	balance the only derivative of the first magnetic field on the
	right is its divergence. Corollary~\ref{cor:directed-I} exploits
	this fact for solenoidal fields. Its exponential bound can use
	either solution as the reference, although the geometric
	comparison uses both states. At order $N$ the passage between
	representations uses strong continuity of composition, as shown
	in Proposition~\ref{prop:strong-chart}.
	
	\subsection{Instantaneous enthalpy-coordinate atlas and function spaces}\label{subsec:atlas}
	Assume $\Omega_t \subset \R^3$ is a bounded domain whose boundary $\Gamma_t$ is covered by a finite collection of open coordinate boxes $\{U_\nu\}_{\nu=1}^M$ together with an interior open set $U_0$ compactly contained in $\Omega_t$ such that $\overline{\Omega}_t \subset \bigcup_{\nu=0}^M U_\nu$. After a fixed orthogonal rotation $R_\nu \in \mathrm{SO}(3)$ in each boundary chart $U_\nu$ ($\nu \ge 1$), where $\mathrm{SO}(3)$ is the group of $3\times 3$ rotation matrices, we write local Euclidean coordinates as $x = (x', x_3) \in \R^2 \times \R$ and assume that, for a fixed boundary-strip thickness $\delta_b > 0$,
	\begin{equation}\label{eq:chart-pv}
		-\partial_{x_3} r(t, x) \ge \frac{c_0}{2} > 0 \qquad \text{on } U_\nu \cap \Omega_t \cap \{r \le 2\delta_b\},
	\end{equation}
	In each boundary chart $U_\nu$ ($\nu \ge 1$), the \emph{instantaneous Eulerian enthalpy coordinates} are defined by
	\begin{equation}\label{eq:enthalpy-map}
		y' = x', \qquad y_3 = r(t, x),
	\end{equation}
	with inverse $x_3=\psi_\nu(t,y',y_3)$ on a chart domain $\mathcal U_\nu\subset\R^2\times[0,2\delta_b]\subset\overline{\R^3_+}$, where $\R^3_+=\R^2\times(0,\infty)$. Its Jacobian satisfies, for some constant $C_0>0$,
	\begin{equation}\label{eq:J-def}
		J_\psi := -\partial_{y_3} \psi > 0, \qquad \frac{c_0}{2} \le J_\psi^{-1} \le C_0 \quad \text{on } \mathcal{U}_\nu.
	\end{equation}
	
	\emph{Quantitative geometry.}
	At a fixed time, compactness and the graph representation allow
	the cover to be refined as in Section~\ref{subsec:atlas}. Nested boxes leave
	room for localization. The bounds in \eqref{eq:J-def} together
	with a slope bound give bi-Lipschitz enthalpy coordinates.
	Uniform admissibility on a time interval is a separate geometric
	hypothesis in Theorem~\ref{thm:continuation}. In particular,
	local bounds on slopes and Jacobians alone do not prevent
	different sheets of the boundary from approaching one another.
	Figure~\ref{fig:enthalpy-chart} illustrates the coordinate map
	\eqref{eq:enthalpy-map} in one boundary chart.
	
	\begin{figure}[ht]
		\centering
		\begin{tikzpicture}[>=stealth,scale=0.92,every node/.style={font=\small}]
			\def\Gammaphys{(0,1.55)..controls (1.4,1.20) and (2.9,2.20)..(4.4,1.85)}
			\def\Levelphys{(0,0.65)..controls (1.4,0.45) and (2.9,1.15)..(4.4,0.95)}
			\begin{scope}[xshift=0cm]
				\fill[OIskyblue!18] \Gammaphys -- (4.4,0) -- (0,0) -- cycle;
				\draw[->,OIblack,thick] (0,0)--(4.8,0) node[right]{$x_1$};
				\draw[->,OIblack,thick] (0,0)--(0,3.2) node[above]{$x_3$};
				\draw[OIvermilion,very thick] \Gammaphys;
				\node[OIvermilion,above] at (4.00,2.02){$\Gamma_t$};
				\draw[OIblue,dashed,thick] \Levelphys;
				\node[OIblue] at (3.35,0.40){$r=\delta_b$};
				\node at (0.55,1.12){$\Omega_t$};
				\node at (2.15,2.62){vacuum exterior};
				\draw[OIvermilion,fill=OIvermilion] (2.2,1.70) circle (2pt);
				\draw[OIblue,fill=white,thick] (2.2,0.83) circle (2pt);
				\draw[->,OIblack] (2.2,1.02)--(2.2,1.60);
				\node[right] at (2.28,1.26){$-\partial_{x_3}r\ge c_0/2$};
				\node at (2.2,-0.45){(a) physical coordinates};
			\end{scope}
			\draw[->,OIbluishgreen,dotted,thick] (4.85,2.50)--(6.45,2.50);
			\node[align=center,font=\footnotesize] at (5.55,2.72){$y_3=r(t,x)$};
			\draw[->,OIbluishgreen,dotted,thick] (6.45,1.80)--(4.85,1.80);
			\node[align=center,font=\footnotesize] at (5.55,1.56){$x_3=\psi$};
			\begin{scope}[xshift=6.6cm]
				\fill[OIskyblue!18] (0,0) rectangle (4.2,2.3);
				\draw[->,OIblack,thick] (0,0)--(4.6,0) node[right]{$y_1$};
				\draw[->,OIblack,thick] (0,0)--(0,3.2) node[above]{$y_3$};
				\draw[OIvermilion,very thick] (0,0)--(4.2,0);
				\node[OIvermilion,anchor=south] at (3.68,0.04){$y_3=0$};
				\draw[OIblue,dashed,thick] (0,1.05)--(4.2,1.05);
				\node[OIblue,anchor=south] at (3.12,1.10){$y_3=\delta_b$};
				\node at (1.15,1.72){$r=y_3$};
				\node at (2.15,2.62){$\mathcal{U}_\nu\subset\overline{\R^3_+}$};
				\draw[OIvermilion,fill=OIvermilion] (2.2,0) circle (2pt);
				\draw[OIblue,fill=white,thick] (2.2,1.05) circle (2pt);
				\node[anchor=west,font=\footnotesize] at (0.13,0.48){$c_0/2\le J_\psi^{-1}\le C_0$};
				\node at (2.2,-0.45){(b) enthalpy coordinates};
			\end{scope}
		\end{tikzpicture}
		\caption{Boundary chart in physical and enthalpy coordinates. The solid boundary in each panel represents $\Gamma_t$; the dashed level set in (a) corresponds to the dashed line $y_3=\delta_b$ in (b), with an open circle marking corresponding points. Filled circles mark the boundary trace. The arrows give the map $y_3=r(t,x)$ and its inverse $x_3=\psi(t,y',y_3)$, with $J_\psi=-\partial_{y_3}\psi$.}
		\label{fig:enthalpy-chart}
	\end{figure}
	
	\emph{Quantitative atlas convention.}
	We distinguish the coordinate boxes from their physical
	images. Use a finite number of nested product boxes per chart,
	with fixed rotations and translations. The smallest open boxes
	are called cores. Their physical images cover the closed fluid,
	relative to the fluid side at $y_3=0$. A boundary box meets no other
	sheet of the boundary in its physical neighborhood. The images of
	the cores still cover after a fixed small reduction at the artificial
	sides. We use larger boxes for the supports of smooth cutoffs and
	still larger boxes for the estimates, with positive margins between
	successive artificial sides. All boxes include the face when
	applicable. The interior set $U_0$ can be a finite union of nested
	Cartesian boxes a positive distance from the face, with $r$ bounded
	below on the enlarged boxes. The strip parameter may be reduced when
	refining the cover.
	
	Atlas parameters include these margins, the size and number of the
	boxes, bounds on the coordinate frames and cutoffs, the separation
	from other sheets in each boundary neighborhood, the interior
	lower bound, and the two bounds in \eqref{eq:J-def}. For one
	admissible state a refinement with these properties follows from
	the graph representation and compactness. Uniformity on a time
	interval means that the same boxes, frames and cutoffs work there
	with uniform parameters. The images of the boundary boxes move
	with $\psi_\nu$. Choose smooth cutoffs $\chi_\nu$ fixed in $(y',y_3)$ and $\chi_0$
	fixed in $x$, equal to one on the cores, with supports in the
	intermediate boxes. A change of atlas on a time interval is made on
	an overlap of two such descriptions. Uniform admissibility excludes
	boundary self-intersection and degeneration of the graph
	representation on the interval.
	
	On the half-space $\R^3_+$, write tangential derivatives as $\bpd = (\partial_{y_1}, \partial_{y_2})$ and the normal derivative as $\partial_3 = \partial_{y_3}$. For any real weight parameter $\nu > -1$ and integer $N \ge 0$, define the \emph{anisotropic weighted Sobolev space} $\Hs^N_\nu(\R^3_+)$ by
	\begin{equation}\label{eq:HN-def}
		\norm{F}_{\Hs^N_\nu}^2 := \sum_{k + j \le N} \norm{y_3^{(k+\nu)/2} \partial_{y_3}^k \bpd_{y'}^j F}_{L^2(\R^3_+)}^2.
	\end{equation}
	(Here $\bpd_{y'}^j F$ denotes all tangential derivatives $\partial_{y'}^{\beta'} F$ with $\abs{\beta'} = j$.) On a chart domain $\mathcal{U}_\nu$ ($\nu \ge 1$), $\norm{F}_{\Hs^N_\nu(\mathcal{U}_\nu)}$ is defined by integrating over $\mathcal{U}_\nu$ (or over $\R^3_+$ after multiplying by a fixed cutoff). In the interior chart $U_0$, the weight $r \ge \delta_b/2 > 0$ is uniformly bounded above and below, so the corresponding norm is equivalent to the standard Sobolev norm $H^N(U_0)$.
	
	Given a state $(r, v, b)$ on $\Omega_t$ with boundary chart profiles $\psi_\nu$ ($\nu = 1, \dots, M$), we define the global phase-space norm
	\begin{equation}\label{eq:state-norm}
		\begin{aligned}
			\norm{(r, v, b)}_{\mathbf{H}^N(\Omega_t)}^2
			&:= \norm{(r, v, b)}_{H^N(U_0)}^2 \\
			&\quad + \sum_{\nu=1}^M \Big(\norm{\psi_\nu}_{\Hs^N_{m-1}(\mathcal{U}_\nu)}^2 + \norm{v_\nu}_{\Hs^N_m(\mathcal{U}_\nu)}^2 + \norm{b_\nu}_{\Hs^N_{m+2}(\mathcal{U}_\nu)}^2\Big),
		\end{aligned}
	\end{equation}
	where $v_\nu, b_\nu$ denote the chart representations of $v, b$ in enthalpy coordinates (with $\norm{\psi_\nu}_{\Hs^N_{m-1}}$ replacing $\norm{r}_{\Hs^N_{m-1}}$ near $\Gamma_t$; chart-transition equivalence is established in Section~\ref{subsec:chart-trans}). Under the scaling \eqref{eq:scaling}, for every $(k,j)$ the three components satisfy
	\begin{equation*}
		y_3^{(k+m-1)/2} \partial_3^k \bpd^j \psi \;\sim\; y_3^{(k+m)/2} \partial_3^k \bpd^j v \;\sim\; y_3^{(k+m+2)/2} \partial_3^k \bpd^j b \;\sim\; \lambda^{(k + 2j - m - 1)/2}.
	\end{equation*}
	
	\subsection{Control norms and main theorems}
	We define the \emph{physical-vacuum nondegeneracy norm}
	\begin{equation}\label{eq:Apv-def}
		\mathcal{A}_{\mathrm{pv}}(t) := \norm{r}_{L^\infty(\Omega_t)} + \norm{\nabla r}_{L^\infty(\Omega_t)} + \max_{1 \le \nu \le M} \Big(\norm{\nabla_y \psi_\nu}_{L^\infty(\mathcal{U}_\nu)} + \norm{J_{\psi_\nu}^{-1}}_{L^\infty(\mathcal{U}_\nu)}\Big),
	\end{equation}
	the geometric and weighted control norm (the term $\|r\|_\infty$ fixes the macroscopic height scale)
	\begin{equation}\label{eq:A-def}
		\mathcal{A}(t) := \mathcal{A}_{\mathrm{pv}}(t) + \norm{r^{1/2}\nabla v}_{L^\infty(\Omega_t)} + \norm{r^{1/2} b}_{L^\infty(\Omega_t)} + \norm{r^{3/2}\nabla b}_{L^\infty(\Omega_t)},
	\end{equation}
	and the \emph{integrable control norm} (combining the $\lambda^{1/2}\sim\partial_t$ dynamical norms with the tangential and mixed boundary derivatives that embed at the same embedding threshold)
		\begin{align}\label{eq:B-def}
			\mathcal{B}(t) &:= \max_{1 \le \nu \le M} \Big(\norm{\bpd\nabla_y \psi_\nu}_{L^\infty(\mathcal{U}_\nu)} + \norm{y_3^{1/2}\partial_{y_3}^2 \psi_\nu}_{L^\infty(\mathcal{U}_\nu)} + \norm{\bpd^2 v_\nu}_{L^\infty(\mathcal{U}_\nu)} \nonumber\\
			&\qquad + \norm{y_3^{1/2}\bpd\partial_{y_3} v_\nu}_{L^\infty(\mathcal{U}_\nu)} + \norm{y_3^{1/2}\bpd b_\nu}_{L^\infty(\mathcal{U}_\nu)} + \norm{y_3\bpd^2 b_\nu}_{L^\infty(\mathcal{U}_\nu)} + \norm{y_3^{3/2}\bpd\partial_{y_3} b_\nu}_{L^\infty(\mathcal{U}_\nu)}\Big) \nonumber\\
			&\quad + \norm{\nabla v}_{L^\infty(\Omega_t)} + \norm{r\nabla^2 v}_{L^\infty(\Omega_t)} + \norm{b}_{L^\infty(\Omega_t)} + \norm{r\nabla b}_{L^\infty(\Omega_t)} + \norm{r^2\nabla^2 b}_{L^\infty(\Omega_t)}.
		\end{align}
	As verified in Lemma~\ref{lem:embeddings}, in $d = 3$ space dimensions the state norm $\norm{(r,v,b)}_{\mathbf{H}^N(\Omega_t)}$ controls $\mathcal{A}(t)$ for $N > m + 3$ and controls $\mathcal{B}(t)$ (including both mixed-derivative terms) for
	\begin{equation}\label{eq:sharp-N}
		N > m + 4 \qquad \Longleftrightarrow \qquad N \ge \lfloor m \rfloor + 5 \quad (N \in \mathbb{Z}),
	\end{equation}
	for instance $N = 6$ when $\gamma \in \{2, 5/3\}$ and $N = 8$ when $\gamma = 4/3$.
	
	\begin{definition}[State space topology and convergence]\label{def:topology}
		An admissible state in $\mathbf X^N(M_0,c_0,\delta_b)$ consists of a
		bounded fluid domain with the finite quantitative atlas of Section~\ref{subsec:atlas} and profiles
		$(r,v,b)$ satisfying \eqref{eq:chart-pv}--\eqref{eq:J-def},
		$\dv(r^{\alpha_0}b)=0$ in the distributional sense on $\Omega$ and
		$\|(r,v,b)\|_{\mathbf H^N}\le M_0$. We use the same topology
		without the constraint for \eqref{eq:gp-sys}.
		
		A sequence converges in $\mathbf H^N$ if it admits a common
		covering atlas with margins, with the same fluid side in each
		boundary box, in which
		\[
		(\psi_\nu^{(n)},v_\nu^{(n)},b_\nu^{(n)})
		\longrightarrow(\psi_\nu,v_\nu,b_\nu)
		\quad\text{in }\Hs^N_{m-1}\times\Hs^N_m\times\Hs^N_{m+2}
		\]
		on fixed boxes and $(r^{(n)},v^{(n)},b^{(n)})\to(r,v,b)$
		in $H^N$ on the interior boxes. One may use smaller boxes whose
		images still cover with margins. A continuous path has continuous
		profiles locally in time in such representations. For convergence
		in $C([0,T];\mathbf H^N)$ use uniform convergence in these norms
		on a finite cover by common time intervals.
		Proposition~\ref{prop:strong-chart} shows that the definition
		is independent of the chosen comparison boxes at $N>m+4$.
	\end{definition}
	
	The first theorem addresses existence, uniqueness and continuous dependence in the sense of Hadamard~\cite{Ha02}.
	
	\begin{theorem}[Low-regularity Hadamard local well-posedness]\label{thm:lwp}
		Let $\gamma = 1 + \kappa > 1$, $m := 1/\kappa$, $\alpha_0 := \frac{m}{2} + 1$, and let $N \in \mathbb{Z}$ satisfy
		\begin{equation*}
			N \ge \lfloor m \rfloor + 5.
		\end{equation*}
		Let $(r_0, v_0, b_0) \in \mathbf{X}^N(M_0, c_0, \delta_b)$ be an initial state on a bounded domain $\Omega_0 \subset \R^3$ satisfying the physical-vacuum condition \eqref{eq:pv} and the divergence constraint $r_0 \dv b_0 + \alpha_0 (b_0 \cdot \nabla r_0) = 0$ in $\Omega_0$. For fixed quantitative atlas parameters there exists a lifespan $T = T(M_0, c_0, \delta_b, m, N, \mathrm{atlas}) > 0$ such that:
		\begin{enumerate}[label={\rm (\arabic*)}]
			\item \emph{(Existence)} The system \eqref{eq:mhd-b}--\eqref{eq:L-def} (equivalently \eqref{eq:mhd-orig} with $B = r^{\alpha_0} b$) admits a solution $(r, v, b)$ on $[0, T]$ with $(r(0), v(0), b(0)) = (r_0, v_0, b_0)$ satisfying $\dv(r^{\alpha_0} b) = 0$ on $\Omega_t$ for all $t \in [0, T]$ and
			\begin{equation*}
				\sup_{t \in [0, T]} \norm{(r(t), v(t), b(t))}_{\mathbf{H}^N(\Omega_t)} \le C(M_0,c_0,\delta_b,m,N,\mathrm{atlas}) M_0,
			\end{equation*}
			while preserving the physical-vacuum nondegeneracy condition with constant $c_0/2$ on $[0, T]$.
			\item \emph{(Uniqueness and stability)} The solution is unique among
			solutions with $r,v$ continuously differentiable up to the moving
			face, $\mathcal A\in L^\infty(0,T)$ and
			$\mathcal B\in L^1(0,T)$, in particular in $\mathbf H^N$.
			The equations hold distributionally in the fluid, with the
			kinematic condition on the face and the interior representatives
			specified in Lemma~\ref{lem:weak-face}.
			For two such solutions on a common interval with quantitative
			atlases and domains $\Omega_i(t)$, set $A=1+\operatorname*{ess\,sup}_{\tau\in[0,T]}
			(\mathcal A_1(\tau)+\mathcal A_2(\tau))$.
			The exterior $C^1$ extensions in Proposition~\ref{prop:rel-energy}
			have a common collar width depending only on $A,m$ and the atlas
			parameters. On every subinterval $[t_*,t_*+\tau]$ on which each
			excess $\Omega_i(t)\setminus\overline{\Omega_j(t)}$ lies in the
			other state's collar, the solutions satisfy
			\begin{equation*}
				\mathcal{R}_{\mathrm{sym}}(t) \le \exp\!\left(\int_{t_*}^t C_A(1 + \mathcal{B}_1 + \mathcal{B}_2) \dd s\right) \mathcal{R}_{\mathrm{sym}}(t_*), \qquad t \in [t_*, t_* + \tau],
			\end{equation*}
			where $\mathcal{R}_{\mathrm{sym}}$ is defined in \eqref{eq:Rsym-def}, which yields uniqueness on $[0,T]$. When the two states admit
			the common comparison boxes of Section~\ref{subsec:two-state} with
			uniform parameters, their equal-enthalpy distance $D_0$ in
			\eqref{eq:two-D0} satisfies
			\begin{equation*}
				D_0(t)^2\le C_A
				\exp\!\left(C_A\int_{t_*}^t(1+\mathcal B_1+\mathcal B_2)\dd s\right)
				D_0(t_*)^2 .
			\end{equation*}
			Here $C_A$ depends on $m$, the atlas and the uniform bounds on
			$\mathcal A_1,\mathcal A_2$. This estimate also holds for the
			unconstrained system \eqref{eq:gp-sys} in the same regularity class.
			\item \emph{(Time continuity and continuous dependence)}
			The solution belongs to $C([0,T];\mathbf H^N)$ in the sense of
			Definition~\ref{def:topology}. The solution map is continuous in
			this topology on the common interval. More generally, for every
			compact time interval starting at zero inside the lifespan of a
			given solution, nearby admissible data give solutions converging
			on that interval in $C_t\mathbf H^N$ (writing $C_t E := C([0,T];E)$, and similarly $C_t^1 E, L^p_t E$ on the corresponding time interval). In particular the maximal
			forward lifespan is lower semicontinuous.
		\end{enumerate}
	\end{theorem}
	
	\begin{remark}[Range of the exponents]\label{rem:gamma-range}
		Theorem~\ref{thm:lwp} holds for every $\gamma>1$, that is for every
		$\kappa>0$ and $m=1/\kappa>0$; no upper bound on $\gamma$ is
		imposed. The order $N\ge\lfloor m\rfloor+5$ is the least integer
		above the weighted embedding threshold $N>m+4$ in \eqref{eq:sharp-N}.
		Lemma~\ref{lem:embeddings} proves sufficiency for controlling
		$\mathcal A,\mathcal B$. Proposition~\ref{prop:critical-embedding}
		shows that this strict threshold is necessary for the embedding
		into $L^\infty$ of $b$. For the three examples
		$\gamma\in\{4/3,5/3,2\}$, corresponding to $m\in\{3,3/2,1\}$, the
		required order is $N=8,6,6$ respectively.
	\end{remark}
	
	\begin{theorem}[Continuation in a uniformly admissible atlas]\label{thm:continuation}
		Let the solution of Theorem~\ref{thm:lwp} be given on $[0,T_*)$,
		$T_*<\infty$. Assume the physical-vacuum charts are uniformly
		admissible in the quantitative atlas sense of Section~\ref{subsec:atlas} on a terminal interval
		$[t_0,T_*)$, with a fixed positive strip width and a uniform
		positive lower bound on $|\nabla r|$ at the face. In particular
		the nested boxes, frames and cutoffs are fixed there, with uniform
		lower bounds for the covering and artificial-side margins, separation
		from other sheets, interior enthalpy and transversality, and uniform
		two-sided bounds for $J$. Constants in the energy estimate may
		depend on these atlas parameters and on $m,N$. Suppose
		\begin{equation}\label{eq:cont-cond}
			\sup_{t_0\le t<T_*}\mathcal A(t)+\int_{t_0}^{T_*}\mathcal B(t)\dd t<\infty .
		\end{equation}
		With a fixed choice of cutoffs on $[t_0,T_*)$, the energy $\En^N$ defined in \eqref{eq:EN-total} is locally
		absolutely continuous and for almost every $t\in[t_0,T_*)$,
		\begin{equation}\label{eq:gronwall-energy}
			\left|\frac{\mathrm d}{\mathrm dt}\En^N(t)\right|
			\le C(\mathcal A(t))\big(1+\mathcal B(t)+\|v(t)\|_\infty\big)\En^N(t).
		\end{equation}
		The order-$N$ norm remains bounded and the solution extends through
		$T_*$ in $C_t\mathbf H^N$; in particular a finite maximal time
		is incompatible with these hypotheses.
	\end{theorem}
	
	\begin{remark}[Physical reading of the continuation criterion]\label{rem:cont-physical}
		The hypotheses of Theorem~\ref{thm:continuation} can be read in
		physical quantities. The uniform atlas on $[t_0,T_*)$ includes
		a fixed strip, uniform transversality, covering margins and
		separation from other sheets. The bound on $\mathcal A$ controls
		the enthalpy, its gradient and the weighted quantities
		$r^{1/2}\nabla v$, $r^{1/2}b$ and $r^{3/2}\nabla b$.
		The lower bound on the boundary enthalpy gradient preserves
		the physical vacuum. The integral in \eqref{eq:cont-cond} combines
		velocity gradients, weighted higher velocity derivatives, magnetic
		terms and derivatives of the chart geometry. A finite maximal time
		requires failure of at least one of these geometric, nondegeneracy,
		boundedness or integrability hypotheses.
	\end{remark}
	
	\emph{Convention on lower order terms.} In Theorem~\ref{thm:structural}
	below, \emph{l.o.t.} abbreviates expressions that are products of at
	least two first spatial derivatives of the state $(r,v,b)$, with
	coefficients depending smoothly on the state and bounded for the
	constant states considered there. Here $j_b=\curl b$. The principal terms
	$r^2(b\cdot\nabla)j_b$, $\alpha_0 r((\nabla^2r)b)\times b$ and
	$(\tfrac12-\kappa)(\nabla\dv v)\times b$ each pair a second spatial
	derivative of one component with undifferentiated factors, and are
	not included in \emph{l.o.t.}. Section~\ref{sec:obstruction}
	identifies the structure of the remaining terms.
	
	\begin{theorem}[Sharpness of $a \ge 1$ and non-closure of the curl pair]\label{thm:structural}
		Let $\gamma = 1 + \kappa > 1$ and $m = 1/\kappa > 0$.
		\begin{enumerate}[label={\rm (\alph*)}]
			\item \emph{(Threshold for the weighted curl coefficient)} Under the general physical-vacuum magnetic ansatz $B = \rho^{1/2} r^a b$ ($a \ge 0$), the Lorentz commutator coefficient in the linearized $L^2$ difference energy satisfies
			\begin{equation}\label{eq:curlB-sharp}
				\rho^{-1/2} \curl B = \left(\frac{m}{2} + a\right) r^{a-1}(\nabla r \times b) + r^a \curl b.
			\end{equation}
			Hence for any smooth state satisfying \eqref{eq:pv} with a nonvanishing tangential trace of the rescaled field $b$ ($\nabla r \times b \not\equiv 0$ on $\Gamma_t$), the bound $\norm{\rho^{-1/2}\curl B}_{L^\infty(\Omega_t)} < \infty$ holds if and only if $a \ge 1$. At the sharp threshold $a = 1$, one recovers $\alpha_0 = \frac{m}{2} + 1$.
			\item \emph{(Non-closure of the curl pair)} Let $\omega=\curl v$ and
			$j_b=\curl b$ be the vorticity and the current. For constrained solutions, up to products of at least
			two first spatial derivatives of the state, the curl equations are
			\[
			\begin{aligned}
				\Dt\omega&=r^2(b\cdot\nabla)j_b+\alpha_0 r\,((\nabla^2r)b)\times b
				+\mathrm{l.o.t.},\\
				\Dt j_b&=(b\cdot\nabla)\omega-
				(\tfrac12-\kappa)(\nabla\dv v)\times b+\mathrm{l.o.t.}
			\end{aligned}
			\]
			At every constant interior state with nonzero magnetic field the
			linearized constrained evolution fails to preserve the subspace
			$\omega=j_b=0$. Hence no homogeneous estimate for this pair alone
			in terms of its initial norm holds for all such perturbations.
			This includes $\kappa=1/2$.
			
		\end{enumerate}
	\end{theorem}
	
	\begin{remark}[Content of the non-closure statement]\label{rem:nonclosure}
		The principal parts in Theorem~\ref{thm:structural}(b) are
		computed explicitly in Section~\ref{sec:obstruction}. Two tests there
		make the failure concrete for the frozen constant state
		$(r_*,0,b_*)$ with $r_*>0$, $b_*\ne0$ and an oblique unit vector
		$n$ satisfying both $\mu:=n\cdot b_*\ne0$ and $T:=n\times b_*\ne0$.
		The compactly supported perturbation with variations
		$(R,V,P)$ of $(r,v,b)$ given by $V=0$,
		$R=-\Delta\varphi$, $\varphi=-\frac1{24}(n\cdot(x-x_0))^4$ near a point $x_0$,
		and $P=(\alpha_0/r_*)\nabla(b_*\cdot\nabla\varphi)$ satisfies the constraint
		identically and has both curls zero at $t=0$, yet the time derivative
		of the velocity curl at $t=0$ equals $\alpha_0r_*\mu\,T$ with
		$T=n\times b_*$; the plane-wave perturbation
		$(\tilde r,\tilde v,\tilde b)=(1,0,-(\alpha_0\mu/r_*)n)e^{i\xi\cdot x}$,
		$\xi=|\xi|n$, also satisfies the constraint and has zero curls, with amplitude
		$-\alpha_0r_*\mu|\xi|^2\,T$. Both amplitudes are nonzero for every
		$r_*>0$ and every $\kappa>0$; in particular the obstruction at
		$\kappa=1/2$ --- where the coefficient $(\tfrac12-\kappa)$ of
		$(\nabla\dv v)\times b$ in the $j_b$-equation vanishes --- is carried
		by the magnetic coupling in the $\omega$-equation.
		Proposition~\ref{prop:torus-curl} exhibits the same generation of
		velocity curl nonlinearly, for smooth physical-vacuum data with
		$\omega_0=j_{b,0}=0$, on a solid torus and locally in a ball.
	\end{remark}
	
	\subsection{Organization of the paper}
	Section~\ref{sec:geometry} develops the equations for good
	derivatives and their fluxes. Section~\ref{sec:functional} proves
	the weighted estimates, continuity of changes of chart and the
	comparison of magnetic data norms.
	Section~\ref{sec:apriori} establishes the smooth energy inequality.
	Section~\ref{sec:uniqueness} compares two moving domains and
	derives the linearized identity and the curl threshold.
	Section~\ref{sec:obstruction} treats the frozen curl system and
	curl generation for physical-vacuum data.
	Section~\ref{sec:existence} constructs smooth solutions on fixed
	boxes and controls differences in the dissipative norm.
	Section~\ref{sec:envelopes} proves convergence of the profiles
	and decay of the integrated dissipation, identifies the local
	limits and establishes continuous dependence.
	The proof of Theorem~\ref{thm:continuation} in
	Section~\ref{subsec:rough-energy} uses the resulting local
	approximations.
	
	\section{Enthalpy-Coordinate Geometry and Good-Unknown Algebra}\label{sec:geometry}
	
	\subsection{Pullback to enthalpy and rescaled magnetic variables}
	\begin{lemma}[Magnetic pullback and Godunov--Powell identity]\label{lem:pullback}
		Let $\rho = r^m$ ($m = 1/\kappa$), $p(\rho) = \frac{\kappa}{\kappa+1}\rho^{\kappa+1}$, and $B = r^{\alpha_0} b$ with $\alpha_0 = \frac{m}{2} + 1$. Then for any smooth $(r, v, b)$ with $r > 0$:
		\begin{enumerate}[label={\rm (\roman*)}]
			\item $\Dt \rho + \rho \dv v = m r^{m-1}(\Dt r + \kappa r \dv v)$ and $\rho^{-1}\nabla p(\rho) = \nabla r$;
			\item $\dv B = r^{\alpha_0 - 1}\big(r \dv b + \alpha_0 (b \cdot \nabla r)\big)$;
			\item $\rho^{-1}(\curl B) \times B = \Lgp(r, b) = \mathcal{L}(r, b) + r\big(r \dv b + \alpha_0 (b\cdot\nabla r)\big) b$, where $\mathcal{L}$ and $\Lgp$ are given by \eqref{eq:L-def}--\eqref{eq:Lgp-def};
			\item assuming $\Dt r + \kappa r \dv v = 0$,
			\begin{equation*}
				r^{-\alpha_0}\big(\Dt B + (\dv v) B - (B\cdot\nabla) v\big) = \Dt b + \left(\frac{1}{2} - \kappa\right)(\dv v) b - (b\cdot\nabla) v.
			\end{equation*}
		\end{enumerate}
	\end{lemma}
	
	\begin{proof}
		Since $\frac{\mathrm{d}}{\mathrm{d}r}\big(\frac{\kappa}{\kappa+1} r^{(\kappa+1)/\kappa}\big) = r^{1/\kappa} = \rho$ and $\Dt(r^m) = m r^{m-1}\Dt r$, (i) follows directly. Part (ii) follows from the product rule. For (iii), using the vector identity $(\curl B)\times B = (B\cdot\nabla)B - \frac{1}{2}\nabla\abs{B}^2$ and noting that $r^{2\alpha_0}/\rho = r^{2\alpha_0 - m} = r^2$, we compute
		\begin{align*}
			\frac{1}{\rho}(B\cdot\nabla) B &= r^2(b\cdot\nabla)b + \alpha_0 r(b\cdot\nabla r) b, \\
			-\frac{1}{2\rho}\nabla\abs{B}^2 &= -\frac{1}{2} r^2 \nabla\abs{b}^2 - \alpha_0 r\abs{b}^2\nabla r.
		\end{align*}
		Adding these yields $\Lgp(r,b)$, and rewriting $\alpha_0 r(b\cdot\nabla r)b = -r^2(\dv b)b + r(r\dv b + \alpha_0 b\cdot\nabla r)b$ gives the second identity. For (iv), $\Dt(r^{\alpha_0} b) = r^{\alpha_0}\Dt b + \alpha_0 r^{\alpha_0 - 1}(-\kappa r \dv v) b = r^{\alpha_0}(\Dt b - \alpha_0\kappa(\dv v) b)$. Since $1 - \alpha_0\kappa = 1 - (\frac{1}{2} + \kappa) = \frac{1}{2} - \kappa$, the claim follows.
	\end{proof}
	
	\subsection{Enthalpy coordinates and Reynolds transport}
	Fix a boundary chart $U_\nu$ ($\nu \ge 1$) and suppress the subscript $\nu$ whenever no ambiguity arises. Under the change of variables $(t, x', x_3) \mapsto (t, y', y_3) = (t, x', r(t, x))$ with inverse $x_3 = \psi(t, y', y_3)$, we have $r(t, y', \psi(t, y', y_3)) \equiv y_3$. Differentiating this identity yields
	\begin{equation}\label{eq:r-derivs}
		J_\psi := -\partial_{y_3}\psi > 0, \quad \partial_{x_3} r = -J_\psi^{-1}, \quad \partial_{x_a} r = J_\psi^{-1}\partial_{y_a}\psi \quad (a=1,2), \quad \partial_t r = J_\psi^{-1}\partial_t\psi.
	\end{equation}
	For any scalar function $F(t,x) = f(t, y', r(t,x))$, the chain rule expresses the Eulerian spatial derivatives as
	\begin{equation}\label{eq:dpsi-def}
		\partial_a^\psi f := \partial_{y_a} f + J_\psi^{-1}(\partial_{y_a}\psi)\partial_{y_3} f \quad (a=1,2), \qquad \partial_3^\psi f := -J_\psi^{-1}\partial_{y_3} f,
	\end{equation}
	with $\nabla_\psi := (\partial_1^\psi, \partial_2^\psi, \partial_3^\psi)$, $\dv_\psi w := \partial_i^\psi w^i$, and $\curl_\psi w := \nabla_\psi \times w$ (summation over repeated indices $i \in \{1,2,3\}$ and $a \in \{1,2\}$). Observe that $\partial_a^\psi \psi = 0$, $\partial_3^\psi \psi = 1$, and the Euclidean vector fields $\Omega_{a3} := (\partial_{x_a} r)\partial_{x_3} - (\partial_{x_3} r)\partial_{x_a}$ tangential to level sets $\{r = \mathrm{const}\}$ satisfy
	\begin{equation}\label{eq:Omega-a3}
		\Omega_{a3} F = J_\psi^{-1}\partial_{y_a} f \qquad (a = 1, 2).
	\end{equation}
	Moreover, the material derivative pulls back to
	\begin{equation}\label{eq:Dt-pullback}
		\Dt f = \partial_t f + v^a \partial_{y_a} f + V_3 \partial_{y_3} f, \qquad V_3 := -\kappa y_3 \dv_\psi v,
	\end{equation}
	where we used $\Dt r = -\kappa y_3 \dv_\psi v$. Applying \eqref{eq:Dt-pullback} to $x_3 = \psi$ gives the kinematic evolution equation for $\psi$:
	\begin{equation}\label{eq:Dt-psi}
		\Dt \psi = \partial_t \psi + v^a \partial_{y_a}\psi + V_3 \partial_{y_3}\psi = v^3,
	\end{equation}
	which is algebraically equivalent to the continuity equation $\Dt r + \kappa r \dv v = 0$.
	
	\begin{lemma}[Piola and Reynolds transport identities]\label{lem:reynolds}
		Under \eqref{eq:Dt-psi}, the Jacobian $J_\psi = -\partial_{y_3}\psi$ obeys the Piola identities $\partial_{y_a} J_\psi + \partial_{y_3}\partial_{y_a}\psi = 0$ ($a=1,2$) and the transport law
		\begin{equation}\label{eq:Dt-J}
			\partial_t J_\psi + \partial_{y_a}(v^a J_\psi) + \partial_{y_3}(V_3 J_\psi) = (\dv_\psi v) J_\psi.
		\end{equation}
		Consequently, for every smooth function $G(t, y)$ vanishing for large $\abs{y}$ (and on $\{y_3 \ge 2\delta_b\}$), since $V_3|_{y_3=0} = 0$,
		\begin{equation}\label{eq:reynolds}
			\frac{\mathrm{d}}{\mathrm{d}t} \int_{\R^3_+} G J_\psi \dd y = \int_{\R^3_+} \big(\Dt G + G \dv_\psi v\big) J_\psi \dd y.
		\end{equation}
	\end{lemma}
	
	\begin{proof}
		The Piola identities are equality of mixed partial derivatives of $\psi$. Differentiating \eqref{eq:Dt-psi} in $y_3$ and using $\partial_{y_3}\psi = -J_\psi$ gives
		\begin{align*}
			-\partial_t J_\psi + (\partial_{y_3} v^a)\partial_{y_a}\psi + v^a\partial_{y_3}\partial_{y_a}\psi + (\partial_{y_3} V_3)(-J_\psi) + V_3(-\partial_{y_3} J_\psi) = \partial_{y_3} v^3.
		\end{align*}
		Using $-\partial_{y_3}\partial_{y_a}\psi = \partial_{y_a} J_\psi$ and rearranging yields
		\begin{align*}
			\partial_t J_\psi + \partial_{y_a}(v^a J_\psi) + \partial_{y_3}(V_3 J_\psi)
			&= J_\psi\Big(\partial_{y_a} v^a + J_\psi^{-1}(\partial_{y_a}\psi)\partial_{y_3} v^a - J_\psi^{-1}\partial_{y_3} v^3\Big) \\
			&= J_\psi(\dv_\psi v),
		\end{align*}
		proving \eqref{eq:Dt-J}. Multiplying by $G$, adding $J_\psi \Dt G$, and integrating over $\R^3_+$ yields \eqref{eq:reynolds}, since $V_3 = -\kappa y_3 \dv_\psi v$ vanishes at $y_3 = 0$.
	\end{proof}
	
	The following divergence identity holds for any vector field $w = (w^1, w^2, w^3)$ on $\R^3_+$:
	\begin{equation}\label{eq:piola-div}
		J_\psi \dv_\psi w = \partial_{y_a}(J_\psi w^a) + \partial_{y_3}\big((\partial_{y_a}\psi) w^a - w^3\big),
	\end{equation}
	which follows directly from $\partial_{y_a} J_\psi + \partial_{y_3}\partial_{y_a}\psi = 0$.
	
	\subsection{Good derivatives in a moving chart}
	Following the good-unknown construction of Alinhac~\cite{Al89}, in Sections~\ref{sec:geometry} and \ref{sec:apriori} put $z=y_3$,
	$J=J_\psi$, $L_i=\partial_i^\psi$, $L=(L_1,L_2,L_3)$ and
	$n=Lz=J^{-1}(\bpd\psi,-1)$. Here $n$ denotes the enthalpy gradient,
	without normalization. Thus $L_i=T_i+n_i\partial_z$, where
	$T_a=\partial_{y_a}$ and $T_3=0$. Put $W=L_i v^i$ and
	$u=(v^1,v^2,-\kappa zW)$, $v_z=\partial_z v$ and $b_z=\partial_z b$. We write $D=\partial^\beta=\partial_z^k\bpd^{\beta'}$,
	$d=|\beta|$, and $e_3$ for the unit multi-index in the $z$-direction, and use proper nonempty subindices in sums $0<\lambda<\beta$.
	Define
	\begin{equation}\label{eq:goodD-def}
		\goodD F=DF-(D\psi)L_3 F,\qquad d\ge2 .
	\end{equation}
	The good unknowns used in the energy are
	\begin{equation}\label{eq:good-unknowns}
		R=\mathcal R_D=J^{-1}D\psi,\quad V=\mathcal V_D=\goodD v,\quad
		P=\mathcal B_D=\goodD b,\quad H=\widehat{\mathcal B}_D=P+\alpha_0 bR/z .
	\end{equation}
	Here $\goodD z=R$. The magnetic good unknown $H$ is the first
	variation of the map $(r,b)\mapsto r^{\alpha_0}b$, divided by $r^{\alpha_0}$,
	in the direction $(R,P)$. For $z>0$ the full product rule reads
	\begin{equation}\label{eq:hatB-identity}
		z^{-\alpha_0}\goodD B=H+\sum_{\ell=1}^k\binom{k}{\ell}
		(\alpha_0)_{\underline\ell}z^{-\ell}
		\partial_z^{k-\ell}\bpd^{\beta'} b,
		\qquad (a)_{\underline\ell}=\prod_{j=0}^{\ell-1}(a-j).
	\end{equation}
	We differentiate only the polynomial equations for $(r,v,b)$;
	the orders zero and one are measured in the original chart variables.
	
	\begin{lemma}[Spatial and material commutators]\label{lem:alinhac}
		Let $p=\nabla_y\psi$ and $n_i=g_i(p)$ (so $g_a(p)=-p_a/p_3$ for $a=1,2$ and $g_3(p)=1/p_3$), and write
		$Q_i(D)=Dn_i-g_i'(p)Dp$. For $d\ge2$ one has
		\begin{align}
			[\goodD,L_i]F&=Q_i(D)F_z+
			\sum_{0<\lambda<\beta}\binom{\beta}{\lambda}
			(\partial^\lambda n_i)\partial^{\beta-\lambda}F_z
			=:C_i(F),\label{eq:comm-sp}\\
			[\goodD,\Dt]F&=V^i L_iF+C_t(F),\label{eq:comm-t}\\
			C_t(F)&=\sum_{0<\lambda<\beta}\binom{\beta}{\lambda}
			(\partial^\lambda u^j)
			\big(\partial^{\beta-\lambda}\partial_{y_j}F
			-(\partial^{\beta-\lambda}\partial_{y_j}\psi)L_3F\big).\notag
		\end{align}
		For other transported charts the commutator formulas hold with the actual chart velocity in place of $u$ and the physical transporting velocity in place of $v$. We also write $C(F):=(C_1(F),C_2(F),C_3(F))$ and $\mathcal C^{\mathrm{sp}}_{D,i}(F)=C_i(F)$.
		Here $Q_i$ is a sum of products of at least two differentiated copies of $p$
		with smooth coefficients depending on $p$. For $d=1$ set $Q_i=0$.
	\end{lemma}
	\begin{proof}
		The physical spatial derivatives commute. Also
		\begin{equation}\label{eq:Dt-d3psi}
			[\Dt,L_i]F=-(L_i v^j)L_j F .
		\end{equation}
		Both identities follow by pullback of the Euclidean identities at fixed
		time and of the material derivative. Since
		$g_i'(p)Dp=J^{-1}L_iD\psi$, the term
		$(L_iD\psi)L_3 F$ cancels the linear part of $(Dn_i)F_z$.
		For the material derivative use
		\[
		[\goodD,\Dt]F=[D,\Dt]F+
		(Dv^3-[D,\Dt]\psi)L_3 F+(D\psi)[\Dt,L_3]F .
		\]
		The coefficient of $Du^3$ is $F_z-\psi_z L_3 F=0$.
		The two horizontal endpoints and $Dv^3$ give $(Dv^i)L_iF$,
		and \eqref{eq:Dt-d3psi} completes this to $V^i L_iF$. The intermediate
		terms give the sum in $[\goodD,\Dt]F$, including the horizontal subtraction.
	\end{proof}
	
	\subsection{Polynomial differentiation and the symmetric principal part}
	We use the unconstrained equations
	\begin{align}\label{eq:gp-sys}
		\Dt r&=-\kappa r\dv v,\qquad \Dt v=-\nabla r+\Lgp,\qquad
		\Dt b=(b\cdot\nabla)v-c W b,\\
		c&=\tfrac12-\kappa,\quad c+\kappa\alpha_0=1 .\nonumber
	\end{align}
	For a list of scalar factors $f=(f_1,\ldots,f_s)$ let
	\[
	\mathfrak P_D(f)=
	\sum_{\substack{\lambda_1+\cdots+\lambda_s=\beta\\|\lambda_i|<d\ \forall i}}
	\binom{\beta}{\lambda_1,\ldots,\lambda_s}
	\prod_i\partial^{\lambda_i} f_i .
	\]
	Thus $\goodD(\prod f_i)=\sum_i(\goodD f_i)\prod_{j\ne i}f_j+
	\mathfrak P_D(f)$. Coefficients $z^2$ are always written as two factors $z,z$.
	For a polynomial $F(z,b,n,Lb,Lv)$, let $\mathfrak P_D[F]$ be this
	remainder taken monomial by monomial, with the arguments of $F$
	as separate factors. Use
	\[
	M_i=z^2 b^j(L_j b^i-L_i b^j)
	+\alpha_0 z\big((b\cdot n)b^i-|b|^2 n_i\big),\qquad
	I^i=b^j L_jv^i-c W b^i .
	\]
	Define the additional commutator contributions by ordinary partial
	derivatives of the polynomials in their independent arguments,
	\begin{equation}\label{eq:poly-remainder}
		E_F=\mathfrak P_D[F]+F_{n_i}C_i(z)
		+F_{L_i b^j}C_i(b^j)+F_{L_i v^j}C_i(v^j),\qquad F=M,I .
	\end{equation}
	We use summation on repeated coordinate indices and apply this convention
	componentwise. Write $\mathcal K_b H$ for the vector with components
	$b^j(L_j H^i-L_i H^j)$.
	
	\begin{proposition}[Good-unknown system]\label{prop:triple}
		For an unconstrained solution of \eqref{eq:gp-sys} and $2\le d\le N$, put $D'=\partial_z^{k-1}\bpd^{\beta'}$ when $k>0$.
		Every expression multiplied by $k$ is omitted for $k=0$. Then
		\begin{equation}\label{eq:good-sys}
			\begin{aligned}
				\Dt R+\kappa z L_iV^i+V\cdot n+\kappa k D'W&=F_r,\\
				\Dt V+LR-z^2\mathcal K_b H&=F_v,\\
				\Dt H+bL_i V^i-b^i L_i V&=F_b ,
			\end{aligned}
		\end{equation}
		where, with $a=\alpha_0$,
		\begin{equation}\label{eq:zero-order-Fv}
			\begin{aligned}
				Z&=-m(R/z)M+z^2\mathcal K_H b\\
				&\quad +az\big((b\cdot n)H+(H\cdot n)b-2(b\cdot H)n\big),\\
				F_r&=-\kappa WR-C_t(z)-\kappa z C_i(v^i),\\
				F_v&=Z+E_M-C_t(v)-(V\cdot L)v-C(z),\\
				F_b&=(H\cdot L)v-cWH-(V\cdot L)b+E_I-C_t(b)\\
				&\quad -a(b/z)\big(V\cdot n+\kappa k D'W+C_t(z)+\kappa z C_i(v^i)\big).
			\end{aligned}
		\end{equation}
	\end{proposition}
	\begin{proof}
		Applying the product rule to $zW$ gives $\mathfrak P_D(z,W)=kD'W$.
		The first equation now follows from \eqref{eq:comm-sp}--\eqref{eq:comm-t}.
		For the other two equations separate the first variations from
		\eqref{eq:poly-remainder}. In the first variation $L$ is held fixed,
		and the directions for $z,b,n,Lb,Lv$ are $R,P,LR,LP,LV$, respectively.
		For $M$ the variation is
		\[
		-m(R/z)M+z^{-m}
		\big((\curl_\psi(z^a H))\times(z^a b)
		+(\curl_\psi(z^a b))\times(z^a H)\big).
		\]
		This follows by differentiating once in a scalar parameter at $z>0$.
		Expanding the two curls gives $z^2\mathcal K_bH+Z$;
		all magnetic terms with $LR$ cancel.
		For $I$ the variation is
		$(P\cdot L)v-cWP+(b\cdot L)V-cbL_i V^i$. Use
		\[
		\Dt H=\Dt P+a(R/z)\Dt b+a(b/z)(\Dt R+\kappa WR).
		\]
		The coefficient of $bL_iV^i$ on the left becomes $c+a\kappa=1$.
		This gives the last line of \eqref{eq:zero-order-Fv}, including the
		transport of the background magnetic field.
	\end{proof}
	
	\subsection{Acoustic and magnetic fluxes}
	\begin{lemma}[Weighted pairings]\label{lem:exact-pairing}
		Let $w=z^{k+m-1}$, $w_b=z^{k+m+2}$, and use physical volume
		$\dd x=J\dd y$. For $k\ge1$ one has
		\begin{equation}\label{eq:acoustic-reduced}
			\begin{aligned}
				T_D:=D'W-n\cdot V
				&=\bpd_aD'v^a+J^{-1}(\bpd_aD'\psi)v_z^a+Q_i(D')v_z^i\\
				&\quad+\sum_{0<\lambda<\beta-e_3}
				\binom{\beta-e_3}{\lambda}(\partial^\lambda n_i)
				\partial^{\beta-e_3-\lambda}v_z^i .
			\end{aligned}
		\end{equation}
		Set $T_D=0$ for $k=0$. For a smooth cutoff $\chi$ supported in the chart
		up to the vacuum face,
		\begin{equation}\label{eq:acoustic-k-exact}
			\begin{aligned}
				&\int\chi^2\big[(w/\kappa)R(-\kappa zL_iV^i-V\cdot n-\kappa kD'W)
				-zw V\cdot LR\big]\dd x\\
				&\qquad=-k\int\chi^2wRT_D\dd x+\int zwR V\cdot L(\chi^2)\dd x.
			\end{aligned}
		\end{equation}
		The magnetic pairing is
		\begin{equation}\label{eq:alfven-exact}
			\begin{aligned}
				&\int\chi^2 w_b\big[V\cdot\mathcal K_b H+
				H\cdot((b\cdot L)V-b L_iV^i)\big]\dd x\\
				&\qquad=\int\big[-L_i(\chi^2 w_b b^i)(V\cdot H)
				+V^i L_i(\chi^2 w_b b^j)H^j\big]\dd x .
			\end{aligned}
		\end{equation}
	\end{lemma}
	\begin{proof}
		Expand $D'(\bpd_av^a+n_i v_z^i)$ and use
		$D'n_i=J^{-1}(T_iD'\psi+n_i D\psi)+Q_i(D')$.
		This removes $n\cdot(Dv+R v_z)$, including when $|D'|=1$.
		After integrating the pressure gradient by parts, the coefficient of
		$wRV\cdot n$ is $k+m-1/\kappa=k$. This proves
		\eqref{eq:acoustic-k-exact}. For \eqref{eq:alfven-exact} integrate
		$b^i L_i(V\cdot H)-b^jL_i(V^i H^j)$ against $\chi^2 w_b$.
		The face fluxes vanish for smooth chart data since $zw=z^{k+m}$
		and $w_b H=O(z^{k+m+1})$.
	\end{proof}
	
	\section{Weighted Sobolev Spaces, Embeddings, and Moser Calculus}\label{sec:functional}
	
	We work on the half-space $\R^3_+ = \R^2 \times (0, \infty)$ with the anisotropic weighted Sobolev spaces $\Hs^N_\nu(\R^3_+)$ defined in \eqref{eq:HN-def}. Throughout this section, $A \lesssim B$ denotes $A \le C B$ for a constant $C$ depending only on $m, N, \nu$, and fixed chart cutoffs; a subscript records additional dependence.
	
	\emph{Reading guide.} The section is self-contained and largely
	independent of the magnetic algebra of Section~\ref{sec:geometry}.
	The Hardy inequalities (Subsection 3.1), the degenerate operator and
	its spectral equivalence (Subsection 3.2) and the supremum
	embeddings (Subsection 3.3) are used throughout the paper; the
	remaining subsections --- Moser calculus, interpolation, localization
	and changes of chart, and the regularity of the normalized
	divergence --- are invoked at specific points of the uniqueness and
	existence arguments (Sections~\ref{sec:uniqueness},
	\ref{sec:existence} and~\ref{sec:envelopes}) and may be consulted on
	demand. None of the magnetic good-unknown algebra is used here.
	
	\emph{Approximation up to the face.}
	Write $z=y_3$ and let $\mathcal D_+=C_c^\infty(\R^2\times[0,\infty))$,
	allowing nonzero boundary traces. In \eqref{eq:HN-def} derivatives
	are weak derivatives on the open half-space. The resulting space
	is complete, since on compact subsets of the open half-space all
	weights are comparable to constants and distributional derivatives
	are closed. For $\nu>-1$, an integer $M\ge0$, and $f\in\Hs^M_\nu$,
	there exist $f_j\in\mathcal D_+$ such that
	\begin{equation}\label{eq:face-density}
		f_j\longrightarrow f\ \text{in }\Hs^M_\nu,\qquad
		\|z^a f_j\|_\infty\le\|z^a f\|_\infty
		\quad\text{for each }a\ge0\text{ with finite right side}.
	\end{equation}
	
	First multiply by $0\le\chi(y/R)\le1$, where $\chi$ is one on
	the unit ball and supported in the ball of radius two. If $l$
	normal and $h$ horizontal derivatives hit $\chi(y/R)$, their
	contribution including the extra weight is at most $C R^{-l/2-h}$.
	The product rule and the tails of the finitely many integrals
	in \eqref{eq:HN-def} give convergence. On the truncated function
	use horizontal convolution with a nonnegative smooth approximate
	identity and, for $\epsilon>0$, the normal average
	\[
	T_\epsilon f(y',z)=\int_1^2 \eta(s)f(y',z+\epsilon s)\dd s,
	\qquad 0\le\eta\in C_c^\infty((1,2)),\quad\int_1^2\eta=1 .
	\]
	These operations smooth up to $z=0$ and commute with weak
	derivatives on the open half-space. For each $\lambda=\nu+k>-1$,
	Jensen's inequality and a change of variables reduce uniform
	boundedness on $L^2(z^\lambda\dd y)$ to
	\begin{equation}\label{eq:inward-weight}
		\epsilon^{-1}\int_\epsilon^{2\epsilon}
		\mathbf{1}_{h<w}(w-h)^\lambda\dd h\le C_\lambda w^\lambda .
	\end{equation}
	Here $\mathbf 1_A$ denotes the characteristic function of a set $A$. For $w>4\epsilon$ use $w-h\asymp w$. For $w\le4\epsilon$ the
	left side is at most $w^{\lambda+1}/((\lambda+1)\epsilon)$.
	Approximation in each weighted $L^2$ by continuous functions
	supported away from zero gives strong convergence of the averages. Finally $z^a\le(z+\epsilon s)^a$
	and positivity give the second assertion of \eqref{eq:face-density}.
	Take a diagonal sequence in $R,\epsilon$. The same proof works
	on the half-line with no horizontal variables.
	
	\subsection{One-dimensional Hardy inequalities}
	\begin{lemma}[Weighted Hardy inequalities]\label{lem:hardy}
		Let $\beta \in \R$ and $f \in C_c^\infty(\R^2 \times [0, \infty))$.
		\begin{enumerate}[label={\rm (\roman*)}]
			\item \emph{(Subcritical weight, $\beta > -1$)} If $\beta > -1$, then
			\begin{equation}\label{eq:hardy-sub}
				\norm{y_3^{\beta/2} f}_{L^2(\R^3_+)} \le \frac{2}{\beta + 1} \norm{y_3^{(\beta+2)/2} \partial_{y_3} f}_{L^2(\R^3_+)}.
			\end{equation}
			\item \emph{(Supercritical weight, $\beta < -1$)} If $\beta < -1$ and $y_3^{\beta+1}|f|^2\to0$ at the face and the right side is finite, then
			\begin{equation}\label{eq:hardy-sup}
				\norm{y_3^{\beta/2} f}_{L^2(\R^3_+)} \le \frac{2}{\abs{\beta + 1}} \norm{y_3^{(\beta+2)/2} \partial_{y_3} f}_{L^2(\R^3_+)}.
			\end{equation}
			\item \emph{(Lower-order control in $\Hs^N_\nu$)} For any $\nu > 0$ and any integer $0 \le s \le N$,
			\begin{equation}\label{eq:hardy-HN}
				\norm{y_3^{(\nu - s)/2} F}_{L^2(\R^3_+)} \lesssim \norm{F}_{\Hs^s_\nu} \qquad \text{whenever } \nu - s > -1.
			\end{equation}
			
			\item \emph{(Inclusion $\Hs^N_\nu \hookrightarrow \Hs^{N-1}_{\nu - 1}$)} For every $\nu > 0$ and $N \ge 1$,
			\begin{equation}\label{eq:hardy-shift}
				\norm{F}_{\Hs^{N-1}_{\nu - 1}} \le \frac{2}{\nu} \norm{F}_{\Hs^N_\nu}.
			\end{equation}
			\item \emph{(One-dimensional $L^p$ Hardy inequality)} For any $1 < p < \infty$, $\beta \in \R$ satisfying $\alpha := p(\beta - 1) + 1 > 0$, and $h \in C_c^\infty([0, \infty))$,
			\begin{equation}\label{eq:hardy-Lp}
				\norm{y_3^{\beta - 1} h}_{L^p(0, \infty)} \le \frac{p}{\alpha} \norm{y_3^\beta h'}_{L^p(0, \infty)}.
			\end{equation}
		\end{enumerate}
	\end{lemma}
	
	\begin{proof}
		For (i), integrate by parts in $y_3$:
		\begin{equation*}
			\int_0^\infty y_3^\beta f^2 \dd y_3 = \frac{1}{\beta+1}\int_0^\infty \partial_{y_3}(y_3^{\beta+1}) f^2 \dd y_3 = -\frac{2}{\beta+1}\int_0^\infty y_3^{\beta+1} f (\partial_{y_3} f) \dd y_3,
		\end{equation*}
		since $y_3^{\beta+1} f^2 \to 0$ as $y_3 \to 0^+$ ($\beta + 1 > 0$) and as $y_3 \to \infty$ (compact support). Applying the Cauchy--Schwarz inequality and dividing by $\norm{y_3^{\beta/2} f}_{L^2}$ proves \eqref{eq:hardy-sub}. Part (ii) is identical using the stated vanishing weighted trace. For (iv), apply (i) to $\partial_{y_3}^k \bpd_{y'}^j F$ with $\beta = k + \nu - 1 > -1$ (valid for all $k \ge 0$ since $\nu > 0$):
		\begin{equation*}
			\norm{y_3^{(k + \nu - 1)/2}\partial_{y_3}^k\bpd_{y'}^j F}_{L^2} \le \frac{2}{k + \nu} \norm{y_3^{(k + 1 + \nu)/2}\partial_{y_3}^{k+1}\bpd_{y'}^j F}_{L^2} \le \frac{2}{\nu}\norm{F}_{\Hs^N_\nu}.
		\end{equation*}
		Summing over $k + j \le N - 1$ gives \eqref{eq:hardy-shift}. Part (iii) follows by iterating (iv). For (v), writing $y_3^{p(\beta - 1)} = y_3^{\alpha - 1} = \alpha^{-1}\partial_{y_3}(y_3^\alpha)$ and integrating by parts (with $y_3^\alpha\abs{h}^p|_{y_3=0} = 0$ since $\alpha > 0$) yields
		\begin{equation*}
			\int_0^\infty y_3^{p(\beta - 1)} \abs{h}^p \dd y_3
			= -\frac{p}{\alpha}\int_0^\infty y_3^\alpha \abs{h}^{p-2} h h' \dd y_3
			\le \frac{p}{\alpha}\norm{y_3^{\beta - 1} h}_{L^p}^{p-1}\norm{y_3^\beta h'}_{L^p}
		\end{equation*}
		by H\"older's inequality with exponents $\frac{p}{p-1}$ and $p$ (since $(\alpha - \beta)\frac{p}{p-1} = p(\beta - 1)$), which proves \eqref{eq:hardy-Lp}.
	\end{proof}
	
	When $\nu_\psi = m - 1 \le 0$ (i.e., $m \le 1$), one still has $\beta = k + m - 1 > -1$ for all $k \ge 0$ in \eqref{eq:hardy-sub}; moreover, for $\widehat{\mathcal{B}}_D = \mathcal{B}_D + \alpha_0 y_3^{-1}\mathcal{R}_D b$, the weight satisfies $y_3^{k+m+2}\abs{y_3^{-1}\mathcal{R}_D}^2 = y_3^{k+m}\abs{\mathcal{R}_D}^2 \le R\, y_3^{k+m-1}\abs{\mathcal{R}_D}^2$ on $\{y_3 \le R\}$ for any fixed $R>0$.
	
	\subsection{Anisotropic degenerate operator and spectral norm equivalence}
	For $\nu>-1$ consider the differential expressions
	\begin{equation}\label{eq:Laniso-def}
		A_\nu g := -y_3^{-\nu}\partial_{y_3}\big(y_3^{\nu+1}\partial_{y_3} g\big) = -\big(y_3\partial_{y_3}^2 g + (\nu + 1)\partial_{y_3} g\big),
		\qquad
		\Laniso f := -A_\nu f + \Delta_{y'} f.
	\end{equation}
	Let $A_\nu$ be the nonnegative operator associated with the
	closure in $L^2(z^\nu\dd z)$ of the form
	\[
	\mathfrak a_\nu(g,h)=\int_0^\infty
	z^{\nu+1}g'(z)\overline{h'(z)}\dd z,
	\qquad g,h\in C_c^\infty([0,\infty)).
	\]
	The form is closable by testing the limit of the derivatives
	on compact subintervals of $(0,\infty)$. Its domain is the
	one-dimensional $\Hs^1_\nu$ by \eqref{eq:face-density}. For
	a smooth test function $g$ the integration by parts has zero
	boundary term since $z^{\nu+1}g'(z)\to0$. Thus $g$ belongs
	to the operator domain and $A_\nu g$ is given by
	\eqref{eq:Laniso-def}. It is again a smooth test function, so
	all integer powers act on this class. This is the natural
	Neumann realization.
	
	Use the tensor sum $-\Laniso=A_\nu-\Delta_{y'}$ of the commuting
	nonnegative self-adjoint operators on the two factors. On smooth
	test functions the following differential identities hold
	\begin{equation}\label{eq:Laniso-intertwine}
		\partial_{y_3}^k (A_\nu g) = A_{\nu+k}(\partial_{y_3}^k g),
		\qquad
		\partial_{y_3}^k \bpd_{y'}^j (\Laniso f) = L_{\nu+k}^{\mathrm{aniso}}(\partial_{y_3}^k \bpd_{y'}^j f)
		\qquad \text{for all } k, j \ge 0.
	\end{equation}
	
	\begin{lemma}[Spectral norm equivalence and interpolation]\label{lem:spectral-equiv}
		Let $\nu > -1$ and let $N \ge 0$ be an integer.
		\begin{enumerate}[label={\rm (\roman*)}]
			\item For every $K \in \mathbb{Z}_{\ge 0}$ and $g \in C_c^\infty([0, \infty))$,
			\begin{equation}\label{eq:spec-1d-exact}
				\norm{A_\nu^{K/2} g}_{L^2((0,\infty), y_3^\nu\dd y_3)}^2 = \norm{\partial_{y_3}^K g}_{L^2((0,\infty), y_3^{\nu+K}\dd y_3)}^2.
			\end{equation}
			\item On $\R^3_+$ one has
			$\operatorname{Dom}((I-\Laniso)^{N/2})=\Hs^N_\nu(\R^3_+)$
			with the norm equivalence
			\begin{equation}\label{eq:spec-norm-equiv}
				\norm{f}_{\Hs^N_\nu(\R^3_+)}^2 \asymp_N \norm{(I - \Laniso)^{N/2} f}_{L^2(\R^3_+, y_3^\nu\dd y)}^2.
			\end{equation}
			\item For noninteger $s\ge0$ use the norm
			$\|(I-\Laniso)^{s/2} f\|_{L^2(z^\nu\dd y)}$ on its domain.
			For $0\le s_0\le s\le s_1$, $s=(1-\vartheta)s_0+\vartheta s_1$,
			$0\le\vartheta\le1$, one has
			\begin{equation}\label{eq:spec-interp}
				\norm{f}_{\Hs^s_\nu(\R^3_+)} \le C_{s_0, s_1, \nu} \norm{f}_{\Hs^{s_0}_\nu(\R^3_+)}^{1 - \vartheta} \norm{f}_{\Hs^{s_1}_\nu(\R^3_+)}^\vartheta.
			\end{equation}
		\end{enumerate}
	\end{lemma}
	
	\begin{proof}
		We prove (i) by induction on $K$. The case $K = 0$ holds directly, and $K = 1$ is $\langle A_\nu g, g\rangle_{L^2(y_3^\nu)} = \int_0^\infty y_3^{\nu+1}\abs{g'}^2\dd y_3$ after integrating by parts (the boundary term $y_3^{\nu+1} g g'|_{y_3=0}$ vanishes since $\nu + 1 > 0$). For $K = 2$, expanding $(A_\nu g)^2$ gives the exact divergence identity
		\begin{align*}
			y_3^\nu (A_\nu g)^2 - y_3^{\nu+2}(g'')^2
			&= y_3^{\nu+2}(g'')^2 + 2(\nu+1)y_3^{\nu+1} g' g'' + (\nu+1)^2 y_3^\nu (g')^2 - y_3^{\nu+2}(g'')^2 \\
			&= \partial_{y_3}\!\Big((\nu+1)y_3^{\nu+1}(g')^2\Big).
		\end{align*}
		Integrating over $(0, \infty)$ (again $y_3^{\nu+1}(g')^2|_{y_3=0} = 0$ since $\nu + 1 > 0$) yields $\norm{A_\nu g}_{L^2(y_3^\nu)}^2 = \norm{g''}_{L^2(y_3^{\nu+2})}^2$. Suppose \eqref{eq:spec-1d-exact} holds for $K$ and all $\nu > -1$. Applying the $K$-step to $A_\nu g$, using \eqref{eq:Laniso-intertwine}, and applying the $K = 2$ identity at weight $\nu + K > -1$ gives
		\begin{align*}
			\norm{A_\nu^{(K+2)/2} g}_{L^2(y_3^\nu)}^2
			&= \norm{A_\nu^{K/2}(A_\nu g)}_{L^2(y_3^\nu)}^2
			= \norm{\partial_{y_3}^K(A_\nu g)}_{L^2(y_3^{\nu+K})}^2 \\
			&= \norm{A_{\nu+K}(\partial_{y_3}^K g)}_{L^2(y_3^{\nu+K})}^2
			= \norm{\partial_{y_3}^{K+2} g}_{L^2(y_3^{\nu+K+2})}^2,
		\end{align*}
		completing the induction for all $K \in \mathbb{Z}_{\ge 0}$.
		
		For (ii), since $A_\nu$ and $-\Delta_{y'}$ commute, taking the tangential Fourier transform $\widehat f(\xi', y_3)$ and using Plancherel's theorem together with \eqref{eq:spec-1d-exact} yields
		\begin{align*}
			\norm{(I - \Laniso)^{N/2} f}_{L^2(\R^3_+, y_3^\nu\dd y)}^2
			&= \int_{\R^2} \Big\langle (1 + \abs{\xi'}^2 + A_\nu)^N \widehat f(\xi', \cdot),\, \widehat f(\xi', \cdot)\Big\rangle_{L^2(y_3^\nu)} \dd\xi' \\
			&= \sum_{k + j \le N} c_{k,j,N} \int_{\R^2} \abs{\xi'}^{2j} \norm{A_\nu^{k/2}\widehat f(\xi', \cdot)}_{L^2(y_3^\nu)}^2 \dd\xi' \\
			&\asymp_N \sum_{k + j \le N} \norm{y_3^{(k+\nu)/2}\partial_{y_3}^k\bpd_{y'}^j f}_{L^2(\R^3_+)}^2
			= \norm{f}_{\Hs^N_\nu(\R^3_+)}^2,
		\end{align*}
		where $c_{k,j,N}>0$ are multinomial coefficients. For (iii)
		apply H\"older's inequality to the spectral measure of $-\Laniso$, using
		$(1+\lambda)^s=(1+\lambda)^{(1-\vartheta)s_0}
		(1+\lambda)^{\vartheta s_1}$. This gives constant one for
		spectral norms and an equivalence constant for derivative norms.
		
		\emph{A common core for the spectral powers.}
		The spectral computations of this subsection apply first on smooth compactly
		supported functions up to the face. To identify their completion
		in the spectral norms we use an invariant family in the normal
		variable. For $a>0$ set $e_a(z)=e^{-az}$. Then
		\begin{equation}\label{eq:normal-exp}
			e^{-t A_\nu}e_a=(1+at)^{-1-\nu}
			\exp\!\left(-\frac{az}{1+at}\right).
		\end{equation}
		Here $e_a$ belongs to the form domain by truncation, and
		integration by parts against the form core gives
		$A_\nu e_a=((1+\nu)a-a^2z)e_a$. The right side of
		\eqref{eq:normal-exp} is a differentiable $L^2(z^\nu\dd z)$
		solution of the heat equation in the operator domain with initial
		value $e_a$. Uniqueness follows from the nonnegative form.
		
		The span of these exponentials is dense in $L^2(z^\nu\dd z)$.
		If $g$ is orthogonal even to $e_1,e_2,\ldots$, push the finite
		measure $g(z)e^{-z}z^\nu\dd z$ forward by $x=e^{-z}$. Every
		polynomial moment vanishes. Polynomial approximation on $[0,1]$
		gives the zero measure, hence $g=0$. Tensoring the exponential
		span with horizontal Schwartz functions gives a dense subspace
		$\mathcal E$ invariant under $e^{t\Laniso}$.
		
		Write $\mathscr{A}_\nu=-\Laniso$ for the nonnegative operator. For any $q\ge0$ and
		$f\in\operatorname{Dom}((1+\mathscr{A}_\nu)^q)$, $e^{-t\mathscr{A}_\nu}f\to f$ in
		the graph norm as $t\downarrow0$ by the spectral theorem.
		At fixed $t>0$, approximate the input in $L^2$ by $\mathcal E$,
		using boundedness of $(1+\mathscr{A}_\nu)^q e^{-t\mathscr{A}_\nu}$. The outputs
		remain in $\mathcal E$. Each can be cut off at radius $R$ with
		convergence in the graph norm of every integer power. Polynomials
		in $z$ times $e_a$ satisfy the same integration by
		parts at zero and are preserved as a class by $A_\nu$. All
		derivatives of these products with Schwartz factors decay rapidly
		at infinity, and the differential expressions of integer powers
		have polynomial coefficients. The product rule thus controls
		every cutoff error. Taking an integer power above $q$ proves
		that $\mathcal D_+$ is a core for every such $q$. Omitting the
		horizontal factor gives the same conclusion for $A_\nu$.
		
		\emph{Identification.}
		The two norms in \eqref{eq:spec-norm-equiv} are equivalent on
		$\mathcal D_+$. Both completions embed in the same weighted
		$L^2$ space. The core property on the spectral side and
		\eqref{eq:face-density} on the derivative side therefore identify
		the two domains. The one-dimensional version follows by expanding
		$(1+A_\nu)^N$ on its core. In particular \eqref{eq:Laniso-intertwine} holds in the
		shifted $L^2$ space for $f\in\Hs^{k+j+2}_\nu$ by approximation.
	\end{proof}
	
	There is also an exact intertwining for the heat flow. For
	$D=\partial_z^k\partial_{y'}^{\beta'}$ and $f\in\Hs^{k+|\beta'|}_\nu$,
	\begin{equation}\label{eq:heat-shift}
		D e^{-t\mathscr{A}_\nu}f=e^{-t\mathscr{A}_{\nu+k}}Df
		\quad\text{in } L^2(z^{\nu+k}\dd y).
	\end{equation}
	On $\mathcal E$ this follows by differentiating
	\eqref{eq:normal-exp}, since each normal derivative contributes
	$-a/(1+at)$. The graph density of $\mathcal E$ just proved gives
	the general case. In particular each individual weighted derivative
	norm contracts, including for $-1<\nu<0$.
	
	\subsection{Weighted supremum estimates in three dimensions}
	\begin{lemma}[Weighted Sobolev--$L^\infty$ embeddings]\label{lem:embeddings}
		Let $d = 3$, $\nu > -1$, $\theta \ge 0$, $R_0 > 0$, and $F \in \Hs^N_\nu(\R^3_+)$.
		\begin{enumerate}[label={\rm (\roman*)}]
			\item For any $N \in \mathbb{Z}$ satisfying
			\begin{equation}\label{eq:embed-cond}
				N > \nu + 2 - 2\theta \qquad \text{and} \qquad N > \frac{3}{2},
			\end{equation}
			one has the embedding on every bounded strip $\R^2\times(0, R_0)$ (and on all of $\R^3_+$ whenever $\theta \le \frac{\nu}{2} + \frac{1}{4}$):
			\begin{equation}\label{eq:embed-est}
				\norm{y_3^\theta F}_{L^\infty(\R^2\times(0, R_0))} \lesssim_{R_0, \nu, \theta, N} \norm{F}_{\Hs^N_\nu(\R^3_+)}.
			\end{equation}
			\item More generally, for any derivative $\partial_{y_3}^p \bpd_{y'}^q F$ of total order $s = p + q$, shifting $(N, \nu) \mapsto (N - s, \nu + p)$ gives
			\begin{equation}\label{eq:embed-deriv}
				\norm{y_3^\theta \partial_{y_3}^p \bpd_{y'}^q F}_{L^\infty(\R^2\times(0, R_0))} \lesssim_{R_0, \nu, \theta, N} \norm{F}_{\Hs^N_\nu(\R^3_+)}
			\end{equation}
			whenever $N > \nu + 2p + q + 2 - 2\theta$ and $N - s > \frac{3}{2}$.
			\item Consequently, if $N > m + 3$ (resp.\ $N > m + 4$, i.e., $N \ge \lfloor m \rfloor + 5$), then for any admissible state $(r, v, b) \in \mathbf{X}^N(M_0, c_0, \delta_b)$, on boxes with $J_\psi^{-1}\le C_0$ and uniform chart margins,
			\begin{equation}\label{eq:AB-embed}
				\begin{gathered}\mathcal{A}(t) \le C(1+\|(r,v,b)\|_{\mathbf H^N})^{6} \quad (N > m + 3),
					\\
					\mathcal{B}(t) \le C(1+\|(r,v,b)\|_{\mathbf H^N})^{6} \quad (N > m + 4),\end{gathered}
			\end{equation}
			where $C$ depends on $c_0, C_0, \delta_b, m, N$, the chart margins, and the number of boxes.
		\end{enumerate}
	\end{lemma}
	
	\begin{proof}
		We first derive one-dimensional heat and subordination bounds
		for $A_\nu$ in the weighted space $L^2(z^\nu\dd z)$, then add
		the two horizontal variables.
		
		\emph{Step 1: Unweighted 1D $L^\infty((0,1])$ bound at integer order $K_0 := \lfloor\nu\rfloor + 2$.}
		Let $u \in C_c^\infty([0, \infty))$. We claim that
		\begin{equation}\label{eq:1d-K0}
			\sup_{0 < y_3 \le 1} \abs{u(y_3)} \lesssim_\nu \norm{u}_{\Hs^{K_0}_\nu(0, \infty)}.
		\end{equation}
		First, by the fundamental theorem of calculus, $u(y_3) = u(2) - \int_{y_3}^2 u'(s)\dd s$, and standard 1D Sobolev embedding on $[1, 2]$ gives $\abs{u(2)} \lesssim \norm{u}_{H^1(1, 2)} \lesssim_\nu \norm{u}_{\Hs^{K_0}_\nu(0, \infty)}$ (since $K_0 \ge 1$ and $s \asymp 1$ on $[1, 2]$). To bound $\int_{y_3}^2 \abs{u'(s)}\dd s$ for $y_3 \in (0, 1]$:
		\begin{itemize}[leftmargin=1.6em]
			\item If $\nu \in (-1, 0)$, then $K_0 = 1$, and the Cauchy--Schwarz inequality gives
			\begin{equation*}
				\int_{y_3}^2 \abs{u'(s)}\dd s
				\le \left(\int_0^2 s^{-(\nu+1)}\dd s\right)^{1/2}\norm{s^{(\nu+1)/2} u'}_{L^2(0,\infty)}
				\lesssim_\nu \norm{u}_{\Hs^1_\nu(0,\infty)}.
			\end{equation*}
			\item If $\nu \ge 0$ and $\nu \notin \mathbb{Z}$, set $r_0 := \lfloor\nu + 1\rfloor \ge 1$, so $\tilde\nu := \nu - r_0 \in (-1, 0)$ and $K_0 - r_0 = 1$. Iterating \eqref{eq:hardy-shift} $r_0$ times gives $\norm{u}_{\Hs^1_{\tilde\nu}} \lesssim_\nu \norm{u}_{\Hs^{K_0}_\nu}$, reducing to the previous case.
			\item If $\nu \in \mathbb{Z}_{\ge 0}$, set $r_0 := \nu$, so $\tilde\nu = 0$ and $K_0 - r_0 = 2$. Iterating \eqref{eq:hardy-shift} $r_0$ times gives $\norm{u}_{\Hs^2_0} \lesssim_\nu \norm{u}_{\Hs^{K_0}_\nu}$, and applying \eqref{eq:hardy-sub} with $\beta = 0$ to $u'$ gives $\norm{u'}_{L^2(0,2)} \le 2\norm{s u''}_{L^2(0,\infty)} \le 2\norm{u}_{\Hs^2_0}$, whence $\int_{y_3}^2 \abs{u'(s)}\dd s \le \sqrt{2}\norm{u'}_{L^2(0,2)} \lesssim_\nu \norm{u}_{\Hs^{K_0}_\nu}$.
		\end{itemize}
		
		\emph{Step 2: Weighted $L^\infty$ bound for $y_3^\theta e^{-\tau A_\nu} h$ on $(0, R_0)$ from $L^2((0,\infty), y_3^\nu\dd y_3)$.}
		For any $\tau > 0$ and $h \in L^2((0,\infty), y_3^\nu\dd y_3)$, set $u_\tau := e^{-\tau A_\nu} h$. By the spectral theorem for $A_\nu \ge 0$ and Lemma~\ref{lem:spectral-equiv}(i), for every $K \in \mathbb{Z}_{\ge 0}$,
		\begin{equation}\label{eq:heat-Anu}
			\norm{u_\tau}_{\Hs^K_\nu(0,\infty)} \lesssim_K (1 + \tau^{-K/2}) \norm{h}_{L^2(y_3^\nu)},
			\qquad
			\norm{A_\nu^{K/2} u_\tau}_{L^2(y_3^\nu)} \le C_K \tau^{-K/2}\norm{h}_{L^2(y_3^\nu)}.
		\end{equation}
		We bound $y_3^\theta \abs{u_\tau(y_3)}$ on $(0, R_0)$ in two regimes (using the scaling $y_3 = \tau \tilde y_3$, under which $A_\nu$ rescales as $\tau^{-1} A_\nu^{\tilde y_3}$ and $\norm{g(\tau\cdot)}_{L^2(\tilde y_3^\nu)} = \tau^{-(\nu+1)/2}\norm{g}_{L^2(y_3^\nu)}$):
		\begin{itemize}[leftmargin=1.6em]
			\item \emph{Boundary regime $0 < y_3 \le \tau$:} Setting $\tilde u(\tilde y_3) := u_\tau(\tau\tilde y_3)$ ($\tilde y_3 \in (0, 1]$), applying \eqref{eq:1d-K0} to $\tilde u$, and using \eqref{eq:heat-Anu} gives
			\begin{equation*}
				y_3^\theta \abs{u_\tau(y_3)}
				\le \tau^\theta \sup_{\tilde y_3 \in (0, 1]} \abs{\tilde u(\tilde y_3)}
				\lesssim_\nu \tau^\theta \sum_{k=0}^{K_0} \tau^{k/2 - (\nu+1)/2}\norm{A_\nu^{k/2} u_\tau}_{L^2(y_3^\nu)}
				\lesssim_\nu \tau^{\theta - \frac{\nu+1}{2}} \norm{h}_{L^2(y_3^\nu)}.
			\end{equation*}
			\item \emph{Interior regime $\tau < y_3 \le R_0$:} Let $\ell := (\tau y_3)^{1/2} \in (\tau, y_3)$. On the interval $I(y_3) := [y_3 - \frac{1}{2}\ell, y_3 + \frac{1}{2}\ell] \subset [\frac{1}{2} y_3, \frac{3}{2} y_3]$, the standard 1D Gagliardo--Nirenberg inequality yields
			\begin{equation*}
				\abs{u_\tau(y_3)}^2
				\lesssim \ell^{-1}\norm{u_\tau}_{L^2(I(y_3))}^2 + \norm{u_\tau}_{L^2(I(y_3))}\norm{\partial_{y_3} u_\tau}_{L^2(I(y_3))}.
			\end{equation*}
			Since $s \asymp y_3$ on $I(y_3)$, converting to weighted norms gives $\norm{u_\tau}_{L^2(I(y_3))} \lesssim y_3^{-\nu/2}\norm{u_\tau}_{L^2(y_3^\nu)}$ and $\norm{\partial_{y_3} u_\tau}_{L^2(I(y_3))} \lesssim y_3^{-(\nu+1)/2}\norm{A_\nu^{1/2} u_\tau}_{L^2(y_3^\nu)} \lesssim y_3^{-(\nu+1)/2}\tau^{-1/2}\norm{h}_{L^2(y_3^\nu)}$. Substituting $\ell = (\tau y_3)^{1/2}$ gives
			\begin{equation*}
				y_3^\theta \abs{u_\tau(y_3)}
				\lesssim \tau^{-1/4} y_3^{\theta - \frac{\nu}{2} - \frac{1}{4}} \norm{h}_{L^2(y_3^\nu)}.
			\end{equation*}
			If $\theta \le \frac{\nu}{2} + \frac{1}{4}$, then $y_3 \ge \tau$ implies $y_3^{\theta - \nu/2 - 1/4} \le \tau^{\theta - \nu/2 - 1/4}$ and the bound reduces to $\tau^{\theta - (\nu+1)/2}\norm{h}_{L^2(y_3^\nu)}$ on the half-line. If $\theta > \frac{\nu}{2} + \frac{1}{4}$, then $y_3 \le R_0$ gives $R_0^{\theta - \nu/2 - 1/4}\tau^{-1/4}\norm{h}_{L^2(y_3^\nu)}$.
		\end{itemize}
		Combining both regimes, for all $\tau > 0$ and $y_3 \in (0, R_0)$,
		\begin{equation}\label{eq:heat-Linf}
			\norm{y_3^\theta e^{-\tau A_\nu} h}_{L^\infty(0, R_0)} \lesssim_{R_0, \nu, \theta} \big(\tau^{\theta - \frac{\nu+1}{2}} + \tau^{-1/4}\big)\norm{h}_{L^2(y_3^\nu)}.
		\end{equation}
		
		\emph{Step 3: Fractional 1D embedding via Gamma subordination.}
		Let $s \in \R$ satisfy $s > \max(\nu + 1 - 2\theta, \frac{1}{2})$. For any $g \in C_c^\infty([0,\infty))$, write $g = (I + A_\nu)^{-s/2} h$ with $h := (I + A_\nu)^{s/2} g \in L^2(y_3^\nu)$. Using the subordination identity
		\begin{equation*}
			(I + A_\nu)^{-s/2} h = \frac{1}{\Gamma(s/2)}\int_0^\infty \tau^{\frac{s}{2} - 1} e^{-\tau} \big(e^{-\tau A_\nu} h\big)\dd\tau
		\end{equation*}
		and \eqref{eq:heat-Linf}, we obtain
		\begin{align}
			\norm{y_3^\theta g}_{L^\infty(0, R_0)}
			&\lesssim_{R_0, \nu, \theta, s} \left(\int_0^\infty \Big(\tau^{\frac{s - (\nu + 1 - 2\theta)}{2} - 1} + \tau^{\frac{s - 1/2}{2} - 1}\Big) e^{-\tau}\dd\tau\right)\norm{(I + A_\nu)^{s/2} g}_{L^2(y_3^\nu)} \nonumber \\
			&\lesssim \norm{(I + A_\nu)^{s/2} g}_{L^2(y_3^\nu)}, \label{eq:1d-frac-embed}
		\end{align}
		since both exponents $\frac{s - (\nu + 1 - 2\theta)}{2}$ and $\frac{s - 1/2}{2}$ are strictly positive.
		
		\emph{Step 4: Three-dimensional embedding and verification of $\mathcal{A}, \mathcal{B}$.}
		First assume $F \in \mathcal D_+$, so that $\widehat F(\xi', \cdot) \in C_c^\infty([0, \infty))$ for every $\xi' \in \R^2$. Fix $\varepsilon \in \big(0, N - \max(\nu + 2 - 2\theta, \frac{3}{2})\big)$ and set $s := N - 1 - \varepsilon > \max(\nu + 1 - 2\theta, \frac{1}{2})$. Taking the tangential Fourier transform $\widehat F(\xi', y_3)$, applying the Cauchy--Schwarz inequality in $\xi' \in \R^2$ and \eqref{eq:1d-frac-embed} to $\widehat F(\xi', \cdot)$ yields
		\begin{align*}
			\norm{y_3^\theta F}_{L^\infty(\R^2\times(0, R_0))}^2
			&\lesssim \left(\int_{\R^2} \langle\xi'\rangle^{-2 - 2\varepsilon}\dd\xi'\right) \int_{\R^2} \langle\xi'\rangle^{2 + 2\varepsilon} \norm{y_3^\theta \widehat F(\xi', \cdot)}_{L^\infty(0, R_0)}^2 \dd\xi' \\
			&\lesssim_\varepsilon \int_{\R^2} \langle\xi'\rangle^{2 + 2\varepsilon} \norm{(I + A_\nu)^{s/2} \widehat F(\xi', \cdot)}_{L^2(y_3^\nu)}^2 \dd\xi'.
		\end{align*}
		Here $\langle\xi'\rangle := (1 + \abs{\xi'}^2)^{1/2}$. Since $\langle\xi'\rangle^{2 + 2\varepsilon}(1 + \lambda)^{N - 1 - \varepsilon} \le (1 + \lambda + \abs{\xi'}^2)^N$ for all $\lambda \ge 0$ and $\xi' \in \R^2$ (as $1 + \varepsilon + (N - 1 - \varepsilon) = N$ and $1 + \lambda \le 1 + \lambda + \abs{\xi'}^2$), the spectral theorem and Lemma~\ref{lem:spectral-equiv}(ii) give
		\begin{equation*}
			\norm{y_3^\theta F}_{L^\infty(\R^2\times(0, R_0))}^2
			\lesssim \norm{(I - \Laniso)^{N/2} F}_{L^2(\R^3_+, y_3^\nu\dd y)}^2
			\lesssim \norm{F}_{\Hs^N_\nu(\R^3_+)}^2.
		\end{equation*}
		For general $F \in \Hs^N_\nu(\R^3_+)$, approximating by $F_j \in \mathcal D_+$ via \eqref{eq:face-density} and passing to an almost-everywhere convergent subsequence on compact subsets of $\R^2\times(0, R_0)$ (or of $\R^3_+$ when $\theta \le \frac{\nu}{2} + \frac{1}{4}$) yields \eqref{eq:embed-est}. Part (ii) follows by applying (i) to $\partial_{y_3}^p\bpd_{y'}^q F \in \Hs^{N-s}_{\nu+p}$.
		
		To verify (iii) in $d = 3$ using \eqref{eq:embed-deriv} with $\nu_\psi = m-1$, $\nu_v = m$, $\nu_b = m+2$ and the chain rule \eqref{eq:dpsi-def}:
		\begin{itemize}[leftmargin=1.8em]
			\item For $\mathcal{A}(t)$:
			\begin{align*}
				\nabla_y \psi &: (\nu, p, q, \theta) = (m-1, 1, 0, 0) \implies N > (m-1) + 2 + 2 = m + 3,\\
				r^{1/2}\nabla v &: (m, 1, 0, \tfrac{1}{2}) \implies N > m + 2 + 2 - 1 = m + 3,\\
				r^{1/2} b &: (m+2, 0, 0, \tfrac{1}{2}) \implies N > (m+2) + 2 - 1 = m + 3,\\
				r^{3/2}\nabla b &: (m+2, 1, 0, \tfrac{3}{2}) \implies N > (m+2) + 2 + 2 - 3 = m + 3.
			\end{align*}
			\item For $\mathcal{B}(t)$:
			\begin{align*}
				\bpd\nabla_y\psi &: (m-1, 1, 1, 0) \implies N > (m-1) + 2 + 1 + 2 = m + 4,\\
				y_3^{1/2}\partial_{y_3}^2\psi &: (m-1, 2, 0, \tfrac{1}{2}) \implies N > (m-1) + 4 + 2 - 1 = m + 4,\\
				\bpd^2 v &: (m, 0, 2, 0) \implies N > m + 0 + 2 + 2 = m + 4,\\
				y_3^{1/2}\bpd\partial_{y_3} v &: (m, 1, 1, \tfrac{1}{2}) \implies N > m + 2 + 1 + 2 - 1 = m + 4,\\
				y_3^{1/2}\bpd b &: (m+2, 0, 1, \tfrac{1}{2}) \implies N > (m+2) + 0 + 1 + 2 - 1 = m + 4,\\
				y_3\bpd^2 b &: (m+2, 0, 2, 1) \implies N > (m+2) + 0 + 2 + 2 - 2 = m + 4,\\
				y_3^{3/2}\bpd\partial_{y_3} b &: (m+2, 1, 1, \tfrac{3}{2}) \implies N > (m+2) + 2 + 1 + 2 - 3 = m + 4,\\
				\nabla v &: (m, 1, 0, 0) \implies N > m + 2 + 2 = m + 4,\\
				r\nabla^2 v &: (m, 2, 0, 1) \implies N > m + 4 + 2 - 2 = m + 4,\\
				b &: (m+2, 0, 0, 0) \implies N > (m+2) + 2 = m + 4,\\
				r\nabla b &: (m+2, 1, 0, 1) \implies N > (m+2) + 2 + 2 - 2 = m + 4,\\
				r^2\nabla^2 b &: (m+2, 2, 0, 2) \implies N > (m+2) + 4 + 2 - 4 = m + 4.
			\end{align*}
		\end{itemize}
		All mixed and purely tangential terms have thresholds $\le m+4$.
		On the interior chart $U_0$, $r\asymp1$.
		For the bound on $\mathcal A$, use
		$H^N(U_0)\hookrightarrow W^{1,\infty}(U_0)$ when $N>m+3$.
		For the bound on $\mathcal B$, use
		$H^N(U_0)\hookrightarrow W^{2,\infty}(U_0)$ when $N>m+4$.
		The polynomial bound in \eqref{eq:AB-embed} follows by expanding $L_iL_j f$: the terms are second derivatives with at most two slope coefficients, or first derivatives multiplied by a differentiated coefficient and at most one further slope coefficient. Here $J^{-1}$ is bounded independently by $C_0$ and $\sqrt z\,\psi_{zz}$ is used whenever a normal derivative falls on $J$. The same pointwise bounds apply to unconstrained states with the same geometric hypotheses.
	\end{proof}
	
	\subsection{Weighted interpolation and tame estimates}
	
	\begin{proposition}[Weighted Gagliardo--Nirenberg and tame Moser estimates]\label{prop:moser}
		Write $z=y_3$. All estimates are componentwise.
		\begin{enumerate}[label={\rm (\roman*)}]
			\item \emph{(Weighted Gagliardo--Nirenberg estimate)}
			Let $M\ge1$ be an integer, $0\le s=k+j\le M$, $a\ge0$ and
			$2b>-1$. If $F\in\Hs^M_{2b}$ and $z^a F\in L^\infty$, set
			$c=(1-s/M)a+(s/M)b+k/2$. With $2M/s=\infty$ at $s=0$,
			one has
			\begin{equation}\label{eq:wGN}
				\norm{y_3^c \partial_{y_3}^k \bpd_{y'}^j F}_{L^{2M/s}(\R^3_+)} \lesssim \norm{y_3^a F}_{L^\infty(\R^3_+)}^{1 - \frac{s}{M}} \Big(\sum_{k'+j'=M}\norm{y_3^{b + k'/2}\partial_{y_3}^{k'}\bpd_{y'}^{j'} F}_{L^2(\R^3_+)}\Big)^{\frac{s}{M}},
			\end{equation}
			and in the $\Hs^M_\nu$ norm (setting $a = \theta$ and $b = \frac{\nu}{2}$),
			\begin{equation}\label{eq:wGN-HN}
				\norm{y_3^{\theta(1 - s/M) + \frac{\nu}{2}\cdot\frac{s}{M} + \frac{k}{2}} \partial_{y_3}^k \bpd_{y'}^j F}_{L^{2M/s}(\R^3_+)} \lesssim \norm{y_3^\theta F}_{L^\infty(\R^3_+)}^{1 - s/M} \norm{F}_{\Hs^M_\nu(\R^3_+)}^{s/M}.
			\end{equation}
			For $F_\lambda(y',z)=F(\lambda^{1/2}y',\lambda z)$ the two
			sides of \eqref{eq:wGN} scale with exponent
			$-(1-s/M)a+(s/M)(M/2-b-1)$. The inhomogeneous bound
			\eqref{eq:wGN-HN} follows by including the lower orders.
			\item \emph{(A split product on a bounded strip)}
			Let $D_i=\partial_z^{k_i}\partial_{y'}^{\beta_i}$, with
			$d_i=k_i+|\beta_i|\ge1$, $d=d_1+d_2\le N$, $k=k_1+k_2$.
			Write $D_i=\widetilde D_i\partial_{\ell_i}$,
			$\epsilon_i=\mathbf{1}_{\ell_i=3}$ and
			$g_i=\partial_{\ell_i}F_i$. Put $M=d-2$ and
			$Q_R=\R^2\times(0,R)$. For any $\alpha_i\ge0$, $\lambda_i>-1$
			and $\nu>-1$ satisfying
			\begin{equation}\label{eq:tame-balance}
				2\alpha_1+\lambda_2\le\nu+\epsilon_1+\epsilon_2,\qquad
				2\alpha_2+\lambda_1\le\nu+\epsilon_1+\epsilon_2 ,
			\end{equation}
			one has
			\begin{equation}\label{eq:tame-prod}
					\|z^{(k+\nu)/2}(D_1F_1)(D_2F_2)\|_{L^2(Q_R)}
					\lesssim \|z^{\alpha_1}g_1\|_\infty\|g_2\|_{\Hs^M_{\lambda_2}}+\|z^{\alpha_2}g_2\|_\infty\|g_1\|_{\Hs^M_{\lambda_1}} .
			\end{equation}
			Here the right side uses half-space norms, assumed finite, and
			the constant may depend on $R$, the orders and the weights.
			The indices $\lambda_i$ are those of the extracted derivatives
			themselves. For example, extracting a normal derivative from a
			field of index $\nu_i$ gives $\lambda_i=\nu_i+1$ before any
			Hardy shift. Summation over a finite Leibniz expansion is allowed
			when the conditions hold for each split.
			\item \emph{(Tame composition / Moser estimate for $J_\psi^{-1}$ and $\partial_{y_a}\psi J_\psi^{-1}$)} Assume $c_0/2 \le J_\psi^{-1} \le C_0$ and $\norm{\nabla_y\psi}_{L^\infty} \le \mathcal{A}_{\mathrm{pv}}$. For any $D = \partial_{y_3}^k \bpd_{y'}^j$ with $1 \le k + j \le N$:
			\begin{equation}\label{eq:moser-J}
				\norm{y_3^{(k+m)/2} D(J_\psi^{-1})}_{L^2(\mathcal{U}_\nu)} + \norm{y_3^{(k+m)/2} D(J_\psi^{-1}\partial_{y_a}\psi)}_{L^2(\mathcal{U}_\nu)} \le C(\mathcal{A}_{\mathrm{pv}})\norm{\psi}_{\Hs^{N+1}_{m-1}},
			\end{equation}
			and without shifting $N$: for $1 \le k + j \le N - 1$,
			\begin{equation}\label{eq:moser-J-N}
				\begin{gathered}\norm{y_3^{(k+m)/2} D(J_\psi^{-1})}_{L^2(\mathcal{U}_\nu)} \le C(\mathcal{A}_{\mathrm{pv}})\norm{\psi}_{\Hs^N_{m-1}},
					\\
					\norm{y_3^{(k+m)/2} D(J_\psi^{-1}\partial_{y_a}\psi)}_{L^2(\mathcal{U}_\nu)} \le C(\mathcal{A}_{\mathrm{pv}})\norm{\psi}_{\Hs^N_{m-1}}.\end{gathered}
			\end{equation}
		\end{enumerate}
	\end{proposition}
	
	\begin{proof}
		We first prove (i) for $F\in\mathcal D_+$. The cases
		$s=0,M$ are immediate and include all possibilities when $M=1$.
		Set $p_s := 2M/s$ ($1 \le s \le M-1$), $p_0 := \infty$, $p_M := 2$, and $\gamma_{s,k} := \big(1 - \frac{s}{M}\big) a + \frac{s}{M} b + \frac{k}{2}$, and define $Q_s := \max_{k+|\beta|=s}\norm{y_3^{\gamma_{s,k}}\partial_{y_3}^k\partial_{y'}^\beta F}_{L^{p_s}(\R^3_+)}$ for $0 \le s \le M$. We claim the three-term multiplicative inequality
		\begin{equation}\label{eq:Qs-convex}
			Q_s^2 \le C_{M,a,b} Q_{s-1} Q_{s+1} \qquad \text{for every } 1 \le s \le M - 1.
		\end{equation}
		Fix $1 \le s \le M-1$ and $k + j = s$.
		\begin{itemize}[leftmargin=1.6em]
			\item If $k \ge 1$, set $g := \partial_{y_3}^{k-1}\bpd_{y'}^j F$ and note that $p_s\gamma_{s,k} = \frac{2(M-s)}{s} a + 2b + \frac{Mk}{s} \ge 2b + \frac{M}{s} > 2b + 1 > 0$ (since $a \ge 0$, $2b > -1$, and $M > s$). Integrating by parts in $y_3$ (with vanishing boundary term at $y_3 = 0$ since $p_s\gamma_{s,k} > 0$) gives
			\begin{align*}
				\int_{\R^3_+} y_3^{p_s\gamma_{s,k}}|g'|^{p_s}\dd y
				&=-p_s\gamma_{s,k}\int_{\R^3_+}
				g\,y_3^{p_s\gamma_{s,k}-1}|g'|^{p_s-2}g'\dd y\\
				&\quad -(p_s-1)\int_{\R^3_+}
				g\,y_3^{p_s\gamma_{s,k}}|g'|^{p_s-2}g''\dd y ,
			\end{align*}
			where primes denote normal derivatives.
			Notice that $\frac{1}{p_{s-1}} + \frac{p_s - 2}{p_s} + \frac{1}{p_{s+1}} = \frac{s-1}{2M} + 1 - \frac{2s}{2M} + \frac{s+1}{2M} = 1$ and $\gamma_{s-1,k-1} + (p_s - 2)\gamma_{s,k} + \gamma_{s+1,k+1} = p_s\gamma_{s,k}$ (since $\gamma_{s,k}$ is affine in $(s, k)$). Applying H\"older's inequality with exponents $(p_{s-1}, \frac{p_s}{p_s - 2}, p_{s+1})$ and dividing by $\norm{y_3^{\gamma_{s,k}}\partial_{y_3} g}_{L^{p_s}}^{p_s - 2}$ gives
			\begin{equation*}
				\norm{y_3^{\gamma_{s,k}}\partial_{y_3} g}_{L^{p_s}}^2
				\lesssim_{M,a,b} \norm{y_3^{\gamma_{s-1,k-1}} g}_{L^{p_{s-1}}} \Big(\norm{y_3^{\gamma_{s+1,k+1}}\partial_{y_3}^2 g}_{L^{p_{s+1}}} + \norm{y_3^{\gamma_{s+1,k+1} - 1}\partial_{y_3} g}_{L^{p_{s+1}}}\Big).
			\end{equation*}
			For the second term inside the parentheses, we check the $L^{p_{s+1}}$ Hardy exponent \eqref{eq:hardy-Lp} with $p = p_{s+1} = \frac{2M}{s+1}$ and $\beta = \gamma_{s+1,k+1}$:
			\begin{equation*}
				p_{s+1}(\gamma_{s+1,k+1} - 1) + 1 = \frac{2(M - s - 1)}{s + 1} a + 2b + 1 + \frac{M(k - 1)}{s + 1} \ge 2b + 1 > 0
			\end{equation*}
			because $a\ge0$, $k\ge1$, $s+1\le M$ and $2b>-1$.
			Thus \eqref{eq:hardy-Lp} gives
			\[
			\|y_3^{\gamma_{s+1,k+1}-1}\partial_{y_3}g\|_{L^{p_{s+1}}}
			\lesssim \|y_3^{\gamma_{s+1,k+1}}\partial_{y_3}^2g\|_{L^{p_{s+1}}}
			\le Q_{s+1},
			\]
			which proves \eqref{eq:Qs-convex} in this case.
			\item If $k = 0$ ($j = s \ge 1$), write $\partial_{y_3}^0\bpd_{y'}^s F = \partial_{y_a}\tilde g$ ($a \in \{1, 2\}$) and integrate by parts in $y_a$ (which carries no boundary term and no weight derivative): H\"older's inequality with exponents $(p_{s-1}, \frac{p_s}{p_s - 2}, p_{s+1})$ and $\gamma_{s-1,0} + (p_s - 2)\gamma_{s,0} + \gamma_{s+1,0} = p_s\gamma_{s,0}$ gives the corresponding component bound with constant $p_s-1$. Taking the maximum over all components gives \eqref{eq:Qs-convex}.
		\end{itemize}
		For a nonzero test function every $Q_s$ is positive, since
		vanishing of all derivatives of a fixed order would make the
		function a compactly supported polynomial. Taking logarithms
		in \eqref{eq:Qs-convex} with $C=C_{M,a,b}\ge1$, the sequence
		$\log Q_s-\tfrac12s(M-s)\log C$ is convex. Therefore
		\[
		Q_s\le C^{s(M-s)/2} Q_0^{1-s/M}Q_M^{s/M}.
		\]
		This proves \eqref{eq:wGN} on $\mathcal D_+$, including
		$F=0$. For $F\in\Hs^M_{2b}$ with $z^a F$ bounded,
		take the approximants of \eqref{eq:face-density}. Their top
		weighted $L^2$ derivatives converge strongly and their weighted
		suprema are bounded by that of $F$. On compact subsets of the
		open half-space all derivatives through order $M$ converge in
		$L^2$. A subsequence converges almost everywhere by exhaustion.
		Fatou's lemma for $0<s<M$ now gives \eqref{eq:wGN} for $F$,
		with the endpoint bounds immediate. The same proof yields
		\eqref{eq:wGN-HN}. It applies to differences of functions with
		their own weighted supremum bounds.
		
		For (ii) at $d=2$ use \eqref{eq:tame-balance} directly with one
		factor in the weighted supremum and the other in weighted $L^2$.
		Suppose $d>2$. Set $\theta_i=(d_i-1)/M$, so that
		$\theta_1+\theta_2=1$. Part (i) applied to $g_i$ gives a bound
		for $z^{w_i/2}\widetilde D_i g_i$ in $L^{2/\theta_i}$, with
		\[
		w_i=k_i-\epsilon_i+2\alpha_i(1-\theta_i)+\lambda_i\theta_i .
		\]
		The endpoints $\theta_i=0,1$ mean the given supremum and Sobolev
		bounds. Thus
		\[
		w_1+w_2=k-\epsilon_1-\epsilon_2+
		(2\alpha_1+\lambda_2)\theta_2+
		(2\alpha_2+\lambda_1)\theta_1\le k+\nu .
		\]
		The surplus power $z^{(k+\nu-w_1-w_2)/2}$ is bounded on $Q_R$.
		H\"older's inequality then gives the geometric mean of the two products on the
		right of \eqref{eq:tame-prod} with exponents $\theta_2,\theta_1$.
		Young's inequality finishes the proof of (ii).
		
		For (iii), apply the Fa\`a di Bruno formula to $D(J_\psi^{-1}) = \sum c_\gamma J_\psi^{-1-\ell} \prod_{i=1}^\ell D_i(J_\psi)$, where $D_1 + \dots + D_\ell = D$, $\abs{D_i} \ge 1$, and $c_0/2 \le J_\psi^{-1} \le C_0$ gives $\abs{J_\psi^{-1-\ell}} \le C(\mathcal{A}_{\mathrm{pv}})$. Let $S \in \{N, N + 1\}$ with $1 \le \abs{D} \le S - 1$ (so $S = N$ gives \eqref{eq:moser-J-N} and $S = N + 1$ gives \eqref{eq:moser-J}).
		\begin{itemize}[leftmargin=1.6em]
			\item For $\ell = 1$, $J_\psi^{-2} D(J_\psi) = -J_\psi^{-2} D\partial_{y_3}\psi$ has order $\abs{D} + 1 \le S$ and weight $y_3^{(k+m)/2} = y_3^{((k+1)+(m-1))/2}$, bounded directly by $C(\mathcal{A}_{\mathrm{pv}})\norm{\psi}_{\Hs^S_{m-1}}$.
			\item For $\ell \ge 2$ ($2 \le \abs{D} \le S - 1$), let $k_i$ be the number of normal derivatives in $D_i$ (so $\sum_{i=1}^\ell k_i = k$). Applying \eqref{eq:wGN-HN} to $F = J_\psi \in \Hs^{S-1}_m(\mathcal{U}_\nu)$ with $M = \abs{D}$, $s_i = \abs{D_i}$, $\theta = 0$ (using $\norm{J_\psi}_{L^\infty} \le \mathcal{A}_{\mathrm{pv}}$), and $p_i = 2\abs{D}/\abs{D_i}$ (noting $\sum_{i=1}^\ell \frac{1}{p_i} = \frac{1}{2}$), the weights $\beta_i := \frac{m}{2}\frac{\abs{D_i}}{\abs{D}} + \frac{k_i}{2}$ sum identically to $\sum_{i=1}^\ell \beta_i = \frac{m}{2} + \frac{k}{2} = \frac{k+m}{2}$. H\"older's inequality therefore gives
			\begin{equation*}
				\norm{y_3^{(k+m)/2}\prod_{i=1}^\ell D_i(J_\psi)}_{L^2}
				\le \prod_{i=1}^\ell \norm{y_3^{\beta_i} D_i(J_\psi)}_{L^{p_i}}
				\lesssim \norm{J_\psi}_{L^\infty}^{\ell - 1}\norm{J_\psi}_{\Hs^{\abs{D}}_m}
				\le C(\mathcal{A}_{\mathrm{pv}})\norm{\psi}_{\Hs^S_{m-1}}.
			\end{equation*}
		\end{itemize}
		Finally, for $J_\psi^{-1}\partial_{y_a}\psi$ ($1 \le \abs{D} \le S - 1$), write
		\begin{equation*}
			D(J_\psi^{-1}\partial_{y_a}\psi) = J_\psi^{-1} D\partial_{y_a}\psi + (DJ_\psi^{-1})\partial_{y_a}\psi + \sum_{\abs{D_1},\abs{D_2}\ge 1} c_{D_1,D_2}(D_1 J_\psi^{-1})(D_2\partial_{y_a}\psi).
		\end{equation*}
		For the endpoint terms use the supremum bounds and the estimate
		just proved. On a box of height $R$, 
		$\|\partial_{y_a}\psi\|_{\Hs^{S-1}_m}\le
		R^{1/2}\|\psi\|_{\Hs^S_{m-1}}$. Moreover,
		$J_\psi^{-1}\le C_0^2 J_\psi$ pointwise, so the zeroth order
		weighted norm of the reciprocal is bounded by
		$C_0^2\|J_\psi\|_{L^2(z^m\dd y)}$. Together with the
		positive-order bounds this controls its full $\Hs^{S-1}_m$
		norm by $C(\mathcal A_{\mathrm{pv}})\|\psi\|_{\Hs^S_{m-1}}$.
		For each intermediate product use \eqref{eq:wGN-HN} on both
		factors with $\theta=0$, $\nu=m$ and $M=\abs{D}$. The two
		Sobolev exponents sum to one and the two weight exponents sum
		to $(k+m)/2$. Taking $S=N$ proves \eqref{eq:moser-J-N} and
		taking $S=N+1$ proves \eqref{eq:moser-J}.
		For weak profiles, weak differentiation on $z>0$ yields the same
		formulas by interior smooth approximation, and the weighted estimates
		bound every term up to the face.
	\end{proof}
	
	\subsection{Localization and changes of chart}\label{subsec:chart-trans}
	All local estimates in this subsection hold on product boxes up to $z=0$.
	We use fixed inner boxes covering the state and slightly larger boxes
	on which the charts are defined, with uniform margins. On a box the
	inhomogeneous versions of \eqref{eq:hardy-shift} and \eqref{eq:wGN-HN}
	follow by extension. Extend across lateral faces by finite linear
	combinations of reflected values matching derivatives through order
	$N$, and across the upper face inside $z\asymp1$, then multiply by a
	cutoff. The lateral extensions preserve $z$ and the upper extension
	has comparable weights.
	The one-dimensional matching coefficients solve
	$\sum_{j=1}^{N+1}a_j(-j)^i=1$ for $0\le i\le N$, an invertible
	Vandermonde system.
	
	On a boundary-to-boundary
	overlap the change of coordinates has the form
	$Y=(\Pi(y',\psi),z)$, with $\Pi:\R^3\to\R^2$ affine, bounded first derivatives and
	bounded inverse differential by transversality. The new height is an
	affine combination of $y',\psi$ composed with $Y^{-1}$. The new fields
	are $v,b$ composed with $Y^{-1}$ up to constant rotations.
	After pulling the differentiated expressions back by $Y$, each positive
	order $d$ derivative of a transformed field $f$ is a sum of products
	of derivatives of the original $f$ and $\psi$, with bounded smooth
	functions of the first derivatives of $\psi$ as coefficients.
	There is one factor from $f$ and the others are geometric. For the
	height an affine coordinate may serve as $f$. The orders $d_i\ge1$
	and normal counts $k_i$ of these factors satisfy
	\[
	\sum_i(d_i-1)=d-1,\qquad \sum_i k_i\le k ,
	\]
	where first derivatives in coefficients are counted when needed.
	A new tangential derivative uses only old tangential derivatives,
	and a new normal derivative uses $\partial_z$ plus a tangential field.
	The coefficient of the latter field is linear in $\psi_z$ with a
	smooth function of $\bpd\psi$ as multiplier. Differentiating an inverse
	matrix uses $\partial A^{-1}=-A^{-1}(\partial A)A^{-1}$.
	These rules prove the counts by induction, discarding undifferentiated
	bounded first derivatives only when they are no longer differentiated.
	
	Assign offsets $t_\psi=0,t_v=1,t_b=3$. Extract one derivative from each
	factor, of normal count $\epsilon_i=0$ or $1$. For $d>1$, set
	$\theta_i=(d_i-1)/(d-1)$. Apply \eqref{eq:wGN-HN} to that first derivative
	with low weight $t_i/2$ and high index $m-1+t_i+\epsilon_i$.
	Its required doubled weight is
	\[
	k_i-\epsilon_i+t_i+\theta_i(m-1+\epsilon_i).
	\]
	Their sum is at most $k+t_f+m-1$ since $\sum\theta_i=1$,
	and the reciprocal Lebesgue exponents sum to $1/2$.
	The case $d=1$ follows from the bounded differential and
	$\|\smash{z^{t_f/2}}\nabla_y f\|_\infty\le C(\mathcal A)$.
	Zeroth order affine offsets are bounded by the chart size and the
	lower bound on $J$ on a core box. On overlaps with the interior all
	weights are comparable to one, and the same inverse differentiation
	with unweighted interpolation applies to $r$ and its inverse height.
	This proves equivalence of the combined state norms, with constants
	depending on $\mathcal A$ and the quantitative atlas, as well as the
	same assertion at any higher integer order.
	
	\subsection{Strong convergence under changes of chart}\label{subsec:strong-charts}
	
	We next establish strong continuity when the inverse coordinate maps
	vary together with the profiles.
	
	\begin{lemma}[Composition on a common subbox]\label{lem:moving-L2}
		Let $Q$ and $Q'$ be bounded product boxes and let
		$Y_n,Y$ be $C^1$ changes of coordinates from parts of $Q$ onto
		neighborhoods of $\overline{Q'}$, relative to $z\ge0$. Suppose
		that they preserve $z$, have uniformly bounded Jacobians and inverse
		Jacobians, and $Y_n^{-1}\to Y^{-1}$ uniformly on $Q'$. If
		$G_n\to G$ in $L^2(Q,z^\lambda\dd y)$, $\lambda>-1$, then
		\begin{equation}\label{eq:moving-L2}
			G_n\circ Y_n^{-1}\longrightarrow G\circ Y^{-1}
			\quad\text{in }L^2(Q',z^\lambda\dd y).
		\end{equation}
		The same holds for maps not preserving $z$ on interior subboxes
		where all weights are bounded above and below. Convergence is
		uniform in time if the hypotheses hold uniformly and $G$ is a
		continuous path in the indicated space on a compact interval.
	\end{lemma}
	\begin{proof}
		Write $\|\cdot\|_{Q}$ and $\|\cdot\|_{Q'}$ for the two weighted
		norms. For every continuous $P$ on $\overline Q$, change of variables
		bounds the difference by
		\[
		C\|G_n-G\|_Q+2C\|G-P\|_Q+
		\left(\int_{Q'}z^\lambda\dd y\right)^{1/2}
		\omega_P(\|Y_n^{-1}-Y^{-1}\|_\infty),
		\]
		where $\omega_P$ is the modulus of continuity of $P$.
		Use density for this finite measure, choosing $P$ before taking
		$n\to\infty$. For the time-dependent assertion approximate the
		compact range of $G$ by a finite net of continuous functions and
		take the maximum of their moduli.
	\end{proof}
	
	\begin{proposition}[Independence of the comparison atlas]\label{prop:strong-chart}
		Let $N>m+4$ be an integer. Assume convergence in the product spaces
		of Definition~\ref{def:topology} on one common covering atlas.
		On any other fixed transverse atlas for the limit, on boxes with
		positive margins at the artificial sides, the representations
		exist for all sufficiently large indices and converge at the same
		order. The conclusion holds in $C_t\mathbf H^N$ on compact
		intervals of uniform admissibility. A path continuous in one
		atlas is continuous in every such atlas.
	\end{proposition}
	\begin{proof}
		\emph{Common domains.}
		First localize one target box on a slightly larger source box.
		The source profiles converge in $C^1$ for the heights by
		Lemma~\ref{lem:embeddings}. Thus the coordinate changes
		$Y_n=(\Pi(y',\psi_n),z)$ converge in $C^1$ to $Y$, and the
		horizontal differentials have a uniform inverse bound by
		transversality. On a sufficiently small source neighborhood of
		each preimage, their horizontal differentials differ from a
		fixed invertible matrix $M$ by less than $1/(2\|M^{-1}\|)$.
		For fixed $z$, solving $Y_n'(y',z)=q'$ for its horizontal
		component by the iteration
		$y'\mapsto y'+M^{-1}(q'-Y_n'(y',z))$ is a contraction on a closed
		horizontal ball for $q',z$ near the target point. This uses
		the margin of its center and also works at $z=0$. It gives
		common target subboxes and uniform convergence of the inverse
		branches. The differentials of the inverses then converge by
		the inverse matrix formula, where $Y_n'$ denotes the horizontal
		component. Overlapping branches of the chosen sheet agree by local
		uniqueness and the margins of the limiting graph. On interior
		overlaps use the same argument in all three variables. A finite
		refinement suffices.
		
		\emph{Products before composition.}
		For a derivative of order $d$ with $k$ normals of a target field
		$f$, first pull the differentiated expression back to the source.
		Denote the resulting expression by $G_n$. We claim
		\begin{equation}\label{eq:strong-products}
			G_n\longrightarrow G\quad\text{in }
			L^2(Q,z^{k+m-1+t_f}\dd y)
		\end{equation}
		locally on the common source neighborhood. We may work on a fixed
		slightly larger subbox there. For $d=0$ this is direct, and for
		$d=1$ use the uniformly converging inverse differential and the
		source derivative norms. A horizontal derivative used in place of
		a normal one only adds a positive power of $z$.
		
		For $d\ge2$ use the products and indices of
		Section~\ref{subsec:chart-trans}. Write $g_{i,n}$ for the extracted
		first derivative of a source field of offset $t_i$ and normal
		count $\epsilon_i$. Its difference from $g_i$ tends to zero in
		both norms
		\[
		\|z^{t_i/2}(g_{i,n}-g_i)\|_\infty,\qquad
		\|g_{i,n}-g_i\|_{\Hs^{d-1}_{m-1+t_i+\epsilon_i}} .
		\]
		The first follows from the weighted embeddings and the second by
		the definition of the derivative norms. For the remaining derivative
		$D_i'$ of order $d_i-1$, put
		\[
		\theta_i=\frac{d_i-1}{d-1},\qquad
		w_i=k_i-\epsilon_i+t_i+\theta_i(m-1+\epsilon_i).
		\]
		Applying \eqref{eq:wGN-HN} to the difference gives
		\[
		\|z^{w_i/2}D_i'(g_{i,n}-g_i)\|_{L^{2/\theta_i}}\longrightarrow0 .
		\]
		At $\theta_i=0$ use the first bound directly, and at $\theta_i=1$
		use the second. In particular a single derivative of order $N$
		requires only strong weighted $L^2$ convergence. All other factors
		are uniformly bounded in the corresponding norms. Since
		$\sum_i\theta_i=1$ and
		\[
		\sum_i w_i
		=\sum_i k_i+t_f+m-1-\sum_i(1-\theta_i)\epsilon_i
		\le k+t_f+m-1,
		\]
		telescoping the products and applying H\"older's inequality proves
		\eqref{eq:strong-products}. Smooth coefficients of the slopes
		converge uniformly. The affine coordinates in a height change
		are fixed smooth factors of offset zero. On interior overlaps
		the identical proof uses ordinary interpolation on first derivatives,
		with all weights comparable to one. These derivative formulas for
		Sobolev profiles follow first on $z>\epsilon$ by interior smooth
		approximation and the same product estimates. The weighted bounds
		then identify the weak derivatives on the open box as
		$\epsilon\downarrow0$.
		
		\emph{Return to the target.}
		Apply Lemma~\ref{lem:moving-L2} with $\lambda=k+m-1+t_f>-1$
		to each term of \eqref{eq:strong-products} and sum over a finite refinement.
		The $z$ coordinate is unchanged even when the physical vertical direction rotates.
		For a continuous limiting path, the products before composition
		form continuous weighted $L^2$ paths by the same estimates.
		The inverse-function neighborhoods can be chosen on finitely many
		space-time patches by compactness. The uniform assertion of
		Lemma~\ref{lem:moving-L2} applies there. Finally, comparing times
		$t_n\to t$ by the sequential assertion proves time continuity
		itself.
	\end{proof}
	
	\subsection{Regularity of the normalized divergence at a smooth face}
	\label{subsec:div-data}
	
	Fix a smooth initial enthalpy $r$ and a smooth transverse chart
	$\Phi(y',z)=(y',\psi(y',z))$ with $r\circ\Phi=z$.
	Write $Q=Y\times(0,h)$ for its coordinate box, with $Y\subset\R^2$ a rectangle and $h>0$, and
	$\|f\|_{s,\nu;Q}=\|f\circ\Phi\|_{\Hs^s_\nu(Q)}$ for physical fields.
	Constants in this subsection may depend on higher derivatives of this
	fixed chart.
	
	\begin{proposition}[Regularity of the normalized divergence]\label{prop:div-data}
		Let $\nu=m+2=2\alpha_0$ and let $N>m+4$ be an integer.
		If $\|b\|_{N,\nu;Q}<\infty$ and $\dv(r^{\alpha_0}b)=0$ in the
		open physical box, then
		\begin{equation}\label{eq:div-data}
			\|\dv b\|_{N-1,\nu;Q}\le C_\Phi\|b\|_{N,\nu;Q}.
		\end{equation}
		In every such box there are constrained fields of finite
		order-$N$ norm, supported away from the artificial sides, for
		which $\|\dv b\|_{N,\nu;Q}=\infty$. They can be approximated
		at order $N$ by smooth constrained fields of compact support
		in the open box.
	\end{proposition}
	
	\begin{proof}
		Set $J=|\det D\Phi|$, $W=J(D\Phi)^{-1}(b\circ\Phi)$ and
		$G=\dv_{y'} W'$, where $W'=(W^1,W^2)$. The divergence formula
		under a change of variables gives
		\[
		\partial_z(z^{\alpha_0}W^3)=-z^{\alpha_0}G,\qquad
		J(\dv b)\circ\Phi=\dv_y W=-\alpha_0 W^3/z .
		\]
		The absolute determinant is allowed since the orientation is
		constant. Multiplication by any fixed smooth coefficient here,
		including $J^{-1}$, is bounded on the indicated weighted spaces
		by the product rule. Lemma~\ref{lem:embeddings} gives boundedness
		of $W^3$, so the integration constant at $z=0$ vanishes.
		Since $z^{\alpha_0}G\in L^2(Q)$, integration of the first
		identity along almost every column yields
		\begin{equation}\label{eq:div-Hardy}
			J(\dv b)\circ\Phi=\alpha_0\int_0^1 t^{\alpha_0}G(y',tz)\dd t .
		\end{equation}
		For $D=\partial_z^k\bpd^{\beta'}$, $k+|\beta'|\le N-1$,
		differentiation contributes $t^k$. The change $z\mapsto tz$
		in the weighted norm yields a factor at most $t^{-(k+\nu+1)/2}$.
		Thus Minkowski's inequality gives
		\[
		\|z^{(k+\nu)/2}D[J(\dv b)\circ\Phi]\|_{L^2(Q)}
		\le \alpha_0\int_0^1 t^{(k-1)/2}\dd t\,
		\|z^{(k+\nu)/2}DG\|_{L^2(Q)} .
		\]
		This integrable bound also justifies weak differentiation by
		first restricting to $t\ge\epsilon$ and then taking
		$\epsilon\downarrow0$. The one tangential derivative in $G$
		proves \eqref{eq:div-data}.
		
		For the second assertion we localize the slab layers of
		\cite[Section~5.3]{Hao26} in the flux variables $W$. Choose
		$0\ne\eta\in C_c^\infty((1,2))$ and
		$\chi\in C_c^\infty(Y)$ equal to one on a smaller rectangle.
		For sufficiently large dyadic integers $n$, put
		\[
		A_n=n^{\nu-N-2}z^{\alpha_0}\eta(n^2z)\chi(y')\sin(ny_1),
		\qquad W_n=z^{-\alpha_0}(\partial_z A_n,0,-\partial_1 A_n).
		\]
		Set $b_n\circ\Phi=J^{-1}D\Phi\,W_n$. The mixed derivatives
		cancel even on the support of $\nabla\chi$, so each $b_n$
		satisfies the constraint after extension by zero. On the layer
		$1<n^2z<2$, the amplitudes of $W_n^1,W_n^3$ are bounded by
		$C n^{\nu-N}$ and $C n^{\nu-N-1}$, respectively. The amplitude
		of $\dv_y W_n=-\alpha_0 W_n^3/z$ is at most $C n^{\nu-N+1}$.
		Each horizontal derivative gives a factor at most $n$ up to a constant,
		and each normal derivative gives $n^2$ with a compensating
		$n^{-1}$ from its weight. The base weight and the layer thickness
		contribute $n^{-\nu-1}$ to the norm. Consequently
		\begin{equation}\label{eq:div-layers}
			\|b_n\|_{N,\nu;Q}\lesssim n^{-1},\qquad
			\|\dv b_n\|_{N,\nu;Q}\asymp 1 .
		\end{equation}
		Where $\chi=1$, the function $\dv_y W_n$ is
		$\alpha_0 n^{\nu-N+1}\eta(n^2z)\cos(ny_1)/(n^2z)$.
		Its $N$-th horizontal derivative in $y_1$ gives the lower bound
		on the rectangle, and multiplication by $J$ is bounded.
		For $b=\sum_n b_n$ the layers are disjoint and the sum is locally
		finite for $z>0$. Hence $\|b\|_{N,\nu;Q}^2\lesssim\sum_n n^{-2}$
		while $\|\dv b\|_{N,\nu;Q}^2\gtrsim\sum_n 1=\infty$.
		Its partial sums provide the stated approximation.
	\end{proof}
	
	On a smooth bounded domain one may take the velocity to be zero,
	extend this example by zero outside the chart, and scale its
	amplitude arbitrarily. The coordinate changes preserve the finite
	data norm. Thus the distinction occurs within the initial states
	of Theorem~\ref{thm:lwp} even for fixed geometry.
	
	\emph{The endpoint for the magnetic supremum.}
	The same flux coordinates allow a direct test of the embedding
	used in \eqref{eq:AB-embed}. Here the order $s$ may be lower than
	the order assumed for the evolution.
	
	\begin{proposition}[Necessity of the strict magnetic embedding threshold]
		\label{prop:critical-embedding}
		In any fixed smooth face box of the quantitative atlas in Section~\ref{subsec:atlas}, let $s$ be an integer
		with $0\le s\le m+4$. There exist smooth normalized fields supported
		away from the artificial sides, satisfying $\dv(r^{\alpha_0}b)=0$,
		with uniformly bounded $\|b\|_{s,m+2;Q}$ and arbitrarily large
		$\|b\|_\infty$. The same holds on a smooth bounded domain with
		fixed smooth enthalpy.
	\end{proposition}
	\begin{proof}
		Translate the horizontal origin to an interior point of $Y$.
		Take smooth compactly supported cutoffs in the horizontal plane
		and the closed half-line so as to choose $\chi(y')=y_2$ near the
		origin and $\eta(z)=1$ near zero, both compactly supported.
		Set $\nu=m+2$ and
		\[
		W(y',z)=\eta(z)(\partial_2\chi,-\partial_1\chi,0)(y'),
		\qquad W_\lambda(y',z)=W(\lambda y',\lambda^2 z).
		\]
		The horizontal divergence and the last component vanish identically.
		Thus $\dv_y(z^{\alpha_0} W_\lambda)=0$. The inverse Piola formula
		$b_\lambda\circ\Phi=J^{-1}D\Phi\,W_\lambda$ gives the physical
		constraint. For large $\lambda$ the support stays away from all
		artificial sides. The fixed smooth matrix and its inverse act
		boundedly in the weighted spaces by the product rule and preserve
		supremum norms up to fixed factors.
		
		For $D=\partial_z^k\partial_{y'}^{\beta'}$ a change of variables gives
		\[
		\|z^{(\nu+k)/2}D W_\lambda\|_2
		=\lambda^{k+|\beta'|-\nu-2}
		\|z^{(\nu+k)/2}D W\|_2 .
		\]
		Indeed differentiation contributes $\lambda^{2k+|\beta'|}$,
		the weight contributes $\lambda^{-\nu-k}$, and the volume
		contributes $\lambda^{-2}$ to the norm. If $s<\nu+2$, use
		$\lambda^{\nu+2-s}W_\lambda$ and let $\lambda$ increase.
		
		In the remaining case $s=\nu+2$ is an integer. Put
		$\varrho=\max(|y'|,\sqrt z)$ and $e_1=(1,0,0)$. There are $0<a_0<a_1$ such that
		$W=e_1$ for $\varrho<a_0$ and $W=0$ for $\varrho>a_1$.
		Choose $L>a_1/a_0$ and $\lambda_j=L^j$, starting at a sufficiently
		large $j_0$. All positive-order derivatives of the individual blocks
		are supported in disjoint annuli
		$a_0/\lambda_j\le\varrho\le a_1/\lambda_j$. For
		$W^{(K)}=\sum_{j=j_0}^K j^{-1}W_{\lambda_j}$ the squared norms
		of positive-order derivatives through order $s$ are bounded by
		$C\sum_{j\ge j_0}j^{-2}$. The zeroth order is bounded by the
		triangle inequality and $\sum_j j^{-1}\lambda_j^{-\nu-2}<\infty$.
		Yet $W^{(K)}=e_1\sum_{j=j_0}^K j^{-1}$ on
		$\varrho<a_0/\lambda_K$, a set of positive measure. This proves
		the endpoint failure. Extend the physical fields by zero across
		the artificial sides. On any other smooth face chart, the change
		of variables preserves $z$ and each new horizontal derivative is
		horizontal, so the product rule bounds the same weighted norms
		at every integer order $s$.
	\end{proof}
	\section{High-order estimates for the unconstrained system}\label{sec:apriori}
	\subsection{Energy and coercivity}
	Consider a smooth solution of \eqref{eq:gp-sys}. Fix a quantitative
	atlas as in Section~\ref{subsec:atlas}. Constants in this section may depend on its margins, on $m,N$ and
	on the strip width. We write
	\[
	A=1+\mathcal A,\quad \mathcal B_*=1+\mathcal B,\quad
	U_N=\norm{(r,v,b)}_{\mathbf H^N},\quad
	\|f\|_{[s]}=\|z^{s/2}f\|_{L^2(\dd y)} .
	\]
	Use smooth cutoffs supported on the larger boxes, equal to one on
	covering cores. On a boundary box take $\chi_\nu$ fixed in $y$, and
	on the interior take $\chi_0$ fixed in $x$. The sums over $D$ include
	all tangential multi-indices. Set
	\begin{equation}\label{eq:EN-chart}
		\En_\nu^N=\frac12\sum_{2\le d\le N}
		\int\chi_\nu^2 z^{k+m-1}
		\big(\kappa^{-1}|R|^2+z|V|^2+z^3|H|^2\big)J\dd y ,
	\end{equation}
	\begin{equation}\label{eq:EN-low}
		\En_\nu^{1,\mathrm{low}}=\frac12\sum_{d\le1}
		\int\chi_\nu^2 z^{k+m-1}
		\big(\kappa^{-1}|D\psi|^2+z|Dv|^2+z^3|Db|^2\big)J\dd y .
	\end{equation}
	For a positive order Cartesian derivative put
	$R_\beta=\partial_x^\beta r$, $V_\beta=\partial_x^\beta v$ and
	$H_\beta=\partial_x^\beta b+\alpha_0 r^{-1}b R_\beta$.
	For $\beta=0$ use $(r,v,b)$ itself. The interior energy is
	\begin{equation}\label{eq:EN-int}
		\En_0^N=\frac12\sum_{|\beta|\le N}\int\chi_0^2 r^{m-1}
		\big(\kappa^{-1}|R_\beta|^2+r|V_\beta|^2+r^3|H_\beta|^2\big)\dd x .
	\end{equation}
	Define the total energy
	\begin{equation}\label{eq:EN-total}
		\En^N=\En_0^N+\sum_{\nu=1}^M(\En_\nu^N+\En_\nu^{1,\mathrm{low}}).
	\end{equation}
	
	\begin{lemma}[Coercivity]\label{lem:coercivity}
		On a uniformly transverse atlas, for unconstrained profiles,
		\begin{equation}\label{eq:coercive}
			C(A)^{-1}U_N^2\le\En^N\le C(A)U_N^2 .
		\end{equation}
	\end{lemma}
	\begin{proof}
		With weight $z^{k+m-1}$, the map from
		$(D\psi,\sqrt z Dv,z^{3/2}Db)$ to $(R,\sqrt z V,z^{3/2}H)$
		is triangular with diagonal $(J^{-1},1,1)$ and off-diagonal coefficients
		$J^{-1}\sqrt z\,v_z$ and $J^{-1}(z^{3/2}b_z+\alpha_0\sqrt z\,b)$.
		Both the matrix and its inverse are bounded by $C(A)$.
		The same argument on $r\ge\delta_b/4$ uses $\sqrt r\,b$.
		One can also check the interior symmetrizer directly. Freeze $r,b,v$
		and let $\ell$ be any unit covector. In the order $(R_\beta,V_\beta,H_\beta)$,
		the principal symbol, with the scalar advection speed removed and $I_3$ the $3\times3$ identity matrix, is
		\[
		\begin{pmatrix}
			0&\kappa r\ell^\top&0\\
			\ell&0&r^2(\ell b^\top-(b\cdot\ell)I_3)\\
			0& b\ell^\top-(b\cdot\ell)I_3&0
		\end{pmatrix}.
		\]
		Left multiplication by
		$\operatorname{diag}(r^{m-1}/\kappa,r^m I_3,r^{m+2}I_3)$
		makes the two off-diagonal pairs transposes for every $\ell$.
		This uses the magnetic correction also when the covector is oblique
		to the background field.
		The low boundary summands are already in the original variables.
		Integrate first on each core where the cutoff equals one. Cover the
		larger boxes by these cores and use the combined norm comparison of
		Section~\ref{subsec:chart-trans} on each overlap. The reverse estimate
		uses the larger boxes directly.
	\end{proof}
	
	\subsection{Weighted product estimates}
	The following estimates keep exactly one factor of $\mathcal B_*$.
	Use $Z_t$ for any of the entries in the row of index $t$ below, including
	components and constant linear combinations:
	\[
	\begin{array}{c|l}
		t& Z_t\\ \hline
		0& \nabla_y\psi,\quad g(\nabla_y\psi)\\
		1& \nabla_y v,\quad L_i v,\quad W,\quad b\\
		3& \nabla_y b,\quad L_i b
	\end{array}
	\]
	Here $g$ is smooth with bounded derivatives on the admissible compact
	range of the slopes, in particular $g_i$ is allowed. With
	$\epsilon=1$ for $\partial_*=\partial_z$ and zero for a horizontal
	derivative, these rows satisfy
	\begin{equation}\label{eq:row-bound}
		\|Z_t\|_{\Hs^{N-1}_{m+t}}\le C(A) U_N,\qquad
		\|z^{t/2} Z_t\|_\infty\le C(A),\qquad
		\|z^{(t+\epsilon)/2}\partial_* Z_t\|_\infty\le C(A)\mathcal B_* .
	\end{equation}
	To see the first bound, a raw gradient has the indicated index directly.
	For $b$ in row one use \eqref{eq:hardy-shift} with $\nu=m+2$.
	Products of entries with indices $t_i$ obey the same bounds at
	$t=\sum t_i$. For a derivative of order $s>0$ split as
	$\sum s_i=s$, \eqref{eq:wGN-HN} with $M=s$ gives doubled weights
	$k_i+t_i+m s_i/s$ and exponents $2s/s_i$. Use the undifferentiated
	supremum for $s_i=0$. This proves the assertion by H\"older's inequality and the
	chain rule, including smooth coefficients of index zero. A constant
	on a box is controlled using the positive lower bound of $J$ on a core.
	For the last inequality in \eqref{eq:row-bound}, horizontal and mixed
	derivatives are precisely those in \eqref{eq:B-def}. For the normal
	pair use, for $f=v,b$,
	\[
	f_{zz}=J^2(\partial_{x_3}^2 f)\circ x+\psi_{zz}(\partial_{x_3} f)\circ x .
	\]
	Multiplying by $z$ for $v$ and $z^2$ for $b$ puts the second term under
	$\|\sqrt z\psi_{zz}\|_\infty$ times a factor controlled by $A$.
	The chain rule gives the bounds for $L_i f$ and $W$.
	We also use $\|W\|_\infty+\|b\|_\infty+\|z Lb\|_\infty\le C(A) \mathcal B_*$.
	
	\begin{lemma}[Products with two differentiated factors]\label{lem:two-products}
		Let $\xi=0$ or $1$, $d\le N-\xi$ and $D_1+D_2=D$ in multi-index
		notation, with $d_i=|D_i|\ge1$. Then
		\begin{equation}\label{eq:row-product}
			\|(D_1Z_t)(D_2 Z_s)\|_{[k+m+t+s-\xi]}
			\le C(A)\mathcal B_* U_N .
		\end{equation}
		In a product of more factors with the same total order, the same
		bound holds with the sum of the indices provided at least two factors
		are differentiated.
	\end{lemma}
	\begin{proof}
		Write $t_1=t,t_2=s$ and extract from each entry a derivative
		$\partial_{*,i}$ of normal count $\epsilon_i\in\{0,1\}$. Set
		$g_i=\partial_{*,i}Z_{t_i}$. By \eqref{eq:row-bound},
		\[
		\|z^{(t_i+\epsilon_i)/2}g_i\|_\infty\le C(A)\mathcal B_*,
		\qquad
		\|g_i\|_{\Hs^{N-2}_{m+t_i+\epsilon_i}}\le C(A)U_N .
		\]
		At order $d-2$ the required high index is
		$m+t_i+\epsilon_i-\xi$. For $\xi=1$, the starting index is
		strictly positive and $d-2\le N-3$, so one application of
		\eqref{eq:hardy-shift} suffices. Even for $0<m<1$ the resulting
		index is greater than $-1$. No shift is made at $d=N$.
		Put $\lambda_i=(d_i-1)/(d-2)$ for $d>2$.
		The doubled weight in \eqref{eq:wGN-HN} is then
		$k_i+t_i+(m-\xi)\lambda_i$. Since $\sum\lambda_i=1$,
		H\"older's inequality gives the stated weight and total low exponent
		$\sum(1-\lambda_i)=1$. For $d=2$ place one extracted derivative
		in the high $L^2$ space and one in the low supremum.
		Undifferentiated entries always use their $A$ bound.
		
		For $l\ge3$ differentiated entries, $d_i\le d-2$. For each entry
		there are two bounds with reciprocal Lebesgue exponent $\lambda/2$
		and doubled weight $k_i+t_i+(m-\xi)\lambda$:
		\[
		\begin{array}{c|c|c}
			&\lambda&\text{power of }\mathcal B_*\\ \hline
			\text{no extraction, order }d-1 &a_i=d_i/(d-1)&0\\
			\text{one extraction, order }d-2 &b_i=(d_i-1)/(d-2)&1-b_i .
		\end{array}
		\]
		The first uses $\Hs^{d-1}_{m+t_i-\xi}$, available by the same Hardy
		shift for $\xi=1$. Both estimates involve $U_N^\lambda$ times the stated
		low factor and $C(A)$. Since $a_i-b_i=(1-b_i)/(d-1)$ we
		choose $\tau=1/\sum_i(1-b_i)$, so that
		\[
		\sum_i(1-b_i)=\frac{l(d-1)-d}{d-2}\ge1,\qquad
		\theta_i=(1-\tau)a_i+\tau b_i,\qquad \sum_i\theta_i=1 .
		\]
		Since $\sum_i a_i=d/(d-1)$ and
		$\tau\sum_i(a_i-b_i)=1/(d-1)$. Interpolate by H\"older's inequality
		on the same derivative with the two weights. The resulting
		doubled weight is $k_i+t_i+(m-\xi)\theta_i$ and the reciprocal
		Lebesgue exponent is $\theta_i/2$, including the supremum
		endpoint by convention. Multiplication gives $U_N^{\sum_i\theta_i}$
		and $\mathcal B_*^{\tau\sum_i(1-b_i)}$, one power of each.
	\end{proof}
	
	\begin{lemma}[Spatial commutators and acoustic shift]\label{lem:comm-sp-est}
		For $f=z,v,b$ with $t=0,1,3$, respectively, one has
		\begin{equation}\label{eq:Csp-all}
			\|C_i(f)\|_{[k+m+t]}\le C(A)\mathcal B_*U_N,\qquad
			\|T_D\|_{[k+m-1]}\le C(A)\mathcal B_*U_N .
		\end{equation}
		In particular the stress commutator obeys
		\begin{equation}\label{eq:Csp-b-mom}
			\|z^2 b C_i(b^j)\|_{[k+m]}\le
			\|\sqrt z\,b\|_\infty \|C_i(b^j)\|_{[k+m+3]} .
		\end{equation}
	\end{lemma}
	\begin{proof}
		In \eqref{eq:comm-sp} apply \eqref{eq:row-product} with $\xi=0$
		to $Q_i(D)$ and to the split product of $n_i$ and $f_z$.
		The factor $f_z$ multiplying $Q_i$ uses the low bound of index $t$.
		For $k=0$ the second estimate is vacuous. For $k>0$ the two
		leading terms of \eqref{eq:acoustic-reduced} satisfy
		\[
		\|\bpd D'v\|_{[k+m-1]}+
		\|J^{-1}(\bpd D'\psi)v_z\|_{[k+m-1]}
		\le \|\bpd D'v\|_{[k-1+m]}
		+\|J^{-1}\sqrt z\,v_z\|_\infty
		\|\bpd D'\psi\|_{[k-1+m-1]} .
		\]
		Both derivatives on the right have order $d$ and $k-1$
		normals. If $d=2$, the split sum is empty and $Q_i(D')=0$.
		Otherwise apply \eqref{eq:row-product} with $\xi=1$ at order
		$d-1$ to the split sum and to $Q_i(D')v_z^i$. The index sum
		is one, so the resulting exponent is $(k-1)+m+1-1=k+m-1$.
		Formula \eqref{eq:Csp-b-mom} follows
		by multiplication of weights.
	\end{proof}
	
	\subsection{Material and polynomial remainders}
	\begin{lemma}[Forcing terms]\label{lem:comm-t-est}
		The right sides of \eqref{eq:good-sys} satisfy
		\begin{equation}\label{eq:F-bounds}
			\|F_r\|_{[k+m-1]}+\|F_v\|_{[k+m]}+\|F_b\|_{[k+m+2]}
			\le C(A)\mathcal B_*U_N .
		\end{equation}
	\end{lemma}
	\begin{proof}
		\emph{Material terms.}
		We prove $\|C_t(f)\|_{[k+m-1+t]}\le C(A)\mathcal B_* U_N$
		for $f=z,v,b$ with the preceding indices.
		For the horizontal part the products are
		$(D_1v^a)(D_2\bpd_a f)$ and
		$(D_1v^a)(D_2\bpd_a\psi)L_3f$.
		For the first, extract one derivative from each factor as in
		Lemma~\ref{lem:two-products}. Before extraction the high spaces of the
		two entries at order $N-1$ have indices $m-1$ and $m-1+t$,
		by \eqref{eq:hardy-shift} for $v$ and the direct tangential count
		for $\bpd_a f$. The low doubled weights after extraction are
		$\epsilon_1$ and $t+\epsilon_2$, since
		$\|\nabla_y v\|_\infty\le C(A)\mathcal B_*$ and the tangential and mixed
		second derivatives of $f$ obey these bounds by \eqref{eq:B-def}.
		The interpolation weights therefore sum to $k+m-1+t$.
		For the second product take $f=\psi$ in that argument, of index zero,
		and use $\|z^{t/2}L_3 f\|_\infty\le C(A)$ for the last multiplier.
		In particular, for $d>2$ the two doubled weights in the first
		product are $k_1+(m-1)(d_1-1)/(d-2)$ and
		$k_2+t+(m-1)(d_2-1)/(d-2)$. For $d=2$ place the
		first factor in the low supremum and the second in its high space.
		This retains the horizontal subtraction also for $f=z$.
		
		\emph{The derivative count in the material commutator.}
		The endpoint $D(zW)$ cancels because $f_z-\psi_z L_3 f=0$.
		For the intermediate terms, with $0<\lambda<\beta$, put
		\[
		A_\lambda=\partial^\lambda W,\qquad
		B_\mu(f)=\partial^\mu f_z-(\partial^\mu\psi_z)L_3 f,\qquad
		\mu=\beta-\lambda .
		\]
		The vertical contribution to $C_t(f)$ is exactly
		\[
		-\kappa\sum_{0<\lambda<\beta}\binom{\beta}{\lambda}
		(z A_\lambda+\lambda_3 A_{\lambda-e_3}) B_\mu(f),
		\]
		with the second term omitted if $\lambda_3=0$.
		For $f=z$ the second summand of $B_\mu(z)$ remains, even
		though $\partial^\mu z_z=0$. For the other fields its factor
		$L_3 f$ has low doubled weight $t$. Thus the following list
		applies to both summands of $B_\mu(f)$, with that low weight
		included. Write $a$ for the remaining normal count and $l$
		for the remaining order after removing an explicit power of $z$.
		\[
		\begin{array}{c|c|c|c|c}
			\text{product estimated}&l&a&\xi&
			\text{required doubled weight}\\ \hline
			A_\lambda B_\mu(f)&d&k&0& k+m+1+t\\
			A_{\lambda-e_3}B_\mu(f),\ |\lambda|>1&d-1&k-1&1&k+m-1+t\\
			W B_{\beta-e_3}(f)&d-1&k-1&\text{endpoint}&k+m-1+t
		\end{array}
		\]
		In the first row the exterior factor $z$ supplies two powers
		in the squared norm. In the second, the Hardy shift is taken
		only after the total order drops by one. Both rows follow from
		\eqref{eq:row-product} with index sum $1+t$. In the last row put
		$W$ in $L^\infty$ and use the original order-$d$ derivative
		with $k$ normals. This includes $d=2,k=1$ and uses only one
		factor of $\mathcal B_*$.
		
		\emph{Split products in the polynomial forces.}
		In $\mathfrak P_D[I]$ the two entries are $b$ and $Lv$, each
		of index one. In $\mathfrak P_D[M]$ the lists after removing the
		explicit powers of $z$ are $(b,Lb)$ and $(b,b,n)$.
		Their index sums are $4$ and $2$, respectively. When no derivative
		hits an explicit $z$, \eqref{eq:row-product} gives precisely the
		required weights:
		\[
		\begin{array}{c|c|c}
			\text{term}&\text{weight before the explicit power}&
			\text{weight on the product}\\ \hline
			b\,Lv&k+m+2&k+m+2\\
			z^2 b\,Lb&k+m&k+m+4\\
			z b\,b\,n&k+m&k+m+2 .
		\end{array}
		\]
		For one derivative on the power set $k'=k-1$. The products now
		have order $d-1$ and need weights $k'+m+3$ for $b\,Lb$
		and $k'+m+1$ for $b\,b\,n$. For at least two differentiated
		entries this is \eqref{eq:row-product} with $\xi=1$.
		For a single differentiated entry in $b\,Lb$ use either
		$\|b\|_\infty\|D'Lb\|_{[k'+m+3]}$ or
		$\|z Lb\|_\infty\|D'b\|_{[k'+m+1]}$.
		For $b\,b\,n$ the two possibilities are bounded by
		\[
		C(A)\|b\|_\infty\|D'b\|_{[k'+m+1]}
		\quad\text{or}\quad
		\|\sqrt z b\|_\infty\|b\|_\infty\|D'n\|_{[k'+m]} .
		\]
		For $G=b\,Lb$, differentiating the factor $z^2$ in $D(z^2 G)$
		yields $2kzD'G+k(k-1)D''G$, with absent terms omitted.
		When both derivatives hit $z^2$, the remaining expression is
		$D''(b\,Lb)$ at order $d-2$, with $D''=\partial_z^{k-2}\bpd^{\beta'}$.
		On a core box Hardy's inequality and a cutoff at positive height give
		\[
		\|D''(b\,Lb)\|_{[k+m]}
		\lesssim \|\partial_z D''(b\,Lb)\|_{[k+m+2]}
		+\|D''(b\,Lb)\|_{L^2(z\asymp1)} .
		\]
		The first term is exactly the one-hit estimate, and the second uses
		ordinary products away from zero. Since $\partial_zD''=D'$, its required squared weight is
		$k+m+2=(k-1)+m+3$. The one-hit bound applies to the entire
		derivative $D'G$, including both endpoints, and covers $D''$
		equal to the identity. The Hardy exponent $k+m$ is
		strictly greater than $-1$.
		The commutator contributions in \eqref{eq:poly-remainder} are of the
		forms $b C(v)$, $z^2 b C(b)$ and $z b^2 C(z)$. The bounds follow
		from \eqref{eq:Csp-all} with $\sqrt z\,b$ in the supremum.
		In particular, for the two potentially singular transitions one has
		\[
		\begin{aligned}
			\|b C_i(v)\|_{[k+m+2]}
			&\le \|\sqrt z\,b\|_\infty\|C_i(v)\|_{[k+m+1]},\\
			\|z |b|^2 C_i(z)\|_{[k+m]}
			&\le \|\sqrt z\,b\|_\infty^2\|C_i(z)\|_{[k+m]} .
		\end{aligned}
		\]
		Together with \eqref{eq:Csp-b-mom} this accounts for every
		coefficient in \eqref{eq:poly-remainder}.
		
		\emph{Terms linear in the good variables.}
		For the momentum variation use
		\[
		|Z|\lesssim
		|R|\big(z|b||Lb|+|n||b|^2\big)+
		z|H|\big(z|Lb|+|n||b|\big).
		\]
		For example, dividing the target weight by the source weight
		in each term gives
		\begin{align*}
			\|Z\|_{[k+m]}
			&\lesssim \|\sqrt z\,b\|_\infty
			\big(\|z Lb\|_\infty+\|n\|_\infty\|b\|_\infty\big)
			\|R\|_{[k+m-1]}\\
			&\quad+\big(\|z Lb\|_\infty+\|n\|_\infty\|b\|_\infty\big)
			\|H\|_{[k+m+2]} .
		\end{align*}
		In the opposite direction the induction terms
		$(V\cdot L)b$ and $(b/z)(V\cdot n)$ are bounded by
		$(\|z Lb\|_\infty+\|n\|_\infty\|b\|_\infty)\|V\|_{[k+m]}$
		in the $[k+m+2]$ norm. The terms linear in $H$ use
		$\|Lv\|_\infty$. Each of these bounds uses $\mathcal B_*$ only once.
		When $k>0$,
		\[
		\|z^{-1} bD'W\|_{[k+m+2]}
		\le \|b\|_\infty\|D'W\|_{[k-1+m+1]}\le C(A)\mathcal B_*U_N .
		\]
		Multiplying $C_t(z)$ or $z C_i(v^i)$ by $b/z$ gives a factor
		$\|\sqrt z\,b\|_\infty$ relative to the $R$ weight.
		The terms $WR$ and $(V\cdot L)v$ use $\|\nabla v\|_\infty$.
	\end{proof}
	
	\emph{Weight counts for the forcing terms.}
	We collect the counts used in
	Lemmas~\ref{lem:comm-sp-est} and~\ref{lem:comm-t-est}.
	Write $h=k+m$, $a=\alpha_0$ and let $t=0,1,3$ for
	$f=z,v,b$, respectively. The target indices of $F_r,F_v,F_b$
	are $h-1,h,h+2$. In the counts below the index is the
	exponent in the \emph{squared} norm. For a term $z^q G$ in
	$[s]$ the required index for $G$ is $s+2q$. A multiplier $g$
	controlled as $z^{p/2}g$ in the supremum leaves index $s-p$
	for its partner. All counts are on a bounded strip.
	
	\begin{center}
		\small
		\begin{tabular}{@{}lccc l@{}}
			\hline
			Term & Order & Normals & Index & Estimate\\
			\hline
			$C_i(f)$ & $d$ & $k$ & $h+t$ & \eqref{eq:row-product}, $\xi=0$\\
			$T_D$ split terms & $d-1$ & $k-1$ & $h-1$ & \eqref{eq:row-product}, $\xi=1$\\
			$C_t(f)$ horizontal & $d$ & $k$ & $h-1+t$ & tangential extraction\\
			$A_\lambda B_\mu(f)$ & $d$ & $k$ & $h+1+t$ & outer $z$, $\xi=0$\\
			$A_{\lambda-e_3}B_\mu(f)$, $|\lambda|>1$
			& $d-1$ & $k-1$ & $h-1+t$ & $\xi=1$\\
			$W B_{\beta-e_3}(f)$ & $d-1$ & $k-1$ & $h-1+t$ & $W$ in $L^\infty$\\
			\hline
		\end{tabular}
	\end{center}
	Order and normals count derivatives applied to the entries,
	including the differentiated slopes in $Q_i$. In the horizontal
	subtraction the last multiplier $L_3 f$ uses low index $t$.
	The leading terms of $T_D$ have order $d$ with $k-1$ normals
	on $v$ or $\psi$, requiring $h-1$ or $h-2$, respectively,
	after placing $\sqrt z\,v_z$ in the supremum in the second term.
	
	\begin{center}
		\small
		\begin{tabular}{@{}lcccccl@{}}
			\hline
			Monomial & Hits & Order & Normals & Target & Product & Estimate\\
			\hline
			$b\,Lv$ & 0 & $d$ & $k$ & $h+2$ & $h+2$ & $\xi=0$\\
			$z^2 b\,Lb$ & 0 & $d$ & $k$ & $h$ & $h+4$ & $\xi=0$\\
			$z^2 b\,Lb$ & 1 & $d-1$ & $k-1$ & $h$ & $h+2$ & split or endpoint\\
			$z^2 b\,Lb$ & 2 & $d-2$ & $k-2$ & $h$ & $h$ & Hardy's inequality to one hit\\
			$z b\,b\,n$ & 0 & $d$ & $k$ & $h$ & $h+2$ & $\xi=0$\\
			$z b\,b\,n$ & 1 & $d-1$ & $k-1$ & $h$ & $h$ & split or endpoint\\
			\hline
		\end{tabular}
	\end{center}
	Hits count normal derivatives on explicit powers of $z$.
	The product column removes the remaining explicit power.
	At zero hits only split terms occur in $\mathfrak P_D$.
	At one hit, split terms use $\xi=1$. For $b\,Lb$ the high
	indices are $h+2$ for $D'Lb$ against $b$ and $h$ for $D'b$
	against $zLb$. For $b\,b\,n$ they are $h$ for $D'b$ against
	$b,n$ and $h-1$ for $D'n$ against $\sqrt z\,b,b$.
	Each endpoint uses at most one integrable control factor.
	
	\begin{center}
		\small
		\begin{tabular}{@{}lcll@{}}
			\hline
			Contribution & Target & High factor and index & Supremum factors\\
			\hline
			$WR$ & $h-1$ & $R:[h-1]$ & $W$\\
			$z C_i(v^i)$ & $h-1$ & $C_i(v^i):[h+1]$ & $1$\\
			$C(z)$ & $h$ & $C(z):[h]$ & $1$\\
			$z^2 b C(b)$ & $h$ & $C(b):[h+3]$ & $\sqrt z\,b$\\
			$z b^2 C(z)$ & $h$ & $C(z):[h]$ & $(\sqrt z\,b)^2$\\
			$Z$ (terms in $R$) & $h$ & $R:[h-1]$ & $\sqrt z\,b$ and $zLb$ or $|n||b|$\\
			$Z$ (terms in $H$) & $h$ & $H:[h+2]$ & $zLb$ or $|n||b|$\\
			$V\cdot Lv$ & $h$ & $V:[h]$ & $Lv$\\
			$H\cdot Lv,\ WH$ & $h+2$ & $H:[h+2]$ & $Lv$ or $W$\\
			$V\cdot Lb,\ b(V\cdot n)/z$ & $h+2$ & $V:[h]$ & $zLb$ or $|b||n|$\\
			$bD'W/z$ & $h+2$ & $D'W:[h]$ & $b$\\
			$b C_t(z)/z$ & $h+2$ & $C_t(z):[h-1]$ & $\sqrt z\,b$\\
			$b C(v)$ & $h+2$ & $C(v):[h+1]$ & $\sqrt z\,b$\\
			\hline
		\end{tabular}
	\end{center}
	Here tensor contractions and numerical coefficients are suppressed.
	In the $R$ row of $Z$ the factor $\sqrt z\,b$ occurs in both
	products. The last row covers both the spatial part of $E_I$
	and the last spatial commutator in $F_b$.
	
	For $k=0$ there is no $D'$, no $T_D$ contribution and no hit.
	For $k=1$ there is no double hit. At $k=2$ the double hit
	leaves a purely horizontal derivative, possibly the identity.
	For $d=2$ there are no split terms of order $d-1$ and the
	two-factor bound uses the endpoint argument of
	Lemma~\ref{lem:two-products}. In particular the double hit at
	$d=k=2$ uses Hardy's inequality on $b\,Lb$ itself, with exponent $m+2$.
	For $0<m<1$ the lowest shifted base index is $m-1>-1$.
	The shift starts from an index at least $m>0$ and is never
	repeated on $m-1$. The index $h-2$ from the leading terms of $T_D$ occurs only for $k\ge1$,
	so it too is at least $m-1$.
	
	\subsection{Propagation at fixed order}
	\begin{proposition}[Smooth unconstrained estimate]\label{prop:smooth-propagation}
		Suppose the atlas remains uniformly admissible. For every integer
		$N>m+4$, a smooth solution of \eqref{eq:gp-sys} satisfies
		\begin{equation}\label{eq:dEN-D}
			\left|\frac{\mathrm d}{\mathrm dt}\En^N\right|
			\le C(A)\big(\mathcal B_*+\|v\|_\infty\big)\En^N .
		\end{equation}
		The bound holds at each higher integer order with the same control
		norms and order-dependent constants.
	\end{proposition}
	\begin{proof}
		For the high boundary energy apply \eqref{eq:reynolds} and
		\eqref{eq:good-sys}, integrating first on $z>\varepsilon$.
		At the lower face $R,V=O(1)$ and $H=O(z^{-1})$. With
		$w=z^{k+m-1}$ the normal transport coefficient is $O(z)$,
		so the transported energy flux is
		$O(z\,w(1+z+z^3 z^{-2}))=O(z^{k+m})$.
		The acoustic and magnetic boundary terms are respectively
		$O(z^{k+m})$ and $O(z^{k+m+1})$ by
		Lemma~\ref{lem:exact-pairing}. All tend to zero, including for
		$k=0$ and $0<m<1$. Time differentiation is justified by the
		same integrable weight $w$ on compact time intervals.
		The derivative of a power and the volume term together give
		$(1-\kappa s)Wz^s$ at exponent $s$.
		The forcing terms are bounded by \eqref{eq:F-bounds} and
		\eqref{eq:coercive}. The acoustic term with $T_D$ is bounded
		by \eqref{eq:Csp-all}. For \eqref{eq:alfven-exact} observe
		\[
		|L(w_b b)|\le C z^{k+m+1}(|n||b|+z|Lb|),\qquad
		k+m+1=\tfrac12(k+m)+\tfrac12(k+m+2).
		\]
		The spatial cutoff contributions in the two pairings have factors
		$\sqrt z$ and $z|b|$, respectively. Also
		$|\Dt\chi_\nu|\le C(\|v\|_\infty+\|W\|_\infty)$ and
		$|L\chi_\nu|\le C(A)$. All cutoff contributions are estimated on
		the larger boxes using \eqref{eq:coercive}.
		
		\emph{Orders zero and one.}
		The original chart equations are $\Dt(\psi,v,b)=(v^3,-n+M,I)$.
		For $\partial_*=\partial_{y_j}$ of normal count $\epsilon$ use
		\begin{equation}\label{eq:low-direct}
			\Dt\partial_* f=\partial_*\Dt f
			-(\partial_*v^a)\bpd_a f
			+\kappa(z\partial_*W+\epsilon W) f_z .
		\end{equation}
		For $f=\psi,v,b$ the target weight is $m-1+t_f+\epsilon$.
		The horizontal transport term uses $\|\partial_*v\|_\infty$
		and the unshifted norm of $\bpd f$.
		The $z\partial_*W$ term uses $\|z^{t_f/2}f_z\|_\infty$
		and $\|\partial_*W\|_{[m+1+\epsilon]}$.
		For $\epsilon=1$ the last term uses $\|W\|_\infty$ directly.
		The undifferentiated and differentiated $v^3$ in the height equation
		are controlled by $\Hs^1_{m-1}$ via \eqref{eq:hardy-shift}.
		The terms $n,M,I$ use the ordinary product bound following
		\eqref{eq:row-bound} with indices $0,4,2,2$ for $n,b\,Lb,b\,b\,n,b\,Lv$,
		respectively, and the indicated powers of $z$.
		If $\partial_z$ hits a power of $z$, the one-hit bound in the proof of Lemma~\ref{lem:comm-t-est}
		apply with $D'$ the identity, using $\|b\|_\infty$ for one factor.
		The remaining contributions are the same weight and cutoff terms
		as before. This proves the estimate for \eqref{eq:EN-low} directly.
		
		\emph{Interior.}
		For $d\ge1$ take ordinary Cartesian derivatives. The first variation
		calculation of Proposition~\ref{prop:triple} now has $R_\beta,V_\beta,H_\beta$
		in place of $R,V,H$, $n=\nabla r$, $L=\nabla$, and no $kD'W$ term.
		Put $J_f^\beta=[\partial_x^\beta,\Dt]f-
		V_\beta\cdot\nabla f$ and $P_r=-\kappa\mathfrak P_D(r,W)$
		with Cartesian derivatives. In \eqref{eq:zero-order-Fv} replace
		$C_t(f)$ by $J_f^\beta$ (in particular $C_t(z)$ by $J_r^\beta$), all $C_i$ by zero and $E_F$ by
		$\mathfrak P_D[F]$. Add $P_r$ to $F_r$ and $\alpha_0 bP_r/r$
		to $F_b$. These are all the interior remainders. In each split product
		a single gradient factor can have order at most $d$ after differentiation.
		Write a monomial as $a(r,b)\nabla f$. Its split
		terms with $1\le j\le d-1$ derivatives on $a$ are bounded by
		\[
		C\big(\|\nabla a\|_\infty\|f\|_{H^d}
		+\|\nabla f\|_\infty\|\nabla a\|_{H^{d-1}}\big)
		\]
		by interpolation on the two gradients at order $d-1$.
		The residual of $\partial^\beta a-a'(r,b)\partial^\beta(r,b)$
		is bounded in $L^2$ by $C(A)U_N$ by the product rule and
		unweighted interpolation at order $d$. The transport commutator
		has the same two-gradient bound. All coefficients are controlled
		on the interior by $C(A)$ since $r$ is separated from zero there.
		The pairings \eqref{eq:acoustic-k-exact}--\eqref{eq:alfven-exact}
		apply with $k=0$, $z=r$ and physical derivatives.
		For $\beta=0$ use \eqref{eq:gp-sys} directly with
		$\|\nabla(r,v,b)\|_\infty\le C(A)$ in the interior and the
		first-order norm for the differentiated factor. Summation gives \eqref{eq:dEN-D}.
	\end{proof}
	
	\section{Extended Relative Energy, Linearized Stability, and the Magnetic Decay Threshold}\label{sec:uniqueness}
	
	\subsection{Two-sided extended relative energy and uniqueness}
	Let $U_i=(r_i,v_i,B_i)$, $i=1,2$, where
	$\rho_i=r_i^m$ and $B_i=r_i^{\alpha_0}b_i$. Assume that
	$(r_i,v_i,b_i)$ solve \eqref{eq:gp-sys} on moving domains
	$\Omega_i(t)$ with boundaries $\Gamma_i(t)=\partial\Omega_i(t)$ on $[0,T]$, with the kinematic boundary condition,
	$r_i,v_i$ continuously differentiable up to the moving faces,
	$\mathcal A_i\in L^\infty_t$ and $\mathcal B_i\in L^1_t$.
	We take the interior equations in distributions and the spatial
	derivatives in the control norms in the weak sense. Initial values
	are traces from the fluid. The kinematic condition is classical.
	Here and below we use the following representatives.
	
	\begin{lemma}[Interior regularity and extension across the face]
		\label{lem:weak-face}
		Under these hypotheses, $b$ is locally Lipschitz in
		space-time in the fluid. The zero extensions of $\rho,B$ belong
		to $C^0\cap W^{1,1}_{\rm loc}$ in space-time. Their weak first
		derivatives are the zero extensions of the interior derivatives.
	\end{lemma}
	\begin{proof}
		Suppress the state index. On a compact cylinder in the fluid let
		$\eta=\min r>0$ and $A=1+\|\mathcal A\|_{L^\infty_t}$.
		By \eqref{eq:A-def}, almost everywhere there,
		\[
		|b|\le A\eta^{-1/2},\qquad
		|\nabla b|\le A\eta^{-3/2},\qquad
		|\partial_t b|\le |v||\nabla b|+C_\kappa|\nabla v||b|.
		\]
		The last bound follows in distributions from the induction equation,
		whose right side after solving for $\partial_t b$ is a bounded
		function on this cylinder since $v$ is $C^1$. This gives the
		locally Lipschitz representative, including one-sided traces at
		time endpoints. The representatives agree on overlaps.
		
		On the fluid side, with $V_*=1+\sup |v|$ on the compact
		comparison neighborhood, the product rule and the equations give
		\[
		\begin{aligned}
			|\rho|+|B|&\le r^m+A r^{(m+1)/2},\\
			|\nabla\rho|+|\partial_t\rho|
			&\le C_A(V_*+\mathcal B)r^{m-1},\\
			|\nabla B|+|\partial_t B|
			&\le C_A V_* \mathcal B\, r^{m/2}.
		\end{aligned}
		\]
		Indeed $r^{-m/2}\nabla B=\alpha_0 b\otimes\nabla r+r\nabla b$
		in the convention $(\nabla B)_{ij}=\partial_j B^i$.
		For the time derivative use the material induction equation.
		The bounds are locally integrable up to the face by the chart
		Jacobian bounds and $m>0$. The first line extends to every interior
		point by continuity and gives continuity of the zero extensions.
		
		Let $\beta$ be smooth, zero below one and one above two.
		Extend $\beta(r/\epsilon)G$ by zero for $G=\rho,B$.
		For any time or space derivative $\partial$, the extra term is
		$\epsilon^{-1}\beta'(r/\epsilon)(\partial r)G$. Its space-time
		$L^1$ norm on a compact comparison interval is bounded by
		\[
		C_A\big(\epsilon^m+\epsilon^{(m+1)/2}\big)
		\int (V_*+\epsilon\mathcal B(t))\dd t .
		\]
		Here the layer has volume $O_A(\epsilon)$ at each time and
		$|\partial_t r|\le A|v|+\kappa r|\dv v|$.
		This tends to zero. The dominated convergence theorem applied to the other term gives
		the asserted weak derivatives for both extensions.
	\end{proof}
	We use these representatives throughout the comparison.
	We use the physical-vacuum charts with margins from
	\eqref{eq:chart-pv}--\eqref{eq:J-def}, on a finite cover of the
	comparison interval if needed. We impose no condition on
	$\dv B_i$. Extend $\rho_i$ and $B_i$ by zero outside the fluid.
	Constants in this section may depend on $m$ and the fixed atlas.
	All estimates involving $\mathcal B_i$ are for almost every
	time.
	
	\emph{Reflection across a single graph.}
	Suppress the state index. Denote the distance to $\Gamma_t$ by $d$
	and write $A$ for one plus a uniform bound for the two $\mathcal A_i$
	on the comparison interval. Constants denoted by $C_A$ may also
	depend on the quantitative atlas and on $m$. We first describe
	the extension in an enthalpy chart. For $f=\psi,v$ put
	\begin{equation}\label{eq:1st-reflect}
		\widetilde f(t,y',-z)=2f(t,y',0)-f(t,y',z),\qquad z>0 .
	\end{equation}
	Values and all first derivatives in $t,y',y_3$ match across the
	face. In particular $J_{\widetilde\psi}(-z)=J_\psi(z)$ on the entire
	reflected strip. The strip requires only the original bounds on $J$
	and the chart margins.
	
	Here is the physical description, also valid for a direction $e$
	transverse to the face even when enthalpy is not used as a coordinate
	in that direction. In an orthonormal frame with last axis $e$,
	write the face as $x_3=h(t,x')$ with the fluid below it. For an
	exterior point set
	\[
	l=x_3-h(t,x'),\qquad p=x-le,\qquad y=x-2le,\qquad
	N_h=(-\nabla' h,1).
	\]
	Use the signed enthalpy and velocity
	\begin{equation}\label{eq:phys-reflection}
		s_e(t,x)=-r(t,y),\qquad u_e(t,x)=2v(t,p)-v(t,y).
	\end{equation}
	In the enthalpy chart $h=\psi(t,x',0)$ and the last physical
	coordinate of $y$ is $2h-x_3$. Thus inversion
	of \eqref{eq:1st-reflect} gives exactly \eqref{eq:phys-reflection}.
	For any transverse graph, $r(t,p)=0$ and
	$2p-y=x$. Differentiating these identities in space and time shows
	that the two extensions match the interior first derivatives at
	the face. Here and below $f\asymp_A g$ means $C_A^{-1}f\le g\le C_A f$ and $f\lesssim_A g$ means $f\le C_A g$. On a smaller graph patch, $l\asymp_A d$ and
	$r(t,p-\sigma e)\asymp_A\sigma$ for $0<\sigma\le l$. Indeed the
	distance to a Lipschitz graph is comparable to the vertical gap,
	and $r$ is comparable to distance by the original enthalpy charts.
	Figure~\ref{fig:collar-reflection} illustrates this construction and the common collar width $\delta_*$ used below.
	\begin{figure}[ht]
		\centering
		\begin{tikzpicture}[>=stealth,font=\small]
			\begin{scope}
				\fill[OIorange!15] (0,1.1) rectangle (5.1,2.75);
				\fill[OIreddishpurple!25] (0,1.1) rectangle (5.1,1.95);
				\draw[OIvermilion,thick,dashed] (0,1.1)--(5.1,1.1) node[right]{$\Gamma_2$};
				\draw[OIblue,thick] (0,1.95)--(5.1,1.95) node[right]{$\Gamma_1$};
				\draw[OIorange,very thick,dotted] (0,2.75)--(5.1,2.75);
				\draw[<->] (4.65,1.15)--(4.65,2.7) node[midway,left,fill=white,inner sep=1.5pt]{$\delta_*$};
				\node at (2.1,1.52){$\Omega_1\setminus\overline{\Omega_2}$};
				\node at (2.1,0.65){$\Omega_1\cap\Omega_2$};
				\node at (2.1,2.36){exterior of both fluids};
				\node at (2.55,-.3){(a) comparison collar};
			\end{scope}
			\begin{scope}[xshift=7.1cm]
				\fill[OIskyblue!13] (0,0)--(5.3,0)--(5.3,1.65)--(0,1.25)--cycle;
				\draw[OIvermilion,thick] (0,1.25)--(5.3,1.65) node[right]{$\Gamma$};
				\draw[->] (.55,1.72)--(.55,2.65) node[above]{$e$};
				\draw[dashed] (2.65,.32)--(2.65,2.58);
				\draw[<->] (1.85,.32)--(1.85,1.43) node[midway,left]{$l$};
				\draw[<->] (1.85,1.47)--(1.85,2.58) node[midway,left]{$l$};
				\fill[OIblue] (2.65,.32) circle (2pt) node[right,black]{$y,\quad r(y)=z$};
				\fill[OIvermilion] (2.65,1.45) circle (2pt) node[above right,black]{$p,\quad r(p)=0$};
				\draw[OIbluishgreen,thick,fill=white] (2.65,2.58) circle (2pt) node[right,black]{$x,\quad s_e(x)=-z$};
				\node at (2.65,-.3){(b) reflection along $e$};
			\end{scope}
		\end{tikzpicture}
		\caption{The excess lies in the reference collar in (a), whose width $\delta_*$ is marked by the vertical arrow.
			In (b) the point $p$ on the graph bisects the segment $[y,x]$.
			The direction $e$ need not be normal to the face.}
		\label{fig:collar-reflection}
	\end{figure}
	
	\emph{A partition adapted to the moving face.}
	We give a global construction for each solution separately. Its
	purpose is to control the material derivative of the partition
	without any bound on the constant part of the velocity. For
	a local comparison on a single patch use just that graph with
	weight one.
	
	Write $\nu$ for the outward unit normal and $B_r(x)$ for the open ball of radius $r$ centered at $x$. The margins, the
	one-sheet condition and the slope bounds give constants $R>0$,
	$0<c\le1$ such that for every $q\in\Gamma_t$ the part of the
	boundary in $B_{2R}(q)$ lies in one larger graph chart, with
	$\nu\cdot e\ge 2c$ there for its vertical axis $e$, after decreasing
	$c$ if necessary. Fix a finite $c$-net $\{e_a\}$ of the unit sphere
	of cardinality at most $C c^{-2}$. Some $e_a$ then satisfies
	$\nu\cdot e_a\ge c$ throughout that patch. We reduce $R$
	so that local paths used below stay within the enlarged charts.
	The constants $R,c$ use only $A$ and the atlas.
	
	The $C^1$ velocity and kinematic condition transport the compact face
	by a $C^1$ flow. This follows locally by solving the horizontal
	particle equation on the graph and differentiating its height along
	that equation. Overlapping paths coincide by uniqueness. Along any
	such path $p_j$ its unit normal $\nu_j$ satisfies
	\[
	\dot p_j=v(t,p_j),\qquad
	\dot\nu_j=-(I-\nu_j\otimes\nu_j)(\nabla v(t,p_j))^T\nu_j .
	\]
	Here $I$ is the identity matrix. Indeed tangent vectors evolve by multiplication by $\nabla v$, so
	differentiating orthogonality and unit length gives this formula.
	By uniform continuity of the position and normal on the product of
	the initial face and the compact time interval, choose finitely many
	paths $p_j$, $1\le j\le M$, so that every $p\in\Gamma_t$ has a sample
	with $|p-p_j(t)|<R/32$ and $|\nu(t,p)-\nu_j(t)|<c/8$.
	
	Choose a smooth $0\le H_R\le4$ equal to zero on $B_{R/8}(0)$ and
	four outside $B_{R/2}(0)$, with $|\nabla H_R|\le C/R$.
	For $\epsilon>0$ satisfying $\epsilon\log M\le c/8$ set
	\[
	f_{aj}=\nu_j\cdot e_a+H_R(x-p_j),\qquad
	g_a=-\epsilon\log\sum_{j=1}^M\exp(-f_{aj}/\epsilon),\qquad
	\eta_a=\frac{\zeta(g_a)}{\sum_b\zeta(g_b)} .
	\]
	Here $\zeta$ is smooth, nondecreasing, zero below $c/2$ and one
	above $3c/4$. Since $\min_j f_{aj}-c/8\le g_a\le\min_j f_{aj}$,
	the denominator is at least one for $d<R/32$. Indeed take a chart
	at a nearest face point and a net direction within $c$ of its
	axis. All samples within $R/2$ of $x$ have
	normal component at least $c$ in this direction, and the remaining
	samples have $f_{aj}\ge3$. Conversely, if $g_a>3c/8$, every point
	of the face within $R/16$ of $x$ has $\nu\cdot e_a\ge c/4$ by
	using its approximating sample, for which the penalty vanishes.
	
	This last bound gives a graph with uniform margins
	in direction $e_a$. In the original graph at a nearest point take
	a convex base disk of fixed radius $r_0$ so small that its graph
	lies in $B_{R/16}(x)$ for $d<R/64$. Project onto the plane $e_a^\perp$ orthogonal to $e_a$.
	On any chord the projected difference is the projection of
	$(\Delta x',a_{\rm av}\cdot\Delta x')$, where $a_{\rm av}$ is the
	average of the original slope on the base segment. The absolute
	determinant of this linear map on the base plane is
	$|(-a_{\rm av},1)\cdot e_a|\ge c/4$, by averaging the oriented
	bound. Its norm is uniformly bounded. Thus the projection has a
	uniform lower Lipschitz bound $c_1>0$ and is locally invertible.
	Its image contains the disk of radius $c_1r_0$ about the projected
	center, since the image of the boundary circle lies outside this
	disk. The graph over that disk has uniformly bounded slope.
	Shrinking the physical collar by a fixed factor therefore ensures
	that the projection of $x$ and its reflected segment are in the
	patch, away from the artificial sides. Uniqueness of the local
	graph gives the same projection for any choice of nearest point:
	the candidate intersections are within $C_A d$ of $x$ and hence
	in the same original disk after this reduction. The implicit
	function theorem gives $C^1$ dependence on $t,x$ on an open
	neighborhood of each active support.
	
	Write $s_a,u_a$ for \eqref{eq:phys-reflection} with $e=e_a$,
	and set $s=\sum_a\eta_a s_a$, $u=\sum_a\eta_a u_a$ outside.
	The matching first derivatives and $\sum_a\eta_a=1$ give $C^1$
	extensions of $r,v$, with $-s\asymp_A d$. We will use the bound
	\begin{equation}\label{eq:partition-material}
		|\nabla\eta_a|\le C_A,\qquad
		|(\partial_t+u\cdot\nabla)\eta_a|\le C_A\mathcal B(t).
	\end{equation}
	Each derivative of $g_a$ is a convex combination of the corresponding
	derivatives of $f_{aj}$, independently of $M,\epsilon$. In a
	material derivative the penalty contributes
	$\nabla H_R(x-p_j)\cdot(u-v(t,p_j))$. Wherever this gradient is
	nonzero, $p_j$ and all the reflected points and face projections
	lie in a common larger chart. Any two of these points can be joined
	in the fluid closure by a path of length at most $C_A R$: descend
	vertically from each to a common depth below the graph and join
	horizontally, using the slope bound and the reserved margins.
	Thus $|u-v(t,p_j)|\le C_A R\|\nabla v\|_\infty$, since the
	coefficients in each velocity reflection sum to one. The evolution of $\nu_j$ and the denominator bound prove
	\eqref{eq:partition-material}. The sample count and $\epsilon$
	may depend on the solution. Neither the width nor the first
	derivative estimates depend on those choices.
	
	Carry out the construction on a slightly larger collar than needed.
	Let $r_{\rm tr}>0$ be a uniform radius for the local boundary
	trace comparison in Section~\ref{subsec:two-state}. Take a common physical width
	$\delta_*\le\min(1,\delta_b/4,r_{\rm tr}/8)$
	for both states, leaving an exterior margin. Denote the resulting
	extensions by $\tilde r_i,\tilde v_i$. Farther out a smooth
	space-time cutoff can join them to a negative constant and zero,
	respectively, using the margin and compactness. Only the original
	extensions on the smaller collar appear in the estimates.
	On intervals where each excess lies in the other state's collar
	define the directed and two-sided relative energies by
	\begin{equation}\label{eq:Rsym-def}
		\begin{aligned}
			\mathcal{R}(U_1 \mid U_2)(t) &:= \int_{\R^3} \left[\Phi_p(\rho_1, \tilde r_2) + \frac{1}{2}\rho_1\abs{v_1 - \tilde v_2}^2 + \frac{1}{2}\abs{B_1 - B_2}^2\right] \dd x, \\
			\mathcal{R}_{\mathrm{sym}}(t) &:= \mathcal{R}(U_1 \mid U_2)(t) + \mathcal{R}(U_2 \mid U_1)(t),
		\end{aligned}
	\end{equation}
	where the enthalpy potential density is
	\begin{equation}\label{eq:Phi-p-def}
		\Phi_p(\rho_1, \tilde r_2) := \frac{1}{\kappa + 1}\rho_1^{\kappa + 1} - \rho_1 \tilde r_2 + \frac{\kappa}{\kappa + 1}(\tilde r_2)_+^{m + 1},
	\end{equation}
	with $(\tilde r_2)_+ := \max\{\tilde r_2, 0\}$. For $\tilde r_2 \le 0$
	every term in \eqref{eq:Phi-p-def} is nonnegative. For $\tilde r_2 > 0$,
	Young's inequality with the conjugate exponents $\kappa + 1$ and
	$m + 1 = (\kappa+1)/\kappa$ gives
	$\rho_1\tilde r_2 \le \rho_1^{\kappa+1}/(\kappa+1) + \tilde r_2^{m+1}/(m+1)$,
	so $\Phi_p \ge 0$ everywhere on $\R^3$:
	\begin{equation}\label{eq:Phi-p-bounds}
		\Phi_p(\rho_1, \tilde r_2) =
		\begin{cases}
			\frac{1}{\kappa+1}\rho_1^{\kappa+1} + \frac{\kappa}{\kappa+1}\rho_2^{\kappa+1} - \rho_1\rho_2^\kappa \asymp_m (r_1 + r_2)^{m-1}(r_1 - r_2)^2 & \text{on } \Omega_1\cap\Omega_2,\\[2pt]
			\frac{1}{\kappa+1}\rho_1^{\kappa+1} + \rho_1(-\tilde r_2) \ge \rho_1(-\tilde r_2) & \text{on } \Omega_1\setminus\Omega_2,\\[2pt]
			\frac{\kappa}{\kappa+1} r_2^{m+1} & \text{on } \Omega_2\setminus\Omega_1,\\[2pt]
			0 & \text{elsewhere}.
		\end{cases}
	\end{equation}
	On $\Omega_1\cap\Omega_2$, writing $g(s) := \frac{1}{\kappa+1} s^{\kappa+1} - s\rho_2^\kappa + \frac{\kappa}{\kappa+1}\rho_2^{\kappa+1}$ gives $g(\rho_2) = g'(\rho_2) = 0$ and $g''(s) = \kappa s^{\kappa - 1}$, so Taylor's integral formula yields $\Phi_p(\rho_1, r_2) = \kappa\int_{\rho_2}^{\rho_1}(\rho_1 - s) s^{\kappa - 1}\dd s \asymp_\kappa (\rho_1 + \rho_2)^{\kappa - 1}(\rho_1 - \rho_2)^2 \asymp_m (r_1 + r_2)^{m-1}(r_1 - r_2)^2$ (using $\rho_\ell = r_\ell^m$ and the mean value theorem). Moreover, on $\Omega_1\cap\Omega_2 \cap \{\rho_1 < \frac{1}{2}\rho_2\}$, setting $\lambda := \rho_1/\rho_2 \in (0, \frac{1}{2})$ gives $\Phi_p(\rho_1, r_2) = r_2^{m+1} h(\lambda)$ with $h(\lambda) := \frac{1}{\kappa+1}\lambda^{\kappa+1} - \lambda + \frac{\kappa}{\kappa+1}$; since $h'(\lambda) = \lambda^\kappa - 1 < 0$ on $(0, 1)$, we have $h(\lambda) \ge h(\frac{1}{2}) = \frac{1}{\kappa+1}\big(2^{-\kappa-1} + \kappa - \frac{\kappa+1}{2}\big) =: c_m > 0$, proving the strict lower bound $\Phi_p(\rho_1, r_2) \ge c_m r_2^{m+1}$.
	
	\begin{proposition}[Two-sided extended relative energy and uniqueness]\label{prop:rel-energy}
		On $[0,T]$ there is a common physical collar width $\delta_*>0$
		depending only on $m$, the quantitative atlas and
		$A=1+\operatorname*{ess\,sup}_{\tau\in[0,T]}
		(\mathcal A_1(\tau)+\mathcal A_2(\tau))$, such that on any
		subinterval where each fluid excess lies in the other state's
		exterior collar,
		\begin{equation}\label{eq:rel-gronwall}
			\frac{\mathrm{d}}{\mathrm{d}t}\mathcal R_{\rm sym}(t)
			\le C_A(1+\mathcal B_1(t)+\mathcal B_2(t))\mathcal R_{\rm sym}(t)
			\quad\text{for a.e.\ }t .
		\end{equation}
		The inequality holds also for the constrained equations \eqref{eq:mhd-orig}. In particular, if $U_1(0) = U_2(0)$, then $U_1 \equiv U_2$ on $[0, T]$.
	\end{proposition}
	
	\begin{proof}
		We derive a local balance for unconstrained solutions of \eqref{eq:gp-sys}.
		
		\emph{Exterior errors.} Write $s=\tilde r_2$, $u=\tilde v_2$,
		$D_u=\partial_t+u\cdot\nabla$, $d=\dist(x,\Gamma_2)$ and
		take $A$ as in the statement. On the exterior collar we claim
		\begin{equation}\label{eq:exterior-errors}
			E_s=D_u s+\kappa s\dv u,\qquad E_u=D_u u+\nabla s,\qquad
			|E_s|+\sqrt d\,|E_u|\le C(A)d(1+\mathcal B_2).
		\end{equation}
		We first verify this for one direction, using the notation of
		\eqref{eq:phys-reflection} and suppressing the state index $2$.
		For short write $D_e=\partial_t+u_e\cdot\nabla$, $W=\dv v$,
		$M=\Lgp(r,b)$, and
		\[
		w_e=v(p)-v(y),\qquad \tau_e=w_e-(w_e\cdot N_h)e.
		\]
		The kinematic condition gives $D_e l=(u_e-v(p))\cdot N_h$.
		Since $u_e-v(p)=w_e$ and $u_e-v(y)=2w_e$,
		\[
		D_e p=v(p)+\tau_e,\qquad D_e y=v(y)+2\tau_e .
		\]
		The bound $|M|\le C_A\sqrt r\,\mathcal B_2$ follows from
		\eqref{eq:Lgp-def} by using $\sqrt r\,b$ in the bounded norm and
		$b,r\nabla b$ in the integrable one. Thus $\Dt v(p)=-\nabla r(p)$
		by continuity at almost every time. From
		$\nabla s_e=-\nabla r(y)+2 N_h(e\cdot\nabla r(y))$ and
		$\nabla r(p)=N_h(e\cdot\nabla r(p))$ we obtain
		\begin{equation}\label{eq:reflection-residual}
			\begin{aligned}
				D_e s_e&=\kappa r(y)W(y)-2\tau_e\cdot\nabla r(y),\\
				D_e u_e+\nabla s_e
				&=2N_h\big[e\cdot(\nabla r(y)-\nabla r(p))\big]-M(y)\\
				&\quad+2\big(\nabla v(p)-\nabla v(y)\big)\tau_e .
			\end{aligned}
		\end{equation}
		The matrices $\nabla p$ and $\nabla y$ are bounded, whence
		$|\nabla s_e|\le C_A$ and $|\nabla u_e|\le C_A\mathcal B_2$.
		Along $p-\sigma e$ integrate either
		$|\nabla v|\le\mathcal B_2$ or
		$|\nabla v|\le C_A\sigma^{-1/2}$ to find
		\[
		|w_e|+|\tau_e|\le C_A\min(d\mathcal B_2,\sqrt d).
		\]
		In the original chart $\nabla r=J^{-1}(\bpd\psi,-1)$ and
		\eqref{eq:B-def} gives $\sqrt r\,|\nabla^2r|\le C_A\mathcal B_2$
		by differentiation with $L_i$. Consequently
		$|\nabla r(y)-\nabla r(p)|\le C_A\sqrt d\,\mathcal B_2$.
		For weak second derivatives this integration is valid along every
		such segment: on $l2^{-j-1}\le \sigma\le l2^{-j}$ a neighborhood
		of the segment has $r\gtrsim_A l2^{-j}$, so the continuous gradient
		is locally Lipschitz there with constant at most
		$C_A(l2^{-j})^{-1/2}\mathcal B_2$. Subdivide that piece into
		balls, add the bounds along the segment and sum the geometric
		series, using continuity at $p$. Use $d\mathcal B_2$ for $\tau_e$
		in the first line of \eqref{eq:reflection-residual} and $\sqrt d$
		in the last. Since $|s_e|\lesssim_A d$, these estimates prove
		\eqref{eq:exterior-errors} for one direction.
		
		For the combined extension we need the following comparisons on
		active patches:
		\begin{equation}\label{eq:reflection-values}
			|s_a-s_b|\le C_A d,\qquad
			|u_a-u_b|\le C_A\min(d\mathcal B_2,\sqrt d).
		\end{equation}
		The first follows from the signed enthalpy bounds. For the second,
		all the interior points and projections in the two formulas
		\eqref{eq:phys-reflection} lie within $C_A d$ of each other.
		In a common original graph descend from each point to the same
		horizontal plane at depth comparable to $d$ below the graph
		throughout this patch of diameter $O_A(d)$. This is possible by
		the slope bound, reducing the collar once if needed. The vertical
		and horizontal portions have length $O_A(d)$. On the vertical
		portions $r$ grows at least linearly in the downward distance
		traveled, and on the horizontal portion $r\gtrsim_A d$.
		Integration of the two gradient bounds for $v$ gives both
		estimates, including for the velocity difference between $u_a(x)$
		and the trace at any face point within a fixed multiple of $d$.
		The same path argument with separation $h_0$ in place of $d$
		bounds differences of nearby boundary traces by $C_A\sqrt{h_0}$.
		In detail, the uniform graph margins give a radius $r_{\rm tr}>0$
		such that two face points at distance $h_0\le r_{\rm tr}$ lie in
		one larger graph patch. Descend from both points to a common plane
		at depth comparable to $h_0$ below the graph on the connecting
		horizontal segment. The slope bound and the margins keep the path
		in that patch. On each descending segment $r$ grows at least
		linearly in the distance traveled. On the horizontal segment
		$r\gtrsim_A h_0$. Integrating $|\nabla v|\le C_A r^{-1/2}$
		gives $|v(p)-v(q)|\le C_A\sqrt{h_0}$.
		The radius is chosen from the atlas before fixing $\delta_*$.
		Let $E_{s,a},E_{u,a}$ be the one-chart residuals. At each point
		choose an active index $b$. Since the derivatives of the partition
		sum to zero, direct expansion gives
		\begin{align*}
			E_s-\sum_a\eta_a E_{s,a}
			&=\sum_a\eta_a\big((u-u_a)\cdot\nabla s_a+
			\kappa(s-s_a)\dv u_a\big)\\
			&\quad+\sum_a\big((D_u\eta_a)(s_a-s_b)
			+\kappa s\nabla\eta_a\cdot(u_a-u_b)\big),\\
			E_u-\sum_a\eta_a E_{u,a}
			&=\sum_a\eta_a((u-u_a)\cdot\nabla)u_a\\
			&\quad+\sum_a\big((D_u\eta_a)(u_a-u_b)
			+\nabla\eta_a(s_a-s_b)\big).
		\end{align*}
		In the first identity use $|u-u_a|\le C_A d\mathcal B_2$ against
		$\nabla s_a$ and $|s-s_a|\le C_A d$ against $\dv u_a$. The terms
		with $D_u\eta_a$ are at most $C_A d\mathcal B_2$ by
		\eqref{eq:partition-material}. The remaining term uses
		$|s|\le C_A d$ and $|u_a-u_b|\le C_A d\mathcal B_2$.
		In the second identity use the $\sqrt d$ bound in
		\eqref{eq:reflection-values} against both $\nabla u_a$ and
		$D_u\eta_a$. The spatial partition term is $O_A(d)$.
		This proves \eqref{eq:exterior-errors}. Finally
		\[
		\nabla u=\sum_a\eta_a\nabla u_a+
		\sum_a(u_a-u_b)\otimes\nabla\eta_a
		\]
		gives $|\nabla u|\le C_A\mathcal B_2$. Each estimate uses at most
		one factor of the time-integrable control norm.
		
		\emph{The local balance.} Set $\rho=\rho_1$, $w=v_1-u$ on
		$\Omega_1$, $H=B_1-B_2$, $q_i=\dv B_i$ and
		$\Phi=\Phi_p(\rho,s)$. Terms containing $w$ are zero off $\Omega_1$.
		Define
		\begin{align*}
			e&=\Phi+\tfrac12\rho|w|^2+\tfrac12|H|^2,\\
			\mathcal F&=u e+\rho w(r_1-s+\tfrac12|w|^2)-(w\times B_1)\times H .
		\end{align*}
		Writing $\mathbf1_{12}$ and $\mathbf1_{1\setminus2}$ for the characteristic
		functions of the overlap and the first excess, respectively, we have
		\begin{align}
			\partial_t e+\dv\mathcal F
			&=-\kappa\Phi\dv u-\rho w\cdot((w\cdot\nabla)u)
			+H\cdot((H\cdot\nabla)u)-\tfrac12 |H|^2\dv u \notag\\
			&\quad-\mathbf1_{1\setminus2}\rho(E_s+w\cdot E_u)-q_1 w\cdot H
			\notag\\
			&\quad+\mathbf1_{12}w\cdot\left((\curl B_2)\times
			(B_1-(\rho/\rho_2)B_2)\right).\label{eq:dR-exact}
		\end{align}
		Using $D_u\rho=-\rho\dv u-\dv(\rho w)$,
		$\Phi_\rho=r_1-s$, $\Phi_s=\rho_2-\rho$ and
		$\Phi-\rho\Phi_\rho-\kappa s\Phi_s=-\kappa\Phi$.
		Moving $(r_1-s)\rho w$ into the flux cancels the pressure
		difference in the kinetic equation. The unconstrained induction
		equations give
		\[
		D_u H+H\dv u-(H\cdot\nabla)u=\curl(w\times B_1)-w q_1 .
		\]
		Pairing with $H$ gives the magnetic flux and
		$-w\cdot((\curl H)\times B_1)$, which cancels the first curl
		in the kinetic equation.
		
		We justify the balance in distributions. By
		Lemma~\ref{lem:weak-face}, the zero extensions are locally bounded
		$W^{1,1}$ functions. Extend $v_1$ by reflection locally before
		forming $w$. Each occurrence of $w$ off the first fluid is
		multiplied by $\rho$ or $B_1$ in the energy and flux.
		In the flux write $\rho(r_1-s)=\rho^{1+\kappa}-\rho s$.
		The only density powers to differentiate are then
		$\rho^{1+\kappa}$ and $(s_+)^{m+1}$. Both positive-part power
		functions are $C^1$ with bounded derivative on bounded ranges.
		Thus the Sobolev chain rule and the product rule for bounded
		$W^{1,1}$ factors apply separately to the energy and flux.
		On the second fluid alone the balance reduces to that for
		$p(\rho_2)+|B_2|^2/2$ transported by $u=v_2$, with right side
		$-\kappa p(\rho_2)\dv u+B_2\cdot((B_2\cdot\nabla)u)
		-|B_2|^2\dv u/2$. Outside both fluids all terms vanish.
		The moving graphs have zero space-time volume. The weak derivatives
		just computed have no surface part, so the almost-everywhere
		calculation gives \eqref{eq:dR-exact} on the entire common neighborhood. In particular
		the integrals of the energy against smooth spatial cutoffs have
		absolutely continuous representatives. They agree with the
		specified integrals at every time. The interior fields
		are continuous and the zero extensions of $\rho_i,B_i$ are
		continuous across each moving face by their uniform vanishing
		bounds. The velocity factor in the kinetic term remains bounded.
		The dominated convergence theorem applied on the fixed compact neighborhoods
		therefore gives continuity of the integrals.
		
		\emph{Bounds and localization.} We have
		$|q_i|+|\curl B_i|\le C(A)\sqrt{\rho_i}\mathcal B_i$
		and $|B_i|\le C(A)\sqrt{\rho_i r_i}$.
		The exterior terms are bounded by $C(A)(1+\mathcal B_2)e$ by
		\eqref{eq:exterior-errors} and $\rho d\lesssim_A\Phi$.
		Keep the divergence term separate. Put
		\begin{equation}\label{eq:div-defect-I}
			\mathfrak q_i(t)=\|\rho_i^{-1/2}\dv B_i\|_{L^\infty(\Omega_i(t))}
			\le C(A)\mathcal B_i(t).
		\end{equation}
		Thus $|q_1 w\cdot H|\le \mathfrak q_1 e$ by the kinetic
		and magnetic parts of $e$.
		On the overlap put $\lambda=\rho/\rho_2$. For $\lambda\ge1/2$,
		split the last magnetic factor into $H+(1-\lambda)B_2$ and use
		\[
		\frac{(1-\lambda)^2}{\lambda}\le C_m
		\left(\frac{\lambda^{\kappa+1}}{\kappa+1}-\lambda+
		\frac{\kappa}{\kappa+1}\right).
		\]
		This follows by Taylor expansion at one and growth at infinity.
		Thus the product of the curl and this factor is bounded by
		$C(A)\mathcal B_2\sqrt\rho(|H|+\sqrt\Phi)$.
		For $\lambda<1/2$ keep $B_1-\lambda B_2$ intact. Its size is
		at most $C(A)\sqrt{\rho r_2}$ and $\Phi\gtrsim_m\rho_2 r_2$,
		giving the same bound. Consequently, writing
		$a_{1|2}=C(A)(1+\mathcal B_2)+\mathfrak q_1$, we have
		\begin{equation}\label{eq:cone-bounds}
			|\partial_t e+\dv\mathcal F|\le a_{1|2}\,e,\qquad
			|\mathcal F|\le V_* e ,
		\end{equation}
		where the first expression is the absolute value of the
		integrable source in \eqref{eq:dR-exact}, and
		$V_*=C_A(1+\|v_1\|_\infty+\|u\|_\infty)$. This speed is used
		only to localize the comparison. It does not affect the collar
		width or the coefficient $a_{1|2}$.
		For the flux use $\rho(r_1-s)^2\le C(A)\Phi$ from
		\eqref{eq:Phi-p-bounds} and the bound on $B_1$.
		
		In particular the directed energy is absolutely continuous
		and satisfies
		\begin{equation}\label{eq:directed-I}
			\left|\frac{\mathrm d}{\mathrm dt}\mathcal R(U_1\mid U_2)\right|
			\le a_{1|2}\,\mathcal R(U_1\mid U_2)
			\quad\text{for almost every }t .
		\end{equation}
		One can use a fixed cutoff equal to one on both fluid
		closures throughout a compact time interval. The flux vanishes
		off their union. Interchanging the states and adding gives
		\eqref{eq:rel-gronwall} with $a=C(A)(1+\mathcal B_1+\mathcal B_2)$
		by \eqref{eq:div-defect-I}. For the local assertion retain the
		direction $1|2$ in \eqref{eq:cone-bounds} and choose a ball
		$B_R(x_0)$ compactly contained in a common physical neighborhood
		and an initial time $s_0$. Set
		\[
		R(t)=R-\int_{s_0}^t V_*(a)\dd a,\qquad
		\zeta_\epsilon(t,x)=\xi\left(
		\frac{R(t)-\sqrt{|x-x_0|^2+\epsilon^2}}{\epsilon}\right),
		\]
		where $0\le\xi\le1$ is smooth and nondecreasing, vanishes on
		$(-\infty,0]$ and equals one on $[1,\infty)$. While $R(t)>0$,
		\[
		e\,\partial_t\zeta_\epsilon+\mathcal F\cdot\nabla\zeta_\epsilon
		\le \epsilon^{-1}\xi'(\cdot)\big(-V_* e+|\mathcal F|\big)\le0 ,
		\]
		with $\xi'$ evaluated at the cutoff argument. The time-dependent
		test is justified by smoothing $R(t)$ in $W^{1,1}$ for fixed
		$\epsilon$ or by the absolutely continuous product rule.
		Gr\"onwall's inequality and the dominated convergence theorem now give
		\begin{equation}\label{eq:local-ball-F}
			\int_{B_{R(t)}(x_0)} e(t)\dd x
			\le \exp\!\left(\int_{s_0}^t a_{1|2}(\tau)\dd\tau\right)
			\int_{B_R(x_0)} e(s_0)\dd x .
		\end{equation}
		Only the excess inside the test region must lie in the other
		chart's exterior collar. In the interior no reflection is needed.
		The local bound therefore also uses just the reference derivative
		norm if $q_1=0$ on the comparison region. Without imposing the
		divergence constraint, $a_{1|2}\le C(A)(1+\mathcal B_1+\mathcal B_2)$.
		Vanishing of the initial integral identifies the positive sets
		and fields on the shrinking balls, since the potential is strictly
		positive on either excess and controls equality of the densities
		on the overlap. Continuity of the graphs and interior representatives
		upgrades almost-everywhere equality there to equality of the
		physical descriptions. For identical global initial states the
		collar condition holds for short time by continuity. Restarting
		at every time of equality proves uniqueness on the full interval.
	\end{proof}
	
	\subsection{Two states at equal enthalpy}\label{subsec:two-state}
	The physical balance compares two states at a fixed point of space.
	The difference norm of the charts compares them at a fixed value of
	$r$. We relate the two comparisons, including the strip where
	only one density is positive.
	
	Write $r_i^+$ for the enthalpy in the fluid extended by zero, in
	contrast to the signed extension $\tilde r_i$. Define the energy
	density $e_\circ$ and the intrinsic relative energy $\mathcal I(U_1,U_2)$ by
	\begin{align}
		e_\circ&=(\rho_1-\rho_2)(r_1^+-r_2^+)+|B_1-B_2|^2
		+\min(\rho_1,\rho_2)|v_1-v_2|^2,\label{eq:intrinsic-density}\\
		\mathcal I(U_1,U_2)&=\int_{\R^3}e_\circ\dd x .\label{eq:intrinsic-I}
	\end{align}
	The velocity term is defined to be zero off the overlap. Write $e_{\rm sym}$
	for the density in \eqref{eq:Rsym-def}. Its potential part is exactly
	$(\rho_1-\rho_2)(\tilde r_1-\tilde r_2)$, since
	$(\tilde r_i)_+^{m+1}=\rho_i r_i^+$. Thus $e_\circ\le e_{\rm sym}$.
	
	\emph{Common boxes.}
	Use the same vertical direction, horizontal variables and vector
	frame for the two states in each boundary box $Q=Y\times(0,Z)$, where $Y$ is a rectangle and $Z>0$.
	Both graphs are defined with margins and
	$0<j_-\le J_i\le j_+$. For each $y'\in Y$ let
	\[
	g=|\psi_1(y',0)-\psi_2(y',0)|,\qquad
	X(z)=\max\{\psi_1(y',z),\psi_2(y',z)\},\qquad
	K=\max(1,2/j_-).
	\]
	We assume $4Kg\le Z$, that the intervening exterior strips lie in
	the reflection collars, and that the columns
	$X(Z)<x_3<X(0)$ lie in the common physical neighborhoods.
	They cover the union of the fluids together with a common interior
	set $U_0$ on which both enthalpies are bounded away from zero.
	These conditions define a common comparison atlas. They hold locally
	about any given state by first choosing a cover with positive margins
	and then taking the graphs close in $C^1$ and the interior enthalpies
	close in $C^0$. In particular a cover by smaller physical neighborhoods
	persists under small changes of the graphs.
	
	For a chart profile write $v_i(z),b_i(z)$ at $(y',\psi_i(y',z))$,
	suppressing $y'$, and set $G_i(z)=z^{\alpha_0}b_i(z)$.
	Define the squared equal-enthalpy distance $D_0^2$ in this atlas by
	\begin{align}
		d_Q(z)&=z^{m-1}|\psi_1(z)-\psi_2(z)|^2+
		z^m|v_1(z)-v_2(z)|^2+|G_1(z)-G_2(z)|^2, \notag\\
		D_0^2&=\sum_Q\int_Q d_Q(z)\dd y'\dd z+
		\int_{U_0}\big(|r_1-r_2|^2+|v_1-v_2|^2+|b_1-b_2|^2\big)\dd x .
		\label{eq:two-D0}
	\end{align}
	This is the order-zero difference in \eqref{eq:state-norm}, since
	$2\alpha_0=m+2$.
	
	\begin{proposition}[Comparison of the two differences]\label{prop:two-compare}
		In a common comparison atlas let $1+\mathcal A_1+\mathcal A_2\le A$.
		With constants depending only on $A,m$ and the quantitative atlas,
		\begin{equation}\label{eq:two-compare}
			D_0^2\asymp\mathcal I(U_1,U_2)\asymp\mathcal R_{\rm sym}(U_1,U_2),
			\qquad
			\sum_Q\int_Y g^{m+2}\dd y'\lesssim\mathcal I(U_1,U_2).
		\end{equation}
	\end{proposition}
	\begin{proof}
		Fix a column. We abbreviate $e(y',X(z))$ by $e[X(z)]$.
		For $z_2>z_1$ the drop $X(z_1)-X(z_2)$ lies between
		$j_-(z_2-z_1)$ and $j_+(z_2-z_1)$ by the same bounds for each
		graph. Thus $X$ is a bi-Lipschitz parametrization, even if the
		graphs exchange order many times. At $x_3=X(z)$ the larger enthalpy is $z$. If $X(z)=\psi_i(z)$, the other fluid either
		is absent or has enthalpy $q\le z$, since $\psi_j(z)\le X(z)$.
		
		\emph{The region $z\ge Kg$.} The depth below the other face is at
		least $j_-z-g\ge j_-z/2$. Hence $j_-z/(2j_+)\le q\le z$ and
		\[
		|\psi_i(z)-\psi_j(z)|=|\psi_j(q)-\psi_j(z)|\asymp z-q .
		\]
		The potential part of either density is comparable to
		$z^{m-1}(z-q)^2$ by the mean value theorem on comparable levels.
		From the definition of $\mathcal A$ we have
		\begin{equation}\label{eq:column-derivs}
			|v_j'(s)|\lesssim_A s^{-1/2},\qquad
			|G_j(s)|\lesssim_A s^{(m+1)/2},\qquad
			|G_j'(s)|\lesssim_A s^{(m-1)/2}.
		\end{equation}
		For the last inequality differentiate $s^{\alpha_0}b_j(s)$ and use
		$\sqrt s\,|b_j|+s^{3/2}|b_j'|\lesssim_A1$.
		Consequently
		\[
		z^m|v_j(z)-v_j(q)|^2+|G_j(z)-G_j(q)|^2
		\lesssim_A z^{m-1}(z-q)^2.
		\]
		Adding and subtracting the values at $q$ in both directions proves
		$d_Q(z)\asymp e_\circ[X(z)]\asymp e_{\rm sym}[X(z)]$ here.
		This proves the full claim on columns with $g=0$.
		
		\emph{The gap term.} Suppose $g>0$. On $0<z<g/(2j_+)$ the higher
		face still gives the upper graph and lies above the other fluid at
		level $z$. The graph difference is at least $g/2$ and the potential
		in $e_\circ$ equals $z^{m+1}$. Thus, writing $I_g=(0,Kg)$,
		\begin{equation}\label{eq:gap-lower}
			g^{m+2}\lesssim\int_{I_g} d_Q(z)\dd z,\qquad
			g^{m+2}\lesssim\int_{I_g} e_\circ[X(z)]\dd z .
		\end{equation}
		For $z\in I_g$ the graph difference is $O(g)$, and the signed
		exterior enthalpy, when needed, is $O(g)$. The potential and
		magnetic parts in all three expressions therefore have integrals
		bounded by a constant times
		\[
		\int_0^{Kg}\big(z^{m-1}g^2+z^m g+z^{m+1}\big)\dd z
		\lesssim g^{m+2}.
		\]
		
		\emph{Velocity in the gap.} Let $J_g=(Kg,2Kg)$.
		For any $\zeta\in J_g$ every velocity of state $i$ occurring in
		either comparison on $I_g$ differs from $v_i(\zeta)$ by at most
		$C(A)\sqrt g$. For interior values integrate \eqref{eq:column-derivs}
		from their actual level to $\zeta$. An exterior point in the
		gap is at distance $d\le g$ from the corresponding face. By the
		path estimate proving \eqref{eq:reflection-values} its extended
		velocity differs from the trace at a nearest face point by
		$C_A\sqrt d$ at most.
		
		Let $p$ be the face point of this state on the column and $x$ the
		exterior point in the gap. The vertical segment $[p,x]$ lies in
		the closed exterior collar by the common-box hypothesis, and
		$|x-p|\le g$. Divide it into
		\[
		L=\max\{1,\lceil 4|x-p|/r_{\rm tr}\rceil\}
		\]
		equal pieces with endpoints $x_0=p,\ldots,x_L=x$. For each
		$x_i$ choose a nearest face point $q_i$, taking $q_0=p$.
		The collar bound and the piece length give
		\[
		|q_i-q_{i-1}|\le 2\delta_*+r_{\rm tr}/4\le r_{\rm tr}/2.
		\]
		Also $|q_i-q_{i-1}|\le 3g$, since
		$\dist(x_i,\Gamma)\le |x_i-p|\le g$.
		The number $L$ is uniformly bounded by the chart parameters,
		as $g\le Z/(4K)$. The local trace estimate therefore yields
		\[
		|v(q_L)-v(p)|\le C_A\sum_{i=1}^L |q_i-q_{i-1}|^{1/2}
		\le C_A\sqrt g .
		\]
		No uniqueness of the nearest face points is required.
		Integrate \eqref{eq:column-derivs} from the trace to $\zeta$.
		This proves the stated bound using only values of the extension.
		All velocity weights on $I_g$ are bounded by $z^m$.
		Integrate the squared triangle inequality in $z$ and average in
		$\zeta\in J_g$. For each of the three velocity contributions $V_g$
		integrated over $I_g$ this gives
		\[
		V_g\lesssim_A g^{m+2}+
		\int_{J_g}\zeta^m|v_1(\zeta)-v_2(\zeta)|^2\dd\zeta .
		\]
		The second term belongs to the already comparable region. Using
		\eqref{eq:gap-lower} in each direction proves the column comparison.
		
		Integrate in $y'$ and use the Jacobian bounds for $X$. In $U_0$
		the densities are comparable to the Cartesian integrand in
		\eqref{eq:two-D0} by the positive lower bounds and the triangular
		change $B_i=r_i^{\alpha_0}b_i$. The cover and its finite multiplicity
		give \eqref{eq:two-compare}.
	\end{proof}
	
	\begin{corollary}[Stability for two moving domains]\label{cor:two-stability}
		Suppose two solutions of \eqref{eq:gp-sys} satisfy the hypotheses of
		Proposition~\ref{prop:rel-energy} on $[s,t]$ and admit common
		comparison boxes with uniform parameters. With
		$A=1+\operatorname*{ess\,sup}_{\tau\in[s,t]}
		(\mathcal A_1(\tau)+\mathcal A_2(\tau))$, one has
		\begin{equation}\label{eq:two-stability}
			D_0(t)^2+\mathcal I(t)+\sum_Q\int_Y g(t)^{m+2}\dd y'
			\le C_A\exp\!\left(C_A\int_s^t(1+\mathcal B_1+\mathcal B_2)\dd a\right)
			D_0(s)^2 .
		\end{equation}
		The same bound holds with $\mathcal I(s)$ on the right, up to a
		change of $C_A$.
	\end{corollary}
	\begin{proof}
		Apply \eqref{eq:two-compare} at the two endpoints of the integrated
		inequality \eqref{eq:rel-gronwall}.
	\end{proof}
	
	\begin{corollary}[Stability with one reference solution]\label{cor:directed-I}
		Under the hypotheses of Corollary~\ref{cor:two-stability},
		for either ordering $(i,j)$ of the two states,
		\begin{equation}\label{eq:one-sided-I}
			\begin{aligned}
				D_0(t)^2+\mathcal I(t)+\sum_Q\int_Y g(t)^{m+2}\dd y'
				&\le C_A D_0(s)^2
				\exp\!\left(\int_s^t a_{i|j}(\tau)\dd\tau\right),\\
				a_{i|j}&=C_A(1+\mathcal B_j)+\mathfrak q_i .
			\end{aligned}
		\end{equation}
		If both physical fields are solenoidal, one may use the smaller
		of $\int_s^t\mathcal B_1$ and $\int_s^t\mathcal B_2$ in the
		exponent in place of $\int_s^t(\mathcal B_1+\mathcal B_2)$
		in \eqref{eq:two-stability}.
	\end{corollary}
	\begin{proof}
		We claim $e_\circ\le C_m e_{i|j}$ pointwise, where $e_{i|j}$
		is the integrand of $\mathcal R(U_i\mid U_j)$. The kinetic
		weight in $e_\circ$ is at most $\rho_i$. On the overlap
		the potential in $e_\circ$ is comparable to the directed one
		by \eqref{eq:Phi-p-bounds}, since
		\[
		(x^m-y^m)(x-y)\asymp_m(x+y)^{m-1}(x-y)^2,\qquad x,y>0.
		\]
		This follows by dividing by the larger scale and extending the
		resulting quotient continuously at equality. On either excess
		the potential in $e_\circ$ is the positive enthalpy to power
		$m+1$, with the directed potential at least
		$\min(1,\kappa)/(1+\kappa)$ times that value.
		The magnetic terms differ by a factor of two. Hence
		\[
		\mathcal I\lesssim_m\mathcal R(U_i\mid U_j)
		\le\mathcal R_{\rm sym}\lesssim_A\mathcal I ,
		\]
		where only the last inequality uses the column argument.
		Apply \eqref{eq:directed-I} in the chosen direction and
		\eqref{eq:two-compare} at the endpoints. If both divergences vanish, minimize the two resulting bounds after
		integration with the reference fixed over the interval.
	\end{proof}
	
	\subsection{Linearized stability along smooth one-parameter families}
	Consider a smooth one-parameter family $u(\theta, t) = (r(\theta, t), v(\theta, t), b(\theta, t))$ ($\theta \in [0, 1]$) of solutions on $[0, T]$ with moving domains $\Omega(\theta,t)$. On each boundary chart $\mathcal{U}_\nu \subset \{y_3 > 0\}$, we use $y_3$ as the fixed independent variable when varying $\theta$ (the corresponding physical point moves), and the linearized Alinhac good unknowns are
	\begin{equation}\label{eq:lin-good}
		\delta\mathcal{R} := \frac{\partial_\theta\psi}{J_\psi}, \qquad
		\widehat{\delta v} := \partial_\theta v - (\partial_\theta\psi)\partial_3^\psi v, \qquad
		\widehat{\delta b} := \partial_\theta b - (\partial_\theta\psi)\partial_3^\psi b + \alpha_0 \frac{\delta\mathcal{R}}{y_3} b.
	\end{equation}
	Denote by $(R,V,G)$ the variations of $(r,v,B)$ at fixed physical
	position. On a boundary box these are
	$(\delta\mathcal R,\widehat{\delta v},z^{\alpha_0}\widehat{\delta b})$.
	In the interior $G=r^{\alpha_0}(\partial_\theta b+
	\alpha_0 r^{-1}b\,\partial_\theta r)$. Use the single physical integral
	\begin{equation}\label{eq:Diff-def}
		\Diff^{\mathrm{lin}}(\theta,t)=\tfrac12\int_{\Omega(\theta,t)}
		(\kappa^{-1}r^{m-1}R^2+\rho|V|^2+|G|^2)\dd x .
	\end{equation}
	The triangular comparison of Lemma~\ref{lem:coercivity} gives
	$\Diff^{\mathrm{lin}}\asymp_{\mathcal A}\|\partial_\theta u\|_{\mathbf H^0}^2$
	on a common quantitative atlas.
	
	\begin{proposition}[Linearized stability]\label{prop:lin-diff}
		For a smooth family of solutions of \eqref{eq:gp-sys} on common
		chart boxes with $\sup_{\theta,t}\mathcal A\le M_A$ and
		$\sup_\theta\int_0^T\mathcal B\dd t\le M_B$ one has
		\begin{equation}\label{eq:lin-gronwall}
			\frac{\mathrm d}{\mathrm dt}\Diff^{\mathrm{lin}}
			\le C(\mathcal A)(1+\mathcal B)\Diff^{\mathrm{lin}} .
		\end{equation}
		In the common representations,
		\begin{equation}\label{eq:1param-H0}
			\|u(1,t)-u(0,t)\|_{\mathbf H^0}
			\le C(M_A,M_B,T)\int_0^1\|\partial_\theta u(\theta,0)\|_{\mathbf H^0}\dd\theta .
		\end{equation}
		An endpoint bound follows for families with initial length bounded
		by a constant times their initial endpoint distance.
	\end{proposition}
	\begin{proof}
		Writing $M=\Lgp$, differentiation at fixed position gives
		\[
		\begin{aligned}
			\Dt R+\kappa r\dv V+V\cdot\nabla r&=-\kappa R\dv v,\\
			\Dt V+\nabla R&=-(V\cdot\nabla)v-m(R/r)M\\
			&\quad+\rho^{-1}[(\curl G)\times B+(\curl B)\times G],\\
			\Dt G+B\dv V-(B\cdot\nabla)V
			&=-(V\cdot\nabla)B-G\dv v+(G\cdot\nabla)v.
		\end{aligned}
		\]
		Set $W=\dv v$ and let $e_L$ be the integrand of
		\eqref{eq:Diff-def}, including the factor $1/2$. Pair against
		$(\kappa^{-1}r^{m-1}R,\rho V,G)$. The product rule yields the
		local identity
		\begin{align}
			\partial_t e_L+\dv\big(v e_L+\rho R V-(V\times B)\times G\big)
			&=-\tfrac12 r^{m-1}W R^2-\rho V\cdot((V\cdot\nabla)v)
			\notag\\
			&\quad-m r^{m-1}R V\cdot M
			+V\cdot((\curl B)\times G) \notag\\
			&\quad-(\dv B)V\cdot G
			+G\cdot((G\cdot\nabla)v)-\tfrac12 W|G|^2 .
			\label{eq:linear-local}
		\end{align}
		The derivative of the acoustic weight and the volume
		correction together give $\kappa W$ times the acoustic energy,
		and $\nabla\rho=m r^{m-1}\nabla r$ completes the acoustic flux.
		The induction equation for $G$ can be written
		\[
		\Dt G+WG-(G\cdot\nabla)v=\curl(V\times B)-V\dv B .
		\]
		The term with $\curl G$ in the momentum equation then completes
		the magnetic flux. The right side of \eqref{eq:linear-local} is
		bounded in absolute value by $C(\mathcal A)(1+\mathcal B)e_L$ since
		\[
		\rho^{-1/2}|\nabla B|+r^{-1/2}|M|\le C(\mathcal A)\mathcal B,
		\qquad |B|/\sqrt\rho\le\sqrt r\,\mathcal A .
		\]
		To integrate, first restrict to $r>\epsilon$. The transport across
		the level surface has relative normal speed bounded by
		$C\epsilon|W|$ by the continuity equation. Its contribution is
		$O(\epsilon^m)$ for smooth variations. The other two fluxes are
		$O(\epsilon^m)$ and $O(\epsilon^{2\alpha_0-1})$, respectively,
		since $G=O(r^{\alpha_0-1})$. This justifies the limit also for
		$m<1$ and proves \eqref{eq:lin-gronwall}. Integrate the resulting
		norm estimate along the parameter and use Minkowski's inequality.
	\end{proof}
	
	\subsection{The threshold for the weighted curl coefficient}
	\begin{proof}[Proof of Theorem~\ref{thm:structural}(a)]
		Consider the general physical-vacuum magnetic ansatz $B = \rho^{1/2} r^a b = r^{m/2 + a} b$ ($a \ge 0$). Taking the curl gives
		\begin{equation*}
			\curl B = \left(\frac{m}{2} + a\right) r^{m/2 + a - 1}(\nabla r \times b) + r^{m/2 + a}\curl b.
		\end{equation*}
		Dividing by $\rho^{1/2} = r^{m/2}$ yields \eqref{eq:curlB-sharp}:
		\begin{equation*}
			\rho^{-1/2}\curl B = \left(\frac{m}{2} + a\right) r^{a-1}(\nabla r \times b) + r^a\curl b.
		\end{equation*}
		For a perturbation $(\delta v,\delta B)$ of $(v,B)$, the curl term in the linearized energy pairs as
		\[
		\delta v\cdot((\curl B)\times\delta B)
		=(\rho^{1/2}\delta v)\cdot
		((\rho^{-1/2}\curl B)\times\delta B).
		\]
		Thus the pointwise operator norm for the two energy variables
		is exactly $|\rho^{-1/2}\curl B|$.
		
		Since $m > 0$ and $a \ge 0$, we have $\frac{m}{2} + a > 0$ strictly. Assume $(r, b)$ is smooth up to $\Gamma_t$, satisfies the physical-vacuum condition \eqref{eq:pv} ($\abs{\nabla r} \ge c_0 > 0$ on $\Gamma_t$), and has a point $x_* \in \Gamma_t$ where $\nabla r(x_*) \times b(x_*) \neq 0$. Approach $x_*$ along the inward normal. Then $|x-x_*|\lesssim r(x)$ and smoothness gives
		\begin{equation*}
			\abs{\rho^{-1/2}\curl B(x)} = \left(\frac{m}{2} + a\right)\abs{\nabla r(x_*) \times b(x_*)} r(x)^{a-1} + O(r(x)^a).
		\end{equation*}
		Hence $\norm{\rho^{-1/2}\curl B}_{L^\infty(\Omega_t)} < \infty$ holds if and only if $a - 1 \ge 0$, i.e., $a \ge 1$. At the sharp endpoint $a = 1$, we recover $B = \rho^{1/2} r b = r^{m/2 + 1} b = r^{\alpha_0} b$.
	\end{proof}
	
	\section{Non-closure of the Original Curl Pair}\label{sec:obstruction}
	
	\subsection{The constrained frozen equations}
	
	\begin{proof}[Proof of Theorem~\ref{thm:structural}(b)]
		Let $\omega := \curl v$ and $j_b := \curl b$. Applying $\curl$ to the momentum equation $\Dt v + \nabla r = \mathcal{L}(r, b)$ and using $\curl(\nabla r) = 0$ and $\curl((v\cdot\nabla)v) = (v\cdot\nabla)\omega + (\dv v)\omega - (\omega\cdot\nabla)v$, we obtain
		\begin{align}
			\Dt\omega + (\dv v)\omega - (\omega\cdot\nabla)v
			&= \curl\Big(r^2\big((b\cdot\nabla)b - \tfrac{1}{2}\nabla\abs{b}^2 - (\dv b) b\big) - \alpha_0 r\abs{b}^2\nabla r\Big) \nonumber\\
			&= r^2(b\cdot\nabla)j_b - r^2\big(\nabla\dv b\big)\times b + \mathcal{Q}_\omega, \label{eq:curl-v}
		\end{align}
		Here $\mathcal Q_\omega$ is a sum of products of at least two first
		spatial derivatives of $(r,b)$ with coefficients smooth in $r,b$.
		With the divergence constraint we must retain
		\[
		-r^2\nabla\dv b\times b
		=\alpha_0 r\,((\nabla^2r)b)\times b+
		\alpha_0\big(r(\nabla b)^T\nabla r-(b\cdot\nabla r)\nabla r\big)\times b ,
		\]
		where $(\nabla b)_{ij}=\partial_j b^i$. The first term carries two
		derivatives of $r$ and is given in Theorem~\ref{thm:structural}(b);
		the remaining term is a product of first derivatives and belongs to
		\emph{l.o.t.}. The induction equation similarly gives
		\begin{equation}\label{eq:curl-b}
			\Dt j_b+c(\dv v)j_b+[\curl,v\cdot\nabla]b
			=(b\cdot\nabla)\omega-c(\nabla\dv v)\times b+
			(\nabla b^i)\times(\partial_i v).
		\end{equation}
		Freeze at $(r_*,0,b_*)$ with $r_*>0$ and $b_*\ne0$. Choose a unit
		direction $n$ with $\mu=n\cdot b_*\ne0$ and $T=n\times b_*\ne0$.
		For initial Fourier amplitudes $(\tilde r,\tilde v,\tilde b)$,
		the linearized constraint is
		$n\cdot\tilde b=-\alpha_0\mu\tilde r/r_*$.
		At wave vector $\xi=|\xi|n$, take $(1,0,-\alpha_0\mu n/r_*)$.
		Both curls are zero, but the time derivative of the velocity curl
		has amplitude $-\alpha_0 r_*\mu|\xi|^2 T\ne0$. Alternatively,
		$(0,n,0)$ generates magnetic curl at rate $c|\xi|^2 T$ if $c\ne0$.
		These are periodic tests after choosing a lattice direction oblique
		to $b_*$. Any homogeneous estimate controlling the curl pair only
		by its initial norm would preserve its zero subspace, contradicting
		the first test even for $c=0$.
		
		The zero-curl obstruction also holds with compactly supported
		perturbations of the frozen state. For any ball about $x_0$ take
		$\varphi\in C_c^\infty$ supported there and equal to
		$-(n\cdot(x-x_0))^4/24$ near the center. Prescribe the variations
		\begin{equation}\label{eq:curl-compact}
			R=-\Delta\varphi,\qquad V=0,\qquad
			P=\frac{\alpha_0}{r_*}\nabla(b_*\cdot\nabla\varphi).
		\end{equation}
		Here $P$ varies the normalized field. Both curls vanish, and
		$r_*\dv P+\alpha_0 b_*\cdot\nabla R=0$ everywhere.
		At $x_0$ the Hessian of $R$ is $n\otimes n$, so the initial
		velocity-curl derivative is $\alpha_0 r_*\mu T\ne0$.
		The frozen system admits smooth evolutions of these tests by
		Fourier transformation, since its symbol is symmetrized by the
		constant positive matrix of Lemma~\ref{lem:coercivity} after
		the magnetic change of variable, and the linear constraint
		is preserved by the induction equation.
		
		For the corresponding wave calculation use phase
		$|\xi|(x\cdot n-\sigma t)$ and write
		$\tilde\omega=i n\times\tilde v$, $\tilde j_b=i n\times\tilde b$,
		$\tilde d=i n\cdot\tilde v$. For $\sigma\ne0$, continuity gives
		$i\tilde r=\kappa r_*\tilde d/\sigma$. The two curl equations read
		\begin{equation}\label{eq:ping-pong-sym}
			-\sigma\tilde\omega=r_*^2\mu\tilde j_b+
			\alpha_0 r_*\mu\,i\tilde r\,T,\qquad
			-\sigma\tilde j_b=\mu\tilde\omega-c\tilde d\,T.
		\end{equation}
		Writing $a_A^2=r_*^2\mu^2$ and using $c+\kappa\alpha_0=1$ gives,
		for $\sigma^2\ne a_A^2$,
		\[
		\tilde\omega=-\frac{r_*^2\mu}{\sigma^2-a_A^2}\tilde d\,T,\qquad
		\tilde j_b=\frac{c\sigma^2+\alpha_0\kappa a_A^2}
		{\sigma(\sigma^2-a_A^2)}\tilde d\,T .
		\]
		Put $\tilde H=\tilde b+\alpha_0 b_*\tilde r/r_*$.
		Then $\sigma\tilde H=b_*(n\cdot\tilde v)-\mu\tilde v$ and
		$\sigma\tilde v=n\tilde r-r_*^2(\mu\tilde H-n(b_*\cdot\tilde H))$.
		Eliminate $\tilde H,\tilde r$ and project onto $n$ and the unit
		direction of $b_*-\mu n$. With $\eta=|T|$, the resulting symmetric
		matrix for $\sigma^2$ is
		\[
		\begin{pmatrix}
			\kappa r_*+r_*^2\eta^2&-r_*^2\mu\eta\\
			-r_*^2\mu\eta&a_A^2
		\end{pmatrix}.
		\]
		Its larger eigenvalue is strictly above $a_A^2$ with nonzero
		longitudinal velocity. For this positive fast speed the ratios for $\tilde\omega$ and $\tilde j_b$
		are independent of frequency. As $r_*\downarrow0$ with $b_*,n$
		fixed, $\sigma^2=\kappa r_*+O(r_*^2)$, so the coefficient of
		$\tilde d T$ in $\tilde j_b$ is $c/\sqrt{\kappa r_*}+O(\sqrt{r_*})$.
		At $\kappa=1/2$ the direct divergence term disappears. The
		coefficient of $\tilde d\,T$ in $\tilde j_b$ then equals
		$\mu^2\kappa^{-3/2}\sqrt{r_*}+O(r_*^{3/2})$ since
		$\alpha_0\kappa=1$. The first initial-value test remains nonzero for every $r_*>0$.
	\end{proof}
	
	\begin{figure}[ht]
		\centering
		\begin{tikzpicture}[>=stealth,scale=0.90,every node/.style={font=\small}]
			\node[draw=OIblue,very thick,rounded corners,fill=OIblue!10,align=center] (om) at (0,0) {$\omega=\curl v$};
			\node[draw=OIvermilion,dashed,very thick,rounded corners,fill=OIvermilion!10,align=center] (jb) at (5.2,0) {$j_b=\curl b$};
			\draw[->,OIblue,very thick] (jb.west)..controls (3.8,0.90)..(om.east);
			\node[align=center] at (2.6,0.98){$r_*^2(b\cdot\nabla)$};
			\draw[->,OIblue,very thick] (om.east)..controls (1.4,-0.90)..(jb.west);
			\node[align=center] at (2.6,-0.98){$(b\cdot\nabla)$};
			\draw[->,OIorange,dashdot,thick] (0.30,-2.05)--(0.30,-0.40);
			\draw[OIorange,fill=OIorange] (0.30,-1.40) circle (2.5pt);
			\node[align=center] at (0.30,-2.30){$\alpha_0 r((\nabla^2 r)b)\times b$};
			\draw[->,OIbluishgreen,dashed,thick] (4.90,-2.05)--(4.90,-0.40);
			\draw[OIbluishgreen,fill=white,thick] (4.90,-1.40) circle (2.5pt);
			\node[align=center] at (4.90,-2.30){$-(\tfrac12-\kappa)(\nabla\dv v)\times b$};
			\node[align=center] at (2.6,-2.95){Frozen state $(r_*,0,b_*)$: $(\omega,j_b)=(0,0)$ is not invariant};
		\end{tikzpicture}
		\caption{Curl-pair coupling at a constrained frozen state. Solid arrows are the ping-pong transport terms; the dashdot arrow with a filled marker is the magnetic source $\alpha_0 r((\nabla^2 r)b)\times b$, and the dashed arrow with an open marker is the compressible source $-(\tfrac12-\kappa)(\nabla\dv v)\times b$. Direct labels identify every coefficient.}
		\label{fig:curl-loop}
	\end{figure}
	
	\subsection{Curl generation for physical-vacuum data}
	The preceding calculation isolates the second-order coupling.
	There is also a nonlinear obstruction involving lower derivatives.
	We exhibit it on an admissible domain and then localize it.
	
	\begin{proposition}[Generation of velocity curl]\label{prop:torus-curl}
		For every $\gamma>1$ there are smooth initial profiles satisfying
		Theorem~\ref{thm:lwp} on a bounded solid torus with
		$\omega_0=j_{b,0}=0$ throughout the fluid, but
		$\partial_t\omega|_{t=0}\ne0$ on an open interior set.
		In a ball one can arrange the same initial vanishing on an
		interior neighborhood and nonzero production at its center.
	\end{proposition}
	\begin{proof}
		Write $(s,\theta,Z)$ for cylindrical coordinates and use the
		positively oriented orthonormal frame $(e_s,e_\theta,e_Z)$. Fix $s_0>d>0$
		and $\ell\ne0$. Set
		\begin{equation}\label{eq:torus-data}
			r_0=d^2-(s-s_0)^2-Z^2,\qquad
			\Omega_0=\{r_0>0\},\qquad v_0=0,\qquad b_0=\ell e_\theta/s .
		\end{equation}
		The closure stays away from the axis. The boundary is smooth
		with $|\nabla r_0|=2d$ there, and the profiles are smooth up to
		the face. In Cartesian coordinates
		$b_0=\ell(-x_2,x_1,0)/(x_1^2+x_2^2)$, so $\dv b_0=\curl b_0=0$.
		Since $b_0\cdot\nabla r_0=0$, the field
		$B_0=r_0^{\alpha_0}b_0$ is solenoidal and vanishes on the face.
		All chart norms at finite order are finite. The circulation of
		$b_0$ around the core circle is $2\pi\ell$.
		
		At the initial time the term
		$(b_0\cdot\nabla)b_0-\nabla|b_0|^2/2$ vanishes. The momentum
		equation therefore gives
		\begin{align}
			\partial_t v|_0&=-(1+\alpha_0 r_0|b_0|^2)\nabla r_0,\notag\\
			\partial_t\omega|_0
			&=-\alpha_0 r_0\nabla|b_0|^2\times\nabla r_0
			=\frac{4\alpha_0\ell^2 r_0 Z}{s^3}\,e_\theta .
			\label{eq:torus-production}
		\end{align}
		The derivative is nonzero wherever $Z\ne0$ in the fluid. The
		calculation uses the interior equation at time zero, justified
		by Theorem~\ref{thm:lwp} at a sufficiently high integer order.
		In particular on any fixed closed ball $K$ inside this region,
		$\|\omega(t)\|_{L^2(K)}\ge c_K t$ for small positive $t$, by
		continuity of the interior time derivative. This rules out a
		homogeneous bound for the two curls alone on the full class of
		bounded domains, also at $\kappa=1/2$.
		
		For the local assertion center a small ball at a point with
		$s=s_0$ and $Z=d/2$. Choose it so that $r_0>0$ on its closure
		and along the short radial segments from $s_0$ used below.
		On this ball the vector potential
		\[
		\mathcal P=-\ell e_Z\int_{s_0}^s
		r_0(\sigma,Z)^{\alpha_0}\frac{\dd\sigma}{\sigma}
		\]
		satisfies $\curl\mathcal P=B_0$. Choose a smooth cutoff
		$\zeta$ compactly supported in the ball and identically one
		on a smaller concentric ball. Replace $B_0$ by
		$\curl(\zeta\mathcal P)$. Replace $r_0$ by a smooth positive
		interior profile equal to the old one near $\supp\zeta$ and to
		the squared radius minus the squared distance to the center
		near the boundary, using a convex combination. The new normalized
		field is smooth and vanishes near the face. The physical field is
		exactly divergence-free, and the original profiles are unchanged
		near the center. Formula~\eqref{eq:torus-production} holds there.
	\end{proof}
	
	On a simply connected smooth bounded domain, a smooth curl-free $b$
	is a gradient $\nabla f$. Testing $\dv(r^{\alpha_0}b)=0$ against
	$f$ gives $\int r^{\alpha_0}|b|^2\dd x=0$ by the vanishing
	boundary flux. Thus the global irrotational field in
	\eqref{eq:torus-data} uses the topology of the solid torus.
	In the ball construction the cutoff may generate curl in the
	transition region. Comparing with zero magnetic field and the
	same initial $r,v$ shows that even all spatial derivatives of
	the two initial curls near an interior point do not determine
	their time derivatives there.
	
	\section{Local construction on fixed boxes}\label{sec:existence}
	
	We construct localized flows for smooth data on a time interval
	uniform in the viscosity parameter $0\le\delta\le1$, retaining the
	integrated dissipation for the difference estimate.
	
	\emph{Roadmap and dependency chart.} The construction proceeds
	in five steps.
	\begin{enumerate}
		\item Subsection 7.1 sets up nested coordinate boxes with positive
		margins at the artificial sides. The initial cutoff equals one on
		the working box and is supported in the original chart. The evolution
		cutoff is supported in the working box and equals one on the intermediate
		box (Lemma~\ref{lem:box-map}).
		\item Subsection 7.2 constructs the positive-viscosity flow and
		proves persistence of smoothness for fixed viscosity.
		\item Subsection 7.3 separates the inviscid and viscous energy
		bounds (Lemma~\ref{lem:box-energy}) and obtains a common interval
		(Proposition~\ref{prop:box-flow}). Subsection 7.4 uses the local
		linearized identity \eqref{eq:linear-local} to prove stability
		in the data and the viscosity (Lemma~\ref{lem:box-stability}).
		\item Subsection 8.1 upgrades convergence on one fixed box
		(Proposition~\ref{prop:box-continuity}); Subsection 8.2 removes the
		viscosity and the data truncation independently
		(Proposition~\ref{prop:diagonal}).
		\item Subsection 8.3 uses the shrinking-ball estimate
		\eqref{eq:local-ball-F} to identify the limits on physical overlaps.
		Transport of $q=\dv B$ recovers the constraint before we derive
		the formula for the normalized defect. Subsections 8.4 and 8.5
		transfer continuity to common representations and pass to
		the energy inequality, proving Theorems~\ref{thm:lwp}
		and~\ref{thm:continuation}.
	\end{enumerate}
	In particular, Proposition~\ref{prop:box-continuity} uses both
	the high-order bounds of Proposition~\ref{prop:box-flow} and
	the low-order difference estimate of Lemma~\ref{lem:box-stability}.
	Lemma~\ref{lem:box-stability} also supplies the integrated difference estimate
	used in Proposition~\ref{prop:diagonal}.
	
	\subsection{The localized problem}
	Use nested coordinate boxes, with positive margins at all artificial
	sides. At the vacuum face all boxes include $z=0$. Multiply the
	initial profiles by a fixed smooth cutoff equal to one on the working
	box and supported inside the original chart, then extend by zero at
	the artificial sides. On the entire half-space set
	\[
	U=(\psi,v,b),\qquad
	(\nu_\psi,\nu_v,\nu_b)=(m-1,m,m+2),\qquad
	X^s=\prod_i\Hs^s_{\nu_i},\qquad
	P=\operatorname{diag}_i L^{\mathrm{aniso}}_{\nu_i}.
	\]
	Here $X^s$ is the box norm of order $s$; vector entries are repeated componentwise. Use a nonnegative smooth
	cutoff $\phi$, the square of a cutoff supported in the working box,
	equal to one on an intermediate box containing the final core.
	For $0\le\delta\le1$ consider
	\begin{align}
		\partial_t U&=\phi F(U)+\delta P U,\label{eq:box-evolution}\\
		F(U)&=(v^3,-n+M,I)-v^a\bpd_a U+\kappa z W U_z .\label{eq:box-F}
	\end{align}
	Here $M=\Lgp$, $I=(b^i L_i)v-cWb$, $W=L_i v^i$, and all
	spatial derivatives in these three expressions use $L_i=\partial_i^\psi$.
	Extend the reciprocal of $J$ smoothly outside a compact positive
	interval containing the working range in its interior. On an interior box use
	$U=(r,v,b)$ on $\R^3$, $X^s=H^s$, $P=\Delta$ and
	\[
	F(U)=(-\kappa rW,-\nabla r+M,I)-v\cdot\nabla U
	\]
	with Cartesian derivatives. There $r$ stays strictly positive on the
	working box. The subsequent construction retains these margins. Where
	$\delta=0$ and $\phi=1$ the solution represents a physical one by
	\eqref{eq:Dt-psi} and \eqref{eq:Dt-pullback}.
	
	\begin{lemma}[One derivative for the localized vector field]\label{lem:box-map}
		For integers $s\ge N>m+4$, $\phi F$ is locally Lipschitz from
		$X^s$ to $X^{s-1}$. If $\|U\|_{X^N}\le K$, then
		\begin{equation}\label{eq:box-map}
			\|\phi F(U)\|_{X^{s-1}}\le C_{s,K}(1+\|U\|_{X^s}).
		\end{equation}
		The same holds with any cutoff supported in the working box.
	\end{lemma}
	\begin{proof}
		All product estimates are localized by a larger cutoff. On bounded
		strips, for $p,q$ nonnegative integers and $\sigma>-1$,
		\[
		\|z^q f\|_{\Hs^p_\sigma}\lesssim\|f\|_{\Hs^p_{\sigma+2q}} .
		\]
		When $\ell$ normal derivatives hit $z^q$ the required index
		for $f$ is $\sigma+2q-\ell$ at order $p-\ell$, available by $\ell$
		applications of \eqref{eq:hardy-shift}. Write $t_i=\nu_i-m+1$.
		By \eqref{eq:row-bound} at order $s$, products of rows have high
		index $m+\sum t$ at order $s-1$ and are tame by
		\eqref{eq:wGN-HN}. Thus $W U_{i,z}$ has index $m+1+t_i$,
		$ b\,Lb$ has $m+4$, $bbn$ and $b\,Lv$ have $m+2$, and $n$
		has $m$. Multiplying by the powers of $z$ in
		\eqref{eq:box-F} and \eqref{eq:Lgp-def} gives the required indices.
		For $v^3$ use one Hardy shift. For $v^a\bpd_a U_i$ use the pairs
		of low supremum exponent and high Sobolev index
		\[
		(0,m-1),\qquad (t_i/2,m-1+t_i).
		\]
		The first high bound follows by Hardy's inequality, the second by tangential
		differentiation. Both low bounds follow from the embeddings.
		In a split of $d>0$ derivatives, \eqref{eq:wGN-HN} with $M=d$
		gives total doubled weight $m-1+t_i+k$ for $k$ normal derivatives.
		The zero-order product uses $\|v\|_\infty$. The same estimates with
		one factor replaced by a difference, using the integral mean value
		formula for smooth functions of the slopes, give local Lipschitz
		continuity. In the interior the ordinary product rule gives both bounds.
	\end{proof}
	
	\subsection{Positive viscosity and persistence}
	For fixed $\delta>0$ put $S_\delta(t)=\exp(t\delta P)$. By
	Lemma~\ref{lem:spectral-equiv} and the scalar spectral multiplier
	bound for $(1+\lambda)^{1/2}e^{-\delta t\lambda}$,
	\[
	\|S_\delta(t)\|_{X^s\to X^s}\le C_s,\qquad
	\|S_\delta(t)\|_{X^{s-1}\to X^s}\le C_s(1+(\delta t)^{-1/2}).
	\]
	Use equivalent graph norms in which the first constant is one.
	On a closed ball in $C([0,\tau];X^s)$ about $S_\delta(t)U_0$, where $\tau>0$ is the local existence time, the map
	\[
	U\longmapsto S_\delta(t)U_0+
	\int_0^t S_\delta(t-a)\phi F(U(a))\dd a
	\]
	maps the ball into itself and is contractive once
	$C(\tau+\sqrt{\tau/\delta})$ is sufficiently small, by
	Lemma~\ref{lem:box-map}. Strong continuity ensures the initial
	margins on a short interval. The extended coefficients allow restart
	at bounded $X^N$ norm for fixed $\delta$. If the data belong to all
	$X^s$, the solution retains every such norm throughout this interval.
	On any interval with bounded $X^N$ norm use \eqref{eq:box-map}
	and choose a subdivision with $C_{s,K}(\tau+\sqrt{\tau/\delta})<1/2$.
	The high norm on each piece is bounded by twice the initial high norm
	there plus a constant. Uniqueness at order $N$ identifies the solutions.
	
	For these data the differential equation holds in every $X^s$.
	The solution is continuous in $X^{s+2}$ and the
	nonlinearity in $X^{s+1}$, by applying the preceding argument
	at higher integer orders if needed. Restart the integral formula
	at $t$ and divide the increment by its time length. The semigroup
	quotient tends to $\delta PU(t)$ in $X^s$, and the averaged
	source tends to $\phi F(U(t))$. Both limits are continuous.
	The same argument from the left uses boundedness of the quotient
	from $X^{s+2}$ to $X^s$, by $1-e^{-x}\le x$ for $x\ge0$.
	Iteration and the product estimates give smoothness on compact
	boxes up to the face. The graph domain at the face is the one
	in Lemma~\ref{lem:spectral-equiv}.
	
	\subsection{A uniform estimate for smooth data}
	For a derivative $D$ of order $d$ with $k$ normal derivatives set
	$u=DU$, $\lambda_i=\nu_i+k$, $w_i=z^{\lambda_i}$ and
	$\mathbf Q=\operatorname{diag}(w_i)$. For $d\ge2$ let $S^g$ be the matrix
	in the raw variables $u$ defined by
	\[
	u^T S^g u=Jz^{m-1+k}
	\left(\kappa^{-1}R^2+z|V|^2+z^3|H|^2\right),
	\qquad R=u_\psi/J ,
	\]
	\[
	(V,H)=\left(u_v+R v_z,
	u_b+R(b_z+\alpha_0 b/z)\right).
	\]
	Take $0\le\chi\le1$ equal to one near $\supp\phi$ with support in
	the working box. Use $S_D=\chi S^g+(1-\chi)\mathbf Q$ and for $d\le1$
	use $S_D=\mathbf Q$. In the interior take $\mathbf Q=1$ (the identity), and blend
	the positive-order form of \eqref{eq:EN-int} with $\mathbf Q$, using $\mathbf Q$
	at order zero. Define the box energy $E_s(U)$ and the dissipation $D_s(U)$ by
	\[
	E_s(U)=\tfrac12\sum_{d\le s}\int (DU)^T S_D DU,\qquad
	D_s(U)=\sum_{d\le s,i}\int w_i
	\big(|\bpd DU_i|^2+z|\partial_z DU_i|^2\big),
	\]
	using ordinary gradients without weights in the interior. The sums
	include every multi-index. We use $D_s(h)$ also for differences,
	with the same fixed weights. Write $\mathfrak d(h)$ for the
	gradient sum at $s=0$ to distinguish it from the distance in
	\eqref{eq:two-D0}. In particular
	\begin{equation}\label{eq:diss-graph-H}
		\|h\|_{X^{s+1}}^2\asymp_s \|h\|_{X^0}^2+D_s(h)
		\qquad(s\ge0\ \text{integer}).
	\end{equation}
	Each nonzero derivative is obtained by removing one last
	derivative and then applying the corresponding gradient. A last
	normal derivative contributes exactly one extra power of $z$ to
	the squared norm. Multiplicities are bounded by three.
	By the triangular comparison,
	$E_s\asymp\|U\|_{X^s}^2$ with constants depending only on the
	geometric margins and the low bounds in $\mathcal A$.
	
	\begin{lemma}[Separated energy bounds]\label{lem:box-energy}
		On admissible boxes with $\|U\|_{X^N}\le K$, for every $s\ge N$,
		\begin{align}
			|E_s'(U)[\phi F(U)]|&\le C_{s,K}(1+E_s),\label{eq:box-inviscid}\\
			E_s'(U)[PU]&\le -c_K D_s+
			C_{s,K}(1+D_N^{1/2})E_s .\label{eq:box-viscous}
		\end{align}
		Here $s$ is an integer and the calculation is for smooth profiles
		in all graph domains.
		The prime is the directional derivative of the energy functional.
	\end{lemma}
	\begin{proof}
		For \eqref{eq:box-inviscid} first use the uncut direction $F$ on
		the working box with multiplier $\phi$. This is exactly the
		instantaneous calculation of Proposition~\ref{prop:smooth-propagation}
		with cutoff square $\phi$. The integrations by parts produce terms
		with $\nabla\phi$ and bounded normalized speeds
		$|v|+C(\mathcal A)(1+|W|+\sqrt z+z|b|)$ on the strip.
		All larger-box norms are bounded by the full $X^s$ norm. For the
		actual direction $\phi F$ the extra differentiated terms are
		$[D,\phi]F$. Each uses at most $s-1$ derivatives with normal count
		$k'\le k$, and on the bounded strip $z\le R$, for a fixed $R>0$, is bounded in its $w_i$
		norm by $C R^{(k-k')/2}\|F\|_{X^{s-1}}$, controlled by
		\eqref{eq:box-map}. Differentiating the matrix adds the terms in
		which a first derivative hits $\phi$ instead of $F$. In normalized
		variables $\mathbf Q^{1/2}u$ the coefficients depend smoothly on
		\[
		J,\quad \sqrt z\,v_z,\quad z^{3/2}b_z+\alpha_0\sqrt z\, b .
		\]
		Writing $F=(F_\psi,F_v,F_b)$ for the components of $F$, these extra terms use only $|F_\psi|+\sqrt z|F_v|+
		z^{3/2}|F_b|$, controlled in $L^\infty$ by \eqref{eq:box-map} at $N$
		and Lemma~\ref{lem:embeddings}(i) (since $N-1>m+1$ and $N-1>3/2$).
		At the two raw boundary orders use $\mathbf Q$ directly, without the
		Jacobian factor of \eqref{eq:EN-low}.
		Since $s-1\ge1$, \eqref{eq:box-map} controls the two raw
		pairings by the Cauchy--Schwarz inequality. For the interior use
		\eqref{eq:EN-int} at positive orders and the raw pairing at zero.
		
		\emph{Coefficient bounds at order $N$.}
		Put $S=S_D$ and $T=\mathbf Q^{-1/2}S\mathbf Q^{-1/2}$. On the support of the
		blend the nonconstant entries of $T$ are smooth functions of
		$\chi,J$ and
		\[
		p_v=\sqrt z\,v_z,\qquad
		p_b=z^{3/2}b_z+\alpha_0\sqrt z\,b .
		\]
		We first claim
		\begin{equation}\label{eq:weight-comm}
			|\bpd S_{ij}|+\sqrt z\,|w_j\partial_z(S_{ij}/w_j)|
			\le C_K\sqrt{w_iw_j}.
		\end{equation}
		The normalized expression for the second term, before absolute
		values, is
		$\sqrt z\,\partial_z T_{ij}+(\lambda_i-\lambda_j)T_{ij}/(2\sqrt z)$.
		The horizontal derivatives of $J,p_v,p_b$ are bounded by
		Lemma~\ref{lem:embeddings}. For the normal derivatives use
		\[
		\sqrt z\,\partial_z p_v=\tfrac12 v_z+zv_{zz},\qquad
		\sqrt z\,\partial_z p_b=z^2 b_{zz}+(\tfrac32+\alpha_0)z b_z+
		\tfrac{\alpha_0}{2}b .
		\]
		These expressions and $\sqrt z\,J_z$ are bounded by $C_K$.
		By the triangular formula each off-diagonal entry joining
		unequal weights contains $p_v$ or $p_b$. Division by $\sqrt z$ is
		bounded since $v_z,z b_z,b$ are bounded at order $N$.
		Outside the working box $T$ is the identity.
		
		For a direction $Z$ the normalized matrix variation satisfies
		\begin{equation}\label{eq:visc-constant}
			\|\mathbf Q^{-1/2}S_D'[Z]\mathbf Q^{-1/2}\|_\infty
			\le C_K\|Z\|_{X^{N-1}} .
		\end{equation}
		The required entries are bounded by the suprema of
		$(Z_\psi)_z$, $\sqrt z\,(Z_v)_z$, $z^{3/2}(Z_b)_z$ and
		$\sqrt z\,Z_b$. Each has threshold $m+3$ in
		\eqref{eq:embed-deriv}, strictly below $N-1$. In the interior
		the matrix depends on the undifferentiated variables $r,b$ and
		the fixed cutoff, so the two bounds use ordinary Sobolev embedding.
		In particular
		\[
		\|PU\|_{X^{N-1}}\lesssim \|U\|_{X^{N+1}}
		\lesssim \|U\|_{X^0}+D_N^{1/2}.
		\]
		The first bound follows from the spectral multiplier
		$\lambda(1+\lambda)^{(N-1)/2}\le(1+\lambda)^{(N+1)/2}$
		for $-P$. The second is \eqref{eq:diss-graph-H}.
		
		\emph{Diffusion in the differentiated variables.}
		By \eqref{eq:Laniso-intertwine}, $D(PU)_j=L^{\mathrm{aniso}}_{\lambda_j}u_j$.
		Integration by parts, summing over $i,j$, gives
		\begin{align*}
			\int S_{ij}u_i D(PU)_j
			&=-\int S_{ij}\big(\bpd u_i\cdot\bpd u_j+z\,u_{i,z}u_{j,z}\big)\\
			&\quad-\int u_i\big(\bpd S_{ij}\cdot\bpd u_j
			+z w_j\partial_z(S_{ij}/w_j)u_{j,z}\big).
		\end{align*}
		On compactly supported smooth profiles the face term vanishes since
		$zS_{ij}=O(z^{1+(\lambda_i+\lambda_j)/2})$ and
		$\lambda_i,\lambda_j>-1$. For general smooth profiles in all
		graph domains split $S=\mathbf Q+(S-\mathbf Q)$. The second summand is compactly
		supported, and the first gives the closed form on each
		component by \eqref{eq:Laniso-intertwine}.
		Coercivity gives the negative term. By \eqref{eq:weight-comm}
		the commutator integral after summation is at most
		$C_{s,K} E_s^{1/2}D_s^{1/2}$. Use Young's inequality and add the
		matrix variation \eqref{eq:visc-constant} with $Z=PU$.
		This proves \eqref{eq:box-viscous}. For the Cartesian Laplacian
		the first line contains the full gradient and the commutator
		uses just the first derivatives of $S$.
	\end{proof}
	
	\begin{proposition}[A common interval for all viscosities]\label{prop:box-flow}
		Let the datum belong to every $X^s$, with $\|U_0\|_{X^N}\le M_0'$
		and fixed initial margins. For every $0\le\delta\le1$ the localized
		problem admits a smooth solution $U^\delta$ on $[0,T]$. The time
		depends only on $M_0'$, the margins, the fixed cutoffs, $m,N$.
		Uniformly in $\delta$, for every integer $s\ge N$,
		\begin{equation}\label{eq:box-tame}
			\sup_{[0,T]}\|U^\delta(t)\|_{X^s}^2+
			\delta\int_0^T D_s(U^\delta)\dd t
			\le C_s(1+\|U_0\|_{X^s}^2).
		\end{equation}
	\end{proposition}
	\begin{proof}
		First take $0<\delta\le1$. Allow a fixed small change from the
		initial range of the normalized matrix coefficients and the
		geometric margins. The equivalence constants on this enlarged
		range depend only on the initial bounds. Choose $K$ sufficiently
		large that $E_N(t)\le 2E_N(0)+1$ there implies
		$\|U(t)\|_{X^N}<K/2$. Bootstrap the enlarged range and
		$\|U(t)\|_{X^N}\le K$. Lemma~\ref{lem:box-energy} yields
		\begin{equation}\label{eq:visc-master}
			\frac{\mathrm d}{\mathrm dt} E_s+c_K\delta D_s
			\le C_{s,K}(1+E_s)+C_{s,K}\delta D_N^{1/2}E_s .
		\end{equation}
		At $s=N$ bound the last term by
		$\tfrac12 c_K\delta D_N+C_K\delta E_N^2$. Since $E_N\le C_K$
		on the bootstrap interval, integration gives
		\begin{equation}\label{eq:visc-low}
			E_N(t)+\tfrac12 c_K\delta\int_0^t D_N\dd a
			\le E_N(0)+C_K t .
		\end{equation}
		In particular $\delta\int_0^t D_N^{1/2}\dd a\le C_K\sqrt{\delta t}$
		for $t\le1$. By \eqref{eq:box-map} and the preceding bound on
		$\delta\int_0^t D_N^{1/2}\dd a$,
		\begin{equation}\label{eq:visc-time}
			\|U(t)-U_0\|_{X^{N-1}}
			\le\int_0^t\|\partial_t U\|_{X^{N-1}}\dd a
			\le C_K(t+\sqrt{\delta t}).
		\end{equation}
		As $N-1>m+3$, this controls the changes of the slopes, the
		normalized coefficients and the interior lower bound. Both
		bootstrap conditions improve on one common time interval.
		The fixed-$\delta$ restart from the preceding subsection gives
		existence throughout it. For $s>N$ the coefficient of $E_s$ in
		\eqref{eq:visc-master} has uniformly bounded time integral by
		\eqref{eq:visc-low}. Gr\"onwall's inequality and a second integration give
		\eqref{eq:box-tame} without further reduction of $T$.
		
		To construct the solution at $\delta=0$, fix the smooth datum.
		By \eqref{eq:box-tame} at order $s+2$ and \eqref{eq:box-map},
		$\partial_t U^\delta$ is bounded in $X^s$ for every $s$.
		On a fixed compact box containing $\supp\phi$, the embeddings at
		arbitrarily high orders give uniform bounds and equicontinuity
		for all spatial derivatives up to the face. A diagonal subsequence
		therefore converges there with these derivatives uniformly in time.
		The terms $\phi F(U^\delta)$ are then Cauchy in every $C_tX^s$
		by their fixed support and $\nu_i>-1$. Also
		$\delta PU^\delta\to0$ in $C_tX^s$ by the bound at $s+2$.
		The integral equation with common initial datum gives a Cauchy
		sequence on the entire half-space, or on $\R^3$ in the interior.
		The strong limit solves the inviscid equation and inherits the
		bounds and margins.
	\end{proof}
	
	\subsection{A low norm estimate on one fixed box}
	\begin{lemma}[Forced variation on a fixed box]\label{lem:forced-box}
		Let $U$ be a smooth solution of \eqref{eq:box-evolution} on
		$[0,T]$ with $0\le\delta\le1$, the margins of
		Proposition~\ref{prop:box-flow} and $\sup_t\|U\|_{X^N}\le K$.
		Suppose $h$ is continuous in every $X^s$ for integer $s\ge0$,
		absolutely continuous in $X^0$, and satisfies in $X^0$ a.e.
		\[
		h_t=\phi F'(U)h+\delta Ph+f,\qquad f\in L^1(0,T;X^0).
		\]
		No constraint is imposed on $h$. With $S$ the blended matrix
		at normal count zero using the good form even at order zero,
		put $e_U(h)=\tfrac12\int h^T S h$. Then
		\begin{equation}\label{eq:forced-box-master}
			\frac{\mathrm d}{\mathrm dt}e_U(h)+c_K\delta\mathfrak d(h)
			\le C_K(1+\delta D_N(U)^{1/2})e_U(h)
			+C_K e_U(h)^{1/2}\|f\|_{X^0}.
		\end{equation}
		In particular \eqref{eq:box-lin} and, for $\delta>0$,
		\eqref{eq:lin-diss-H} hold with constants depending only
		on $K,T,m,N$, the cutoffs and the fixed geometric bounds.
	\end{lemma}
	\begin{proof}
		For the indicated equation form
		the energy using $S^g$ on the support of $\phi$ and the
		positive-order interior matrix in the Cartesian case, with the
		blend of Section~\ref{sec:existence} in either case.
		The triangular comparison gives $e_U(h)\asymp_K\|h\|_{X^0}^2$.
		The normalized matrix is differentiable in time in $L^\infty$
		by \eqref{eq:visc-constant} and smoothness of the background.
		Consequently the absolutely continuous Hilbert space product
		rule applies. We will prove
		\begin{equation}\label{eq:box-lin}
			e_U(h)\asymp_K\|h\|_{X^0}^2,\qquad
			\sup_{0\le a\le t}\|h(a)\|_{X^0}
			\le C_K\left(\|h(0)\|_{X^0}+\int_0^t\|f(a)\|_{X^0}\dd a\right).
		\end{equation}
		\emph{Inviscid variation.}
		To see the precise cutoff terms, first take the uncut directions
		$(F(U),F'(U)h)$ on the working box. At fixed physical position
		the chain rule gives the three equations in the proof of
		Proposition~\ref{prop:lin-diff} with \eqref{eq:lin-good} evaluated
		on $h$. This uses only the first variation of the vector field. With
		$\Phi(t,x)=\phi(x',r(t,x))$, integration of \eqref{eq:linear-local}
		against $\Phi$ adds
		\[
		\int\big(e_L\Dt\Phi+
		(\rho R V-(V\times B)\times G)\cdot\nabla\Phi\big)\dd x .
		\]
		Here $\Dt\Phi=v^a\bpd_a\phi-\kappa zW\phi_z$ and
		$\nabla\Phi=L\phi$. The two nontransport fluxes are bounded by
		$C(\sqrt z+z|b|)e_L$. Thus all three terms are bounded by
		$C_K e_U(h)$. In chart variables this calculation differentiates
		the good quadratic form with multiplier $\phi$.
		
		For the actual directions $(\phi F,\phi F'h)$ compare
		the derivative of the quadratic form with the calculation
		weighted by $\phi$. The variation term is unchanged since
		$S\phi=\phi S^g$. At a fixed $y$, the matrix depends on the
		profile only through $U,U_z$. Hence
		\[
		S'[\phi F]-\phi S'[F]
		=\chi\,(\partial_{U_z}S^g)[\phi_z F]
		\]
		on the working box. Its contribution to the derivative is half
		the integral of this matrix paired with $h,h$. After normalization
		by $\mathbf Q^{-1/2}$ on both sides the matrix norm is bounded by
		\[
		C_K|\phi_z|\big(|F_\psi|+\sqrt z|F_v|+z^{3/2}|F_b|\big)
		\le C_K
		\]
		by Lemma~\ref{lem:box-map} with a larger cutoff and the embeddings.
		There is no derivative on $h$ in the energy itself, hence no
		$[D,\phi]F$ term here. For the high-order background estimate the
		corresponding commutator is
		$\sum_{0<\lambda\le\beta}\binom{\beta}{\lambda}
		(\partial^\lambda\phi)\partial^{\beta-\lambda}F$,
		as estimated in Lemma~\ref{lem:box-energy}.
		In the interior $\Phi=\phi(x)$ and there is no derivative of the
		base state in the matrix. Outside $\supp\phi$ the inviscid
		direction is zero. Thus the inviscid contribution is at most
		$C_K e_U(h)$, and the forcing is at most
		$C_K\sqrt{e_U(h)}\|f\|_{X^0}$.
		Indeed the pairing is the ordinary $L^2$ pairing of
		$\mathbf Q^{1/2}h$ with
		$(\mathbf Q^{-1/2}S\mathbf Q^{-1/2})\mathbf Q^{1/2}f$.
		This also gives convergence of the integrated pairings under
		$L^1_t X^0$ approximation of the force.
		
		\emph{Viscous variation.}
		Along the actual solution the additional terms in the energy derivative
		are
		\[
		\delta\int h^T S Ph+
		\tfrac{\delta}{2}\int h^T S'[PU]h .
		\]
		The computation of \eqref{eq:box-viscous} applies with normal
		count zero and the good matrix on $h$ itself. Retaining the
		coercive part and using \eqref{eq:weight-comm} and
		\eqref{eq:visc-constant}, the diffusion commutator is bounded by
		$C_K\delta e_U(h)^{1/2}\mathfrak d(h)^{1/2}$.
		This includes derivatives of $\chi$ in the transition region,
		where $\phi$ vanishes. Outside the blend the diagonal form
		gives pure dissipation. The matrix variation is bounded by
		$C_K\delta(K+D_N(U)^{1/2})e_U(h)$ by \eqref{eq:diss-graph-H}.
		Young's inequality gives \eqref{eq:forced-box-master}, namely
		\[
		\frac{\mathrm d}{\mathrm dt}e_U(h)+c_K\delta\,\mathfrak d(h)
		\le a(t)e_U(h)+C_K\sqrt{e_U(h)}\|f\|_{X^0},
		\qquad a(t)=C_K(1+\delta D_N(U)^{1/2}).
		\]
		The $L^1$ norm of $a$ is bounded uniformly by \eqref{eq:visc-low}
		(with the viscous part zero at $\delta=0$). Integrate first for
		$\sqrt{e_U(h)+\epsilon}$ and let $\epsilon\downarrow0$ to obtain
		\eqref{eq:box-lin}. Integrating the full inequality again and
		using \eqref{eq:diss-graph-H} gives, for $\delta>0$,
		\begin{equation}\label{eq:lin-diss-H}
			\sqrt\delta\,\|h\|_{L^2(0,t;X^1)}
			\le C_K\left(\|h(0)\|_{X^0}+\int_0^t\|f(a)\|_{X^0}\dd a\right).
		\end{equation}
	\end{proof}
	
	\begin{lemma}[Stability in the data and viscosity]\label{lem:box-stability}
		Let the segment between two smooth data $U_0,\widetilde U_0$
		satisfy the bounds and margins of Proposition~\ref{prop:box-flow}.
		For any $\delta,\widetilde\delta\in[0,1]$ the corresponding
		solutions $U,\widetilde U$ satisfy
		\begin{equation}\label{eq:box-stability}
			\sup_{[0,T]}\|U-\widetilde U\|_{X^0}
			\le C\big(\|U_0-\widetilde U_0\|_{X^0}+|\delta-\widetilde\delta|\big)
		\end{equation}
		with only the low parameter dependence of that proposition.
		For equal viscosities $\delta=\widetilde\delta>0$ one also has
		\begin{equation}\label{eq:stab-diss-H}
			\sqrt\delta\,\|U-\widetilde U\|_{L^2(0,T;X^1)}
			\le C\|U_0-\widetilde U_0\|_{X^0}.
		\end{equation}
	\end{lemma}
	\begin{proof}
		We apply Lemma~\ref{lem:forced-box} with the first solution as
		background. Its bounds hold uniformly by
		Proposition~\ref{prop:box-flow}.
		For smooth solutions at viscosities $\delta,\widetilde\delta$
		write $h=\widetilde U-U$ and $\Delta=|\widetilde\delta-\delta|$.
		The forcing in this equation is
		\[
		f=(\widetilde\delta-\delta)P\widetilde U+f_2,\qquad
		f_2=\phi\big(F(\widetilde U)-F(U)-F'(U)h\big).
		\]
		The first term has $X^0$ norm at most $C_K\Delta$, since $N\ge2$.
		For the second we use
		\begin{equation}\label{eq:quadratic-box}
			\|f_2\|_{X^0}\le C_K\|h\|_{X^N}^2
			\le C_K\|h\|_{X^{3N}}^{2/3}\|h\|_{X^0}^{4/3}.
		\end{equation}
		For the first inequality, at each $z>0$ use the variables
		\[
		\nabla_y\psi,\quad v,\quad \sqrt z\,\nabla_y v,\quad
		\sqrt z\,b,\quad z^{3/2}\nabla_y b .
		\]
		On the segment of the two profiles their sizes are bounded by
		$C_K$ and their increments by $C\|h\|_{X^N}$. Upon multiplying
		the components of $F$ by $1,\sqrt z,z^{3/2}$, respectively,
		\eqref{eq:box-F} is a smooth function of these variables with
		uniformly bounded second derivatives on this range. Here $zW$
		has a remaining factor $\sqrt z$, and the powers in $z^2 b\,Lb$
		and $zbbn$ absorb all negative powers from the scaled variables.
		The extended reciprocal has bounded derivatives. Taylor's formula
		and integrability of $z^{m-1}$ on the support give the bound.
		The Cartesian argument uses ordinary first derivatives. The second
		inequality is spectral interpolation.
		
		With $H_*=1+\sup_{[0,T]}(\|U\|_{X^{3N}}+
		\|\widetilde U\|_{X^{3N}})$, set $Y(t)=\sup_{a\le t}\|h(a)\|_{X^0}$
		and $\eta=\|h(0)\|_{X^0}+\Delta$. We have
		\[
		Y(t)\le C_0\eta+C_K H_*^{2/3}Y(t)^{4/3},\qquad C_0\ge1 .
		\]
		For $\eta=0$ continuity excludes all sufficiently small positive
		values of $Y$, proving uniqueness. For $\eta>0$ a first crossing of
		$2C_0\eta$ is impossible if
		$C_K H_*^{2/3}(2C_0\eta)^{1/3}<1/2$.
		
		Subdivide the segment in the product of initial data and viscosity
		into equal pieces. Proposition~\ref{prop:box-flow} constructs
		solutions at every division point with a common bound on $H_*$
		depending on the higher norms of the two smooth endpoints.
		In detail, let $\overline H$ bound $H_*$ for any two division
		points by \eqref{eq:box-tame} at $3N$. For $\eta>0$ choose an
		integer $P_0$ so large that
		\[
		(1+C_K)\overline H^{2/3}(2C_0\eta/P_0)^{1/3}<1/2 .
		\]
		Each of the $P_0$ equal pieces has increment $\eta/P_0$.
		The same choice suffices for the dissipative estimate with equal positive viscosities.
		Only the number of pieces uses the order-$3N$ norms.
		The sum of the initial distances plus the sum of the viscosity
		increments is exactly $\eta$. Summation gives
		\eqref{eq:box-stability} with constant $2C_0$, independent of the
		mesh. For equal positive viscosities put $\eta_i$ equal to the
		initial distance on piece $i$ and use the same mesh, refined so
		that $H_*^{2/3}(2C_0\eta_i)^{1/3}\le1$ on every piece.
		By \eqref{eq:quadratic-box} and $Y_i(T)\le2C_0\eta_i$ the
		integrated remainder on that piece is at most $C_K\eta_i$.
		Use \eqref{eq:lin-diss-H} and the triangle inequality in
		$L^2_t X^1$ before summing $\eta_i$ to get \eqref{eq:stab-diss-H}.
	\end{proof}
	
	\section{Strong convergence, local well-posedness and continuation}\label{sec:envelopes}
	
	\subsection{Strong convergence and a modulus on a fixed box}
	Let $\Lambda=(1-P)^{1/2}$ on the direct sum $X^0$.
	Use its spectral projections $\Pi_j$ on $[2^j,2^{j+1})$,
	$j\ge0$, and set $S_k=\sum_{j=0}^k\Pi_j$. Since $\Lambda\ge1$,
	Lemma~\ref{lem:spectral-equiv} gives, for all the orders used below,
	\begin{equation}\label{eq:graph-blocks}
		\|f\|_{X^s}^2\asymp_s\sum_{j\ge0}2^{2sj}\|\Pi_j f\|_{X^0}^2 .
	\end{equation}
	The components may have different spectral measures. We only use
	orthogonality in the direct sum. For an extended initial profile $f$
	define the frequency envelopes and tails
	\begin{align}
		a_j(f)&=2^{Nj}\|\Pi_j f\|_{X^0},\qquad
		c_k(f)=2^{-k}+\sum_{j\ge0}2^{-|k-j|}a_j(f),\notag\\
		\tau_k(f)&=\left(\sum_{j\ge k}c_j(f)^2\right)^{1/2}.
		\label{eq:envelope-def}
	\end{align}
	Write $a_j,c_j$ when $f$ is understood. Convolution with
	$2^{-|j|}$ gives $\|c\|_{\ell^2}\lesssim1+\|f\|_{X^N}$.
	In particular $c_{k+1}\le2c_k$ and
	\begin{align}
		1+\|S_k f\|_{X^{N+1}}&\lesssim
		1+\sum_{j\le k}2^j a_j\lesssim 2^k c_k,\notag\\
		\|(S_{k+1}-S_k)f\|_{X^0}&=2^{-N(k+1)}a_{k+1}
		\lesssim 2^{-Nk}c_k,\notag\\
		\|(1-S_k)f\|_{X^{N-1}}&\lesssim 2^{-k}\|f\|_{X^N}.
		\label{eq:truncation-D}
	\end{align}
	
	\emph{Uniform construction parameters.}
	Write $M\ge1$ for a common bound on the extended $X^N$ data
	and $\sigma_b>0$ for the slack in the pointwise bounds defining
	the working range. Enlarge that range inside the positive
	interval for $J$ or interior $r$ before measuring the slack.
	Let $C_b$ dominate the embedding and truncation constants in
	the corresponding pointwise error and the time increment
	constant after embedding \eqref{eq:visc-time}. The latter can
	be chosen using the enlarged range and the uniform bound
	$\|S_k f\|_{X^N}\le C_N M$. Choose $k_0$ and then $T$ so that
	\begin{equation}\label{eq:uniform-box-choice}
		C_b M2^{-k_0}<\sigma_b/4,\qquad
		C_b(T+\sqrt T)<\sigma_b/4,\qquad T\le1 .
	\end{equation}
	Also impose the energy bootstrap time of
	Proposition~\ref{prop:box-flow}. This works simultaneously
	for all $k\ge k_0$ and $0\le\delta\le1$. Convex combinations
	preserve the pointwise interval bounds. These choices use only
	$M,m,N$, the geometric parameters and the cutoffs.
	\begin{proposition}[Uniform tails and dependence on the data]\label{prop:box-continuity}
		Fix a bounded set in $X^N$ with common initial margins on the
		working box. Let $U^k(f)$ solve the inviscid localized equation
		with data $S_k f$. For $k\ge k_0$ the solutions exist on one
		interval $[0,T]$ and converge in $C_tX^N$ to a solution $U(f)$.
		For two such data $f,g$ with the same margins on their segment,
		\begin{align}
			\|U(f)-U(g)\|_{C_tX^0}
			&\le C\|f-g\|_{X^0},\label{eq:box-rough-low}\\
			\|U(f)-U(g)\|_{C_tX^N}
			&\le C\left(\tau_k(f)+\tau_k(g)
			+\big(2^{Nk}\|f-g\|_{X^0}\big)^{1/(N+1)}\right).
			\label{eq:box-modulus}
		\end{align}
		Here $k_0,T,C$ use only the order-$N$ bounds, the fixed parameters
		and the margins. The tails tend to zero uniformly on compact
		sets of data in $X^N$.
	\end{proposition}
	\begin{proof}
		The truncations belong to every graph domain. Since $N-1>m+3$, the last bound in
		\eqref{eq:truncation-D} ensures a common range for the slopes
		and the interior lower bound. These bounds persist on their
		convex combinations by convexity of the interval constraints
		on $J$ and $r$. Proposition~\ref{prop:box-flow} thus applies
		with $k_0,T$ independent of the higher norms.
		
		Set $U^k=U^k(f)$, $\Delta^k=U^{k+1}-U^k$. The first two bounds
		of \eqref{eq:truncation-D}, together with \eqref{eq:box-stability}
		and \eqref{eq:box-tame}, give
		\begin{equation}\label{eq:box-endpoints}
			\|\Delta^k\|_{C_t X^0}\lesssim 2^{-Nk}c_k,\qquad
			\|\Delta^k\|_{C_t X^{N+1}}\lesssim 2^k c_k .
		\end{equation}
		For $\ell\le k$ use the first estimate, and for $\ell>k$ use
		the second. With $K_j=2^{Nj}$ for $j\le0$, $K_j=2^{-j}$ for
		$j>0$, this yields
		\[
		2^{N\ell}\|\Pi_\ell\Delta^k\|_{C_t X^0}
		\lesssim K_{\ell-k}c_k .
		\]
		For $p>k$ sum the increments first in each output band and use
		\eqref{eq:graph-blocks} to get
		\begin{align*}
			\|U^p-U^k\|_{C_tX^N}
			&\lesssim
			\left(\sum_{\ell\ge0}
			\left(\sum_{j=k}^{p-1}2^{N\ell}\|\Pi_\ell\Delta^j\|_{C_t X^0}
			\right)^2\right)^{1/2}\\
			&\lesssim\|K*(\mathbf1_{[k,p)}c)\|_{\ell^2(\mathbb Z)}
			\le\|K\|_{\ell^1(\mathbb Z)}\tau_k(f).
		\end{align*}
		We extended the sequences by zero at negative indices where
		appropriate. The first line uses the supremum of a sum of squares
		bounded by the sum of the suprema, only in this direction. Hence
		\begin{equation}\label{eq:box-tail}
			\sup_{p>k}\|U^p-U^k\|_{C_t X^N}\lesssim\tau_k(f).
		\end{equation}
		Completeness gives a limit $U=U(f)$. Lemma~\ref{lem:box-map}
		gives convergence of the time derivatives in $C_t X^{N-1}$.
		Passing to the integral equation yields
		$U\in C_t X^N\cap C_t^1 X^{N-1}$ with $U(0)=f$.
		
		Apply \eqref{eq:box-stability} to the two solutions at the same
		$k$, using $\|S_k(f-g)\|_{X^0}\le\|f-g\|_{X^0}$.
		Letting $k\to\infty$ proves \eqref{eq:box-rough-low}.
		At fixed $k$ their $X^{N+1}$ norms are bounded by $C2^k$.
		Interpolation between orders zero and $N+1$ gives the last term of
		\eqref{eq:box-modulus}. The other terms follow from
		\eqref{eq:box-tail} by comparison with each limit.
		
		Finally, the reverse triangle inequality in each band and convolution
		give
		\[
		\|c(f)-c(g)\|_{\ell^2}
		\lesssim\|a(f)-a(g)\|_{\ell^2}\lesssim\|f-g\|_{X^N}.
		\]
		A finite net proves uniform tail decay on compact sets. In particular,
		a convergent sequence together with its limit is compact. First fix
		a common $k$ to control both tails, then let the data converge in
		\eqref{eq:box-modulus}.
	\end{proof}
	
	Below we write $U^k=U^k(U_0)$ and $U=U(U_0)$ for the initial
	profile $U_0$, and $c_j=c_j(U_0)$.
	
	\subsection{Independent removal of viscosity and data truncation}
	\label{subsec:joint-limit}
	We remove both regularizations on the fixed box while retaining
	the integrated dissipation.
	
	\begin{proposition}[Simultaneous approximation on a fixed box]\label{prop:diagonal}
		Assume the hypotheses of Proposition~\ref{prop:box-continuity}.
		Let $U^{k,\delta}$ solve \eqref{eq:box-evolution} with data
		$S_k U_0$, $k\ge k_0$, and $0\le\delta\le1$. These solutions
		exist on the common interval. With $U^k=U^{k,0}$, for every
		$k_0\le j\le k$,
		\begin{align}
			\|U^{k,\delta}-U^k\|_{C_t X^0}
			&\le C\delta ,\label{eq:visc-rate-zero}\\
			\|U^{k,\delta}-U\|_{C_t X^N}
			&\le C\left(\tau_j(U_0)+
			(2^{Nj}\delta)^{1/(N+1)}\right).
			\label{eq:visc-rate-N}
		\end{align}
		Consequently $U^{k,\delta}\to U$ in $C_t X^N$ as $k\to\infty$
		and $\delta\downarrow0$ independently. Convergence is uniform
		on compact sets of admissible extended data with common margins.
		The time derivatives converge in $L^2(0,T;X^{N-1})$ and in
		$C([0,T];X^{N-2})$ in the same joint limit.
		In addition, for $0<\delta\le1$ and $k_0\le j\le k$,
		\begin{equation}\label{eq:vanish-diss-H}
			\sqrt\delta\,\|U^{k,\delta}\|_{L^2_t X^{N+1}}
			\le C\left(\tau_j(U_0)+\sqrt\delta\,2^j c_j\right).
		\end{equation}
		In particular $\delta\int_0^T D_N(U^{k,\delta})\dd t\to0$
		in the joint limit, uniformly on the same compact sets.
	\end{proposition}
	\begin{proof}
		Proposition~\ref{prop:box-flow} and Lemma~\ref{lem:box-stability}
		give the common time and \eqref{eq:visc-rate-zero}. At any fixed
		viscosity apply \eqref{eq:box-stability} to adjacent truncations.
		Their segment satisfies the margins by \eqref{eq:truncation-D}
		after increasing $k_0$ if necessary. Together with
		\eqref{eq:box-tame} at $N+1$, this gives
		\[
		\|U^{\ell+1,\delta}-U^{\ell,\delta}\|_{C_t X^0}
		\lesssim 2^{-N\ell}c_\ell,\qquad
		\|U^{\ell+1,\delta}-U^{\ell,\delta}\|_{C_t X^{N+1}}
		\lesssim 2^\ell c_\ell .
		\]
		The output-band summation proving \eqref{eq:box-tail} yields
		\begin{equation}\label{eq:uniform-tail-H}
			\sup_{0\le\delta\le1}\sup_{k\ge j}
			\|U^{k,\delta}-U^{j,\delta}\|_{C_t X^N}\lesssim\tau_j(U_0).
		\end{equation}
		Compare $U^{k,\delta}$ to $U^{j,\delta}$, then to $U^{j,0}$,
		and finally to $U$. For the middle difference interpolate
		\eqref{eq:visc-rate-zero} at $j$ with the $C2^jc_j$ bound in
		$C_t X^{N+1}$. The inviscid tail handles the last difference, giving
		\begin{equation}\label{eq:fine-rate-H}
			\|U^{k,\delta}-U\|_{C_t X^N}
			\le C\left(\tau_j(U_0)+\delta^{1/(N+1)}
			(2^jc_j)^{N/(N+1)}\right).
		\end{equation}
		This implies \eqref{eq:visc-rate-N} since $c_j$ is bounded.
		Fix $\epsilon>0$ and a compact set $\mathcal K$
		of admissible data with the common bounds. A single datum is
		included by taking a singleton. Increase $C\ge1$ to dominate
		the constants of \eqref{eq:visc-rate-N} and
		\eqref{eq:vanish-diss-H} and choose $C_c\ge1$ bounding all
		$c_j(f)$ on this set. By Proposition~\ref{prop:box-continuity}
		choose $j\ge k_0$ with $C\sup_{f\in\mathcal K}\tau_j(f)<\epsilon/2$.
		Then for all $k\ge j$ it suffices to impose
		\begin{equation}\label{eq:joint-accuracy}
			0<\delta\le\min\left\{1,\,
			2^{-Nj}\left(\frac{\epsilon}{2C}\right)^{N+1},\,
			2^{-2j}\left(\frac{\epsilon}{2CC_c}\right)^2\right\}.
		\end{equation}
		The second entry controls the remaining term of
		\eqref{eq:visc-rate-N}, and the third controls the low-frequency
		term in the proof of \eqref{eq:vanish-diss-H}. Both errors
		are then below $\epsilon$. The bound on $\delta$ is independent
		of $k$ once $j$ is fixed. A bounded set suffices for
		\eqref{eq:uniform-box-choice}. Uniform accuracy here uses the
		additional uniform decay of the tails.
		
		\emph{Integrated dissipation.}
		Fix $\delta>0$ and put $h_\ell=U^{\ell+1,\delta}-U^{\ell,\delta}$.
		By \eqref{eq:stab-diss-H}, and then by \eqref{eq:box-tame} at
		$N+1$ with \eqref{eq:diss-graph-H}, we have
		\[
		\sqrt\delta\,\|h_\ell\|_{L^2_t X^1}\lesssim 2^{-N\ell}c_\ell,
		\qquad
		\sqrt\delta\,\|h_\ell\|_{L^2_t X^{N+2}}\lesssim 2^\ell c_\ell .
		\]
		For output band $p\le\ell$, multiply the first bound by $2^{Np}$.
		For $p>\ell$ use the second with $2^{-p}$. Thus
		\[
		2^{(N+1)p}\sqrt\delta\,\|\Pi_p h_\ell\|_{L^2_t X^0}
		\lesssim K_{p-\ell}c_\ell
		\]
		with the same summable sequence as in the proof of
		\eqref{eq:box-tail}. Integrate \eqref{eq:graph-blocks} in time,
		use the triangle inequality within each band, and sum the squares
		over $p$. Young's inequality for sequences gives
		\begin{equation}\label{eq:diss-tail-H}
			\sqrt\delta\,\|U^{k,\delta}-U^{j,\delta}\|_{L^2_t X^{N+1}}
			\le C\|K\|_{\ell^1}\tau_j(U_0).
		\end{equation}
		The remaining profile $U^{j,\delta}$ is bounded by
		$C\sqrt{\delta T}\,2^j c_j$ by the supremum bound at order $N+1$.
		This proves \eqref{eq:vanish-diss-H}. Fixing $j$ before imposing \eqref{eq:joint-accuracy}
		and using \eqref{eq:diss-graph-H} proves the asserted vanishing.
		
		For the time derivative the only additional term is the viscous
		forcing. From the spectral bound for $P$ and \eqref{eq:box-tame}
		at $N$,
		\begin{equation}\label{eq:forcing-small-F}
			\|\delta P U^{k,\delta}\|_{L^2_t X^{N-1}}\lesssim\sqrt\delta,
			\qquad
			\|\delta P U^{k,\delta}\|_{C_t X^{N-2}}\lesssim\delta .
		\end{equation}
		The first estimate follows from \eqref{eq:box-tame} at $N$
		and \eqref{eq:diss-graph-H}. Its right side improves
		to $o(\sqrt\delta)$ in the joint limit, by
		\eqref{eq:vanish-diss-H} and $P:X^{N+1}\to X^{N-1}$.
		The second uses $P:X^N\to X^{N-2}$. The inviscid part converges
		in $C_t X^{N-1}$ by Lemma~\ref{lem:box-map}.
	\end{proof}
	
	\begin{corollary}[Viscous flow for untruncated data]\label{cor:rough-visc-H}
		On the same interval the solutions extend to data $f$ of order
		$N$ for every $0\le\delta\le1$. Write $U^\delta(f)$ for this
		extension. The map $(f,\delta)\mapsto U^\delta(f)$ is continuous
		into $C_tX^N$ on sets with the common bounds and margins used in this subsection.
		For $\delta>0$ this is the mild solution and belongs to
		$L^2_t X^{N+1}$. Estimates \eqref{eq:fine-rate-H} and
		\eqref{eq:vanish-diss-H} hold with $U^{k,\delta}$ replaced by
		$U^\delta(f)$ for every $j\ge k_0$, with $U=U^0(f)$.
	\end{corollary}
	\begin{proof}
		Equations \eqref{eq:uniform-tail-H} and \eqref{eq:diss-tail-H}
		give the limits in the indicated spaces by completeness.
		Pass to the mild equation at fixed positive viscosity by
		Lemma~\ref{lem:box-map} and the integrable semigroup bound
		in Section~\ref{sec:existence}. The contraction argument gives
		uniqueness there. At zero viscosity the extension is the inviscid limit in
		Proposition~\ref{prop:box-continuity}. The continuity proved here
		identifies the extension from smooth data uniquely. For fixed $j$ and viscosities $\delta,\widetilde\delta\in[0,1]$, comparison
		of the two truncated flows by \eqref{eq:box-stability} and
		interpolation with the $C2^j$ bound at order $N+1$ give
		\[
		\|U^\delta(f)-U^{\widetilde\delta}(g)\|_{C_tX^N}
		\le C\left(\tau_j(f)+\tau_j(g)+
		\left[2^{Nj}(\|f-g\|_{X^0}+|\delta-\widetilde\delta|)\right]^{1/(N+1)}
		\right)
		\]
		whenever the segment has common margins. These hold locally
		by the interval conditions on $J$ or $r$. Convergence of a
		sequence of data in $X^N$ gives a compact set after adjoining
		its limit, so the tails can be made small before fixing the
		parameter accuracy. The remaining estimates pass to the limit
		at each fixed $j$.
	\end{proof}
	
	\emph{Continuity at a fixed datum.}
	For Corollary~\ref{cor:rough-visc-H} one may also choose the comparison
	band using only the limiting datum $f$. Indeed
	$|\tau_j(g)-\tau_j(f)|\le C_1\|g-f\|_{X^N}$ by the reverse
	triangle inequality and the envelope estimate. Put
	$d=\|g-f\|_{X^0}+|\delta-\widetilde\delta|$. For a common
	constant $C$ in the corollary, first choose $j\ge k_0$ with
	$2C\tau_j(f)<\epsilon/3$. In the neighborhood with common
	margins require
	\[
	CC_1\|g-f\|_{X^N}<\epsilon/3,\qquad
	d<2^{-Nj}(\epsilon/(3C))^{N+1}.
	\]
	The resulting $C_tX^N$ difference is less than $\epsilon$.
	The construction interval is unchanged.
	\subsection{Physical overlaps and the divergence constraint}\label{subsec:physical-I}
	
	\begin{proposition}[Local identification in physical space]
		\label{prop:local-id}
		Let $K$ be a compact subset of two fixed physical neighborhoods
		$O_1,O_2$. Suppose the closed $2R$-neighborhood of $K$ lies in
		$O_1\cap O_2$, where $R>0$. For a start time $s\ge0$ and a time $T_b>0$ specified in the proof, on $[s,s+T_b]$ each description
		is either entirely fluid or the fluid side of a single moving
		graph in a fixed orthonormal frame. In a graph description assume
		the chart and its reflection cover the neighborhood with margins.
		Use the regularity of Section~\ref{sec:uniqueness} locally, with
		uniform chart bounds, the kinematic condition and \eqref{eq:gp-sys}
		on the positive sets. Assume that at $s$ the positive sets agree
		in $O_1\cap O_2$ and that the physical fields agree there in the
		fluid. The frames may differ and neither field need be solenoidal.
		
		Let $d_c>0$ be a common collar width for the single-graph estimates
		on the closed $R$-neighborhood of $K$. Take $L\ge1$ bounding
		the absolute graph height speeds in their respective frames and
		$V\ge1$ bounding the local flux speed in \eqref{eq:cone-bounds}.
		Then for
		\begin{equation}\label{eq:local-id-time}
			0\le t-s\le T_{\rm id}:=
			\min\left\{T_b,\frac{R}{4L},\frac{d_c}{4L},\frac{R}{2V}\right\}
		\end{equation}
		the positive sets coincide on $\bigcup_{x\in K}B_{R/2}(x)$
		and the fields coincide there on their common fluid side.
		If both descriptions are interior, the two restrictions involving
		$L$ may be omitted.
	\end{proposition}
	\begin{proof}
		Fix $x\in K$. For $y\in B_R(x)$ in an excess at time $a\in[s,t]$,
		at least one graph has changed the status of $y$ since $s$.
		In that frame the point $p$ on the initial graph over the
		projection of $y$ satisfies $|p-y|\le L(a-s)\le R/4$.
		It lies strictly inside both neighborhoods. Equality of the initial
		open sets there gives equality of their relative boundaries at $p$.
		In particular such an excess is impossible if one description
		is entirely fluid. Otherwise move $p$ along the vertical of the
		other frame to its graph at $a$. The displacement is at most
		$L(a-s)$, and both segments stay in $B_{2R}(x)$. The graph that
		changed status is itself within $L(a-s)$ of $y$.
		Thus the distance to either current graph is at most
		$2L(a-s)\le d_c/2$. This verifies the exterior hypothesis
		throughout the comparison ball, independently of the angle
		between the frames.
		
		Express both vector fields in the same Cartesian frame. Use the
		directed density and flux of \eqref{eq:dR-exact}, with the
		reference reflection \eqref{eq:phys-reflection} of weight one.
		The source coefficient in \eqref{eq:cone-bounds} is integrable
		by \eqref{eq:div-defect-I}. The initial integral on $B_R(x)$
		vanishes, including the part exterior to both fluids. Applying
		\eqref{eq:local-ball-F} with constant speed $V$ gives zero
		integral on $B_{R-V(t-s)}(x)$, which contains $B_{R/2}(x)$.
		The potential is strictly positive on either open excess.
		The graph property rules out a discrepancy only on a face,
		since every neighborhood of a face point contains an open
		exterior portion. Equality of $\rho,v,B$ follows in the common
		fluid by continuity, and there $r>0$ also determines $b$ from $B$.
	\end{proof}
	\begin{proof}[Construction and uniqueness in Theorem~\ref{thm:lwp}]
		Construct the inviscid limit for each extended initial profile.
		On the intermediate boxes invert the graphs, using the positive
		lower bound of $J$. There $\phi=1$, so the resulting fields
		solve \eqref{eq:gp-sys}.
		The order-$N$ embeddings applied to smooth inviscid truncations
		give uniform convergence on closed subboxes of the heights,
		the velocities and their first spatial derivatives, as well as
		of $b$ and $z\nabla_y b$. For the last weighted expression
		the normal derivative bound uses $N>m+4$. Its trace is zero,
		as follows by uniform approximation. The equation for $\psi$
		at $z=0$ gives the kinematic condition. The term
		$|M|\le C(\mathcal A)\sqrt r\,\mathcal B$ extends by zero to
		the face. Thus $r,v$ have continuous first space-time derivatives
		up to the face by the inverse formula and the first two physical
		equations. The induction equation is classical inside. The
		weighted bound on $\nabla B$ and the vanishing trace of $B$
		justify the local distributional calculation of \eqref{eq:dR-exact}
		as in Section~\ref{sec:uniqueness}.
		
		We now choose the physical neighborhoods before identifying the
		limits. At time zero choose bounded open physical cores $C_i$ with
		$\overline C_i\subset O_i$, the latter lying with margins in
		the intermediate chart images enlarged by reflection at a face.
		Use interior cores only within the positive interior boxes.
		The $C_i$ cover $\overline\Omega_0$. To obtain quantitative
		margins, start from the reduced covering boxes of the atlas.
		Their images have a buffer at the artificial sides by the inverse
		Lipschitz bound. At the face use \eqref{eq:1st-reflect}, for which
		$J_{\widetilde\psi}(-z)=J_\psi(z)$. The one-sheet margin permits
		a uniform exterior thickening. Taking successively two smaller
		fractions of these buffers gives $O_i,C_i$ and numbers
		$\mu,\sigma>0$ such that
		\[
		\dist(\overline C_i,O_i^c)\ge\mu,\qquad
		\dist\big(\overline\Omega_0,(\bigcup_i C_i)^c\big)\ge\sigma .
		\]
		The neighborhoods may be chosen afresh at each initial time
		with the same lower bounds for a uniform atlas.
		
		Let $T_{\rm box}$ be the minimum construction time for the finite
		list of boxes. The order-$N$ bounds and Lemma~\ref{lem:box-map}
		bound $\psi_t$ uniformly by embedding at order $N-1$.
		Choose $L\ge1$ bounding this speed and that of the reflected
		height (at most three times the original bound).
		Let $\mu_b>0$ be a lower bound for the unused physical buffer
		between $\overline O_i$ and the artificial sides of the initial
		extended images. For
		\[
		T_b=\min\{T_{\rm box},\mu_b/(2L),\sigma/(2L)\}
		\]
		the fixed neighborhoods stay inside those images, since the
		horizontal coordinates are fixed and the vertical endpoints
		move by at most $LT_b$. Interior boxes are fixed.
		The retained margins and transversality give a common $d_c$
		for the local reflections. The bounds on $\mathcal A$ and
		$\|v\|_\infty$, with the reflection formula for $u$, give
		a common $V$ in \eqref{eq:cone-bounds}. Set $R=\mu/4$.
		
		For each nonempty $K=\overline C_i\cap\overline C_j$ apply
		Proposition~\ref{prop:local-id}. The initial values on the
		intermediate boxes are the restrictions of the same physical
		datum because the initial cutoffs are one there and the
		truncations converge to that datum. The proposition applies
		to the limits, without any compatibility of the truncated data
		on overlaps. Formula \eqref{eq:local-id-time} gives one time
		for all pairs, depending only on the atlas and order-$N$
		bounds. Intersect this interval with the nondegeneracy time reduction
		in the next paragraph.
		
		The positive sets therefore define $\Omega_t$ on $\bigcup_i C_i$.
		Any newly positive point of a core was within $Lt$ of an initial
		face, by the vertical displacement estimate. Thus every point
		of the fluid remains at distance at least $\sigma/2$ from the
		complement of the union.
		Thus the only moving boundary is the collection of zero graphs.
		The initial nondegeneracy persists after a common time
		reduction. By \eqref{eq:box-map},
		$\|\psi(t)-\psi(0)\|_{\Hs^{N-1}_{m-1}}\le Ct$ on each subbox.
		Since $n=(\bpd\psi,-1)/J$, the change in the pulled-back
		gradient of $r$ is at most $Ct$ in supremum norm. Thus the
		initial boundary lower bound $c_0$ gives $c_0/2$ at time $t$.
		In particular an initial vertical lower bound $c_0/2$ stays
		above $c_0/4$, as required for charts with the reduced vacuum
		constant. The local
		$C_t X^N$ bounds give the state bound by summing over the finite
		cover. The additive constant in \eqref{eq:box-tame} can be absorbed
		using the initial lower bound on $J$ on a core of fixed size.
		The physical solution has continuous order-$N$ profiles on the
		cores by Proposition~\ref{prop:box-continuity}.
		
		For two nearby physical data the graph gap condition in
		Section~\ref{subsec:two-state} persists on a common short interval
		by the bounds for graph speed, the initial margins and the uniform
		collar widths. The change in the graph slopes is controlled by
		the order-$N-1$ time derivative bound. Thus the resulting physical
		solutions satisfy Corollary~\ref{cor:two-stability}, independently
		of the smooth local approximations. For any longer interval in the
		theorem on which those comparison hypotheses hold, apply that
		corollary directly to the two solutions. Once the physical divergences have been shown to vanish,
		Corollary~\ref{cor:directed-I} also applies on those intervals.
		
		Finally extend $B$ by zero. Its trace vanishes and
		$|\nabla B|\le C(\mathcal A)r^{m/2}\mathcal B$ in the fluid.
		For the order-$N$ limit these bounds are uniform in time on the
		construction interval. In particular $B$ and its spatial gradient
		extend continuously by zero, since $\alpha_0>1$ and $m>0$.
		Take a spatially Lipschitz extension of $v$ to all space by the
		collar construction and a cutoff. To verify the extension of
		\eqref{eq:ind-div-transport}, multiply $B$ by
		$\beta(r/\epsilon)$ with $\beta$ smooth, zero below one and
		one above two. In the material equation the residual is
		\[
		-\kappa(r/\epsilon)\beta'(r/\epsilon)W B.
		\]
		It tends to zero in $L^1$ since the layer has volume
		$O(\epsilon)$ and $|B|\le C r^{\alpha_0}$ here. The spatial
		divergence of the cutoff field differs from
		$\beta(r/\epsilon)\dv B$ by a term bounded by
		$C\epsilon^{\alpha_0-1}$ on that layer. The same argument at
		the initial time verifies zero initial divergence on all of
		space. Passing to the limit gives the induction equation with
		no surface term. Thus $q=\dv B$ is a bounded compactly supported
		density satisfying $\partial_t q+\dv(vq)=0$ with zero initial
		value. Here $q$ denotes the zero-extended physical divergence. For a smooth compact terminal test function transport it backward
		by standard spatial mollifications $v_{\rm app}=\eta_\epsilon * v$ (with $\supp\eta\subset B_1$). Their
		gradients have a common integrable supremum bound, so the transported
		tests have uniformly bounded gradients. The error in duality is bounded
		by a constant times
		$\|q\|_{L^\infty_tL^1_x}\|v-v_{\rm app}\|_{L^1_tL^\infty_x}
		\le \epsilon\|q\|_{L^\infty_tL^1_x}\|\nabla v\|_{L^1_tL^\infty_x}$
		and tends to zero. Since the zero extensions of $B$ and $\nabla B$
		are continuous, $q$ is continuous in time and vanishes identically. This recovers \eqref{eq:mhd-b}--\eqref{eq:L-def}.
		Proposition~\ref{prop:rel-energy} gives uniqueness in the stated
		class.
	\end{proof}
	
	\emph{Transport of the normalized physical divergence.}
	The same construction up to the constraint argument gives the
	unconstrained order-$N$ flow. For such a physical solution let
	$X(t;s,x)$ be the particle flow from time $s$ and let
	$W=\dv v$. Its Jacobian on the fluid satisfies
	\[
	J_X(t;s,x)=\exp\left(\int_s^t W(\tau,X(\tau;s,x))\dd\tau\right)>0.
	\]
	The boundary is material and $X(t;s,\cdot)$ maps $\Omega_s$
	onto $\Omega_t$. The distributional continuity equations for
	$q=\dv B$ and $\rho$, obtained by zero extension of $B$ and $\rho$
	without imposing $q(s)=0$, give
	\[
	(q,\rho)(t,X(t;s,x))=J_X(t;s,x)^{-1}(q,\rho)(s,x).
	\]
	The push-forward of each initial density satisfies
	its continuity equation by testing against functions composed
	with the flow. The backward-test argument used for $q$ above identifies it with the given density. The order-$N$
	bounds and the kinematic condition justify the flow and its
	Jacobian on each compact time interval. Define
	\[
	\mathscr Q=\rho^{-1/2}q
	=r\dv b+\alpha_0 b\cdot\nabla r \quad\text{in the fluid}.
	\]
	Dividing the two identities yields
	\begin{equation}\label{eq:defect-flow-J}
		\mathscr Q(t,X(t;s,x))=J_X(t;s,x)^{-1/2}\mathscr Q(s,x),
		\qquad
		\mathfrak q(t)\le
		e^{\frac12\int_s^t\|\dv v(\tau)\|_\infty\dd\tau}\mathfrak q(s),
	\end{equation}
	where $\mathfrak q=\|\mathscr Q\|_\infty$ is the norm in
	\eqref{eq:div-defect-I}. The quotient is used only for $r>0$.
	By the embeddings its boundary representative on an enthalpy
	chart is $\alpha_0 b\cdot n$ (with $n=\nabla r$), since
	$zL_i b^i$ has zero trace by smooth approximation. Thus a
	solenoidal order-$N$ state also has $b\cdot\nabla r=0$ at the
	face. For two unconstrained physical solutions at order $N$
	with common comparison boxes, write $\mathfrak q_i$ for the corresponding norm of the $i$-th state; the divergence contribution to
	the exponent in \eqref{eq:one-sided-I} consequently satisfies
	\[
	\int_s^t \mathfrak q_i(a)\dd a
	\le (t-s)\mathfrak q_i(s)
	e^{\frac12\int_s^t\|\dv v_i(a)\|_\infty\dd a}.
	\]
	In the chosen direction it is therefore enough to have
	$\mathfrak q_i(s)=0$ to eliminate this contribution throughout
	the interval; no such requirement is placed on the reference
	state $j$.
	
	\emph{Convergence on physical overlaps.}
	Fix a smaller common boundary patch of two limiting cores
	and one frame transverse to the common limiting face there.
	Take a closed product subbox $Q$ of this target chart with
	artificial margins. For $a=1,2$ let $\mathcal T_a$ express
	profiles from chart $a$ in this target frame, by the graph
	change and rotation in Section~\ref{subsec:chart-trans}.
	With independent $k_a\to\infty$, $\delta_a\to0$, one has
	\begin{equation}\label{eq:overlap-H}
		\|\mathcal T_1 U_1^{k_1,\delta_1}-
		\mathcal T_2 U_2^{k_2,\delta_2}\|_{C_t X^N(Q)}\longrightarrow0 .
	\end{equation}
	Proposition~\ref{prop:diagonal} gives convergence in each
	source chart. The local proof of Proposition~\ref{prop:strong-chart}
	applies to each sequence separately. It requires only convergence
	of the profiles and transversality of the limiting graph. Thus
	the target representations exist on $Q$ for large indices and
	both converge to the single profile just identified by
	\eqref{eq:local-ball-F}. A finite refinement in space and time
	suffices if the target uses several patches. On compact interior
	overlaps the same argument gives convergence in Cartesian $H^N$.
	
	\emph{Convergence of the constraint defect on the cores.}
	For a boundary profile $u=(\psi,v,b)$ with admissible slopes,
	define the algebraic quantity
	\[
	\mathscr Q[u](y)=z L_i^\psi b^i+\alpha_0 n_i^\psi b^i,
	\qquad
	n^\psi=\nabla r\circ(y',\psi).
	\]
	It represents $\rho^{-1/2}\dv B$ for the instantaneous
	physical fields even if the profiles do not yet solve the
	physical equations. For two such profiles $u,\widehat u$ on nested common boxes $Q_{\rm larger}\supset Q$ with a common
	order-$N$ bound $K$ and geometric margins,
	\begin{equation}\label{eq:defect-cont-J}
		\|\mathscr Q[u]-\mathscr Q[\widehat u]\|_{L^\infty(Q)}
		\le C_K\|u-\widehat u\|_{X^N(Q_{\rm larger})}.
	\end{equation}
	Here $L_i^\psi=T_i+n_i^\psi\partial_z$ with constant
	horizontal $T_i$. The slope function $n^\psi$ is Lipschitz
	on the common range of slopes and reciprocal Jacobians.
	Expanding the difference, use the supremum bounds on
	$n^\psi$, $b$, $z\nabla_y b$ and their differences. These
	are precisely furnished by Lemma~\ref{lem:embeddings} at
	$N>m+4$, including the unweighted bound on $b$.
	For an interior profile define $\mathscr Q[u]=r\dv b+
	\alpha_0 b\cdot\nabla r$ and use the ordinary embeddings.
	All these bounds concern the same representation.
	
	For a constrained limiting physical state the defect on each
	core vanishes. Thus for the extended datum $f$ of its source
	box, Proposition~\ref{prop:diagonal} gives, on the corresponding
	core and for $k_0\le j\le k$,
	\begin{equation}\label{eq:defect-rate-J}
		\|\mathscr Q[U^{k,\delta}]\|_{C_t L^\infty(Q)}
		\le C_K\left(\tau_j(f)+(2^{Nj}\delta)^{1/(N+1)}\right).
	\end{equation}
	The same argument applies to $U^\delta(f)$ without truncation by
	Corollary~\ref{cor:rough-visc-H}.
	
	There is also strong convergence of the zero-extended physical
	magnetic fields in the local $C_t C_x^1$ norm on smaller
	common physical neighborhoods. To verify it, the spatial
	gradient on the fluid is
	\[
	(\partial_i B)\circ(y',\psi)
	= z^{m/2}\big(\alpha_0 n_i^\psi b+z L_i^\psi b\big).
	\]
	Both the bracket and the profiles $b$ converge uniformly in
	their fixed boxes, by Lemma~\ref{lem:embeddings}. For any
	$\epsilon>0$ restrict first to points at depth at least
	$\epsilon$ in the limiting fluid. The inverse chart maps
	converge uniformly there, so composition gives uniform
	convergence of the fields and gradients. This uses uniform
	continuity of the limiting pulled-back functions on compact
	boxes and time intervals. On the remaining strip, including
	the excess of either approximate domain, the enthalpies on
	the corresponding positive sets are $O(\epsilon)$ for large
	indices, by the common graph margins and uniform convergence
	of the heights. The bounds for $B$ and $\partial_i B$ there are
	$C_K\epsilon^{\alpha_0}$ and $C_K\epsilon^{m/2}$, respectively.
	All zero extensions are spatially $C^1$ because these same
	quantities vanish at the face. Letting $\epsilon$ decrease
	proves the assertion.
	
	\subsection{Continuity in common representations}\label{subsec:transfer}
	
	\begin{lemma}[Local approximation in a prescribed chart]\label{lem:prescribed}
		Let an order-$N$ solution be given on a time interval, with a
		uniformly admissible choice of boxes there. Fix a time $s$ and a
		closed subbox with positive margins at the artificial sides.
		On a short time neighborhood of $s$ in this interval the solution
		on the subbox is the strong limit of smooth solutions of the
		uncut equations \eqref{eq:gp-sys} in that chart. Convergence holds
		in $C_t X^N$ and in $C_t^1 X^{N-1}$ on the subbox, with local
		product norms.
	\end{lemma}
	\begin{proof}
		Use Proposition~\ref{prop:strong-chart} at time $s$ to express
		the data on a larger box. Extend by a fixed cutoff supported on a
		still larger box. By the product rule this is a bounded linear
		operation in the order-$N$ norms. Take $\phi=1$ on a neighborhood
		of the prescribed subbox, leaving space for physical comparison
		balls. Apply Proposition~\ref{prop:box-continuity}. The approximants
		are smooth inviscid solutions on that neighborhood, in their own
		enthalpy representations. Inverting the limiting chart gives a
		physical solution with the same initial values as the given one
		throughout a larger physical neighborhood. Apply
		Proposition~\ref{prop:local-id} with $K$ the initial physical
		image of the closed subbox and $2R$ smaller than the reserved
		physical margin. Shorten the time further so that this image
		moves by less than $R/2$ in the given chart. The resulting
		identity includes the face by continuity of the graphs.
		Equality in physical space gives equality
		of the profiles by the uniqueness of the inverse graph.
		For earlier times use the invariance of \eqref{eq:gp-sys}
		under time reversal about $s$ accompanied by $v\mapsto-v$.
		The same localized construction works backward since the inviscid
		cutoff is time independent. The two approximations use the same
		truncated profiles at $s$ after undoing velocity reversal, since
		the projection commutes with that sign change. All time derivatives
		at $s$ match by the autonomous equation. At an endpoint we restrict
		to a relative neighborhood.
	\end{proof}
	
	\begin{proposition}[Dependence along a solution path]\label{prop:path-stability}
		For the solution constructed in Section~\ref{subsec:physical-I}, time continuity and continuous
		dependence hold in the sense of Definition~\ref{def:topology}.
		On every compact interval $[0,S]$ inside the lifespan of
		a given solution, sufficiently close admissible initial data have
		solutions on $[0,S]$ and these converge in $C([0,S];\mathbf H^N)$
		as the data converge. In particular the maximal forward lifespan
		is lower semicontinuous in this topology.
	\end{proposition}
	\begin{proof}
		First consider the short interval of construction. Given a
		convergent sequence of initial states, use fixed working boxes
		strictly inside a common atlas. If necessary pass to that atlas
		by Proposition~\ref{prop:strong-chart}. The extended data converge
		at order $N$ because the cutoff operators are fixed. Therefore
		the tails of \eqref{eq:envelope-def} are uniformly small on this
		sequence in each of the finitely many boxes. Apply
		\eqref{eq:box-modulus} and the uniform margins in the physical
		overlap argument. All intervals, comparison neighborhoods and
		cutoffs can be chosen in common after discarding finitely many
		indices. On the cores the profiles of the physical solutions are
		exactly the restrictions of those box limits. This gives strong
		convergence in one common covering atlas and continuous paths
		there. Proposition~\ref{prop:strong-chart} proves both assertions
		in any other comparison atlas with margins.
		
		For the longer interval, cover the reference path on $[0,S]$ by
		finitely many time neighborhoods with admissible nested boxes.
		In these finitely many descriptions the reference order-$N$
		norms are bounded and all margins have positive slack after a
		fixed reduction. For initial states sufficiently close at any
		time in one of the smaller neighborhoods, the short construction
		therefore works for a time at least $\tau>0$, with $\tau$ the
		minimum for these finitely many sets of parameters. The lower
		bound on time uses the norm bound and margins, independently of
		the tails. Choose a finite partition of $[0,S]$ of mesh smaller
		than both $\tau$ and a Lebesgue number of the time cover, so each
		piece is contained in one description. Write the partition as
		$0=s_0<\cdots<s_p=S$. Suppose convergence has been obtained
		through $s_i$. Proposition~\ref{prop:strong-chart} transfers
		the endpoint data to the next fixed boxes. The extended profiles
		there converge in $X^N$, so their sequence together with its
		limit is compact in each box. For a prescribed accuracy take the
		maximum of the finitely many comparison bands needed there, then
		take the sequence index large enough for the low norm errors
		and the margins. Proposition~\ref{prop:box-continuity} gives
		convergence through $s_{i+1}$. The common time in
		\eqref{eq:local-id-time} is included in the choice of $\tau$.
		Uniqueness identifies the restarted reference solution with the
		given path. This induction discards only finitely many indices
		and needs no common tail bound for all states in a bounded ball.
		Taking arbitrary $S$ below the maximal
		lifespan proves lower semicontinuity.
	\end{proof}
	
	\subsection{Passage to the energy inequality and continuation}\label{subsec:rough-energy}
	
	\begin{proof}[Proof of Theorem~\ref{thm:continuation}]
		\emph{A local estimate before summation.}
		Work in the fixed atlas on $[t_0,T_*)$. Index one cutoff by $a$
		and write $E_a$ for its contribution to \eqref{eq:EN-total},
		including the low orders. Choose nested boxes
		\[
		\supp\chi_a\subset Q_a^1\subset Q_a^2\subset Q_a^3
		\]
		with positive margins at the artificial sides, all within the
		corresponding atlas box. Use $Q_a^1$ large enough to contain
		$\supp\chi_a$ with a margin. For profiles $u$ on $Q_a^2$
		write $M_a(u)$ for their local order-$N$ product norm and
		$A_a(u),B_a(u)$ for $1$ plus the corresponding local terms of
		\eqref{eq:A-def}, \eqref{eq:B-def}. Include the local geometric
		bounds of \eqref{eq:Apv-def} in $A_a$. In the interior use
		Cartesian derivatives and the positive interior lower bound.
		
		For smooth profiles solving the uncut equation on $Q_a^2$ the
		calculation in Proposition~\ref{prop:smooth-propagation} gives
		\begin{equation}\label{eq:local-energy-D}
			|E_a'(t)|\le
			C(A_a(u))\big(B_a(u)+\|v\|_{L^\infty(Q_a^2)}\big)M_a(u)^2 .
		\end{equation}
		Apply the forcing and commutator bounds on $Q_a^1$ using
		the extension estimates on $Q_a^2$. Each differentiated factor
		in the energy pairing is bounded in its weighted $L^2$ space
		by $C(A_a)M_a$ by the triangular formula. Cutoff terms use
		the unrestricted local norm on the larger box. The lower bound
		on $J$ on a box of fixed size, or on $r$ in the interior,
		controls the constant terms in the local estimates.
		
		\emph{Passage to order $N$.}
		Fix $s<T_*$ in this atlas. Apply Lemma~\ref{lem:prescribed} on
		$\overline{Q_a^2}$, using the margin in $Q_a^3$. Denote the local
		approximants by $u_{a,j}$. On a common short interval about $s$
		the following convergences are uniform in time:
		\begin{align}
			M_a(u_{a,j})&\longrightarrow M_a(u),\qquad
			E_a(u_{a,j})\longrightarrow E_a(u),\notag\\
			(A_a,B_a,\|v\|_\infty)(u_{a,j})
			&\longrightarrow (A_a,B_a,\|v\|_\infty)(u).
			\label{eq:limits-D}
		\end{align}
		For the energy convergence, write each integrand as half the square
		of a bounded matrix times the vector
		\[
		z^{(k+m-1)/2}\big(D\psi,\sqrt z\,Dv,z^{3/2}Db\big)
		\]
		including the cutoff and $\sqrt J$ in the matrix. These vectors
		converge strongly in $C_tL^2$ and the matrices converge in
		$C_tL^\infty$ by the embeddings for $J,\sqrt z\,v_z$ and
		$z^{3/2}b_z+\alpha_0\sqrt z\,b$. The same argument uses the
		positive lower bound on $r$ in the interior.
		For the last line of \eqref{eq:limits-D} all physical quantities
		are pulled back to the same fixed box. In particular, with
		$L_i=T_i+n_i\partial_z$,
		\[
		L_iL_j f=T_iT_j f+n_i\partial_z T_j f+n_j T_i\partial_z f
		+n_i n_j\partial_z^2 f+(L_i n_j)f_z .
		\]
		For the last term the weights $z$ for $v$ and $z^2$ for $b$
		give products of $\sqrt z L_i n_j$ with $\sqrt z\,v_z$ or
		$z^{3/2}b_z$, respectively. Each factor converges in supremum
		norm by Lemma~\ref{lem:embeddings} and the uniform lower bound
		on $J$. The other terms use the stated embeddings directly.
		Thus the control norms can be passed to the limit locally without
		a bound on the higher norms of the approximants.
		
		Integrate \eqref{eq:local-energy-D} between any two times in this
		short interval and use \eqref{eq:limits-D}, taking $C$ to be a
		continuous increasing majorant. Only now sum over $a$. By physical
		identification of the limits,
		\[
		\sum_a M_a(u)^2\le C U_N^2\le C(A)\En^N,\qquad
		A_a(u)\le C A,\qquad B_a(u)\le C \mathcal B_* .
		\]
		Here we used \eqref{eq:coercive} for the single limiting state,
		and the same frames as in the control norms.
		By compactness of each
		closed subinterval of $[t_0,T_*)$ and subdivision we obtain
		\begin{equation}\label{eq:rough-integral}
			|\En^N(t)-\En^N(s)|\le
			\int_s^t C(A(\tau))\big(\mathcal B_*(\tau)+\|v(\tau)\|_\infty\big)
			\En^N(\tau)\dd\tau,\qquad t_0\le s\le t<T_* .
		\end{equation}
		The right-hand density is locally integrable by time continuity
		in the given atlas. This interval estimate proves local absolute
		continuity and \eqref{eq:gronwall-energy} by differentiation.
		
		\emph{Uniform bound and restart.}
		Along particle trajectories \eqref{eq:Lgp-def} gives
		\[
		\|v(t)\|_\infty\le\|v(t_0)\|_\infty+
		\int_{t_0}^t C(A(\tau))\dd\tau
		\]
		because $r^2|b||\nabla b|+r|b|^2|\nabla r|\le C(A)$.
		Trajectories cover the fluid on every compact subinterval by
		the kinematic condition and the bound on $\nabla v$.
		The coefficient in \eqref{eq:rough-integral} is therefore
		integrable up to $T_*$ under \eqref{eq:cont-cond}. Gr\"onwall's inequality gives
		\begin{equation}\label{eq:prop-integral}
			\En^N(t)\le\En^N(s)\exp\!\left(
			\int_s^t C(A(\tau))(\mathcal B_*(\tau)+\|v(\tau)\|_\infty)\dd\tau\right).
		\end{equation}
		Coercivity gives a uniform order-$N$ bound. To check the
		uniformity of the restart, extend the profiles at any
		$s\in[t_0,T_*)$ with the fixed cutoffs. Their $X^N$ norms are
		bounded by a single constant $M$ by the product rule.
		For this $M$, take the minimum slack over the fixed boxes
		after enlarging the allowed ranges inside the positive intervals.
		Equation \eqref{eq:uniform-box-choice} gives a common $k_0$
		and a common box time. At each $s$ use the physical cores
		constructed in Section~\ref{subsec:physical-I}. Their positions
		may depend on $s$, while $\mu,\mu_b,\sigma,d_c$ have uniform
		positive lower bounds by the atlas hypotheses. The new solutions
		have common order-$N$ bounds by \eqref{eq:box-tame} and strong
		convergence, so $L,V$ have uniform upper bounds. Thus
		\eqref{eq:local-id-time} gives a common positive identification
		time. Finally let $c_*>0$ be the uniform face lower bound and
		let $C_n\ge1$ bound the rate of change of the pulled-back
		enthalpy gradient in supremum norm, as in the construction of
		Theorem~\ref{thm:lwp}. Such a bound follows from
		Lemma~\ref{lem:box-map} and $N-1>m+3$. With these
		uniform choices we may take
		\[
		\tau_0=\min\{T_{\rm id},c_*/(2C_n)\}>0 .
		\]
		For each fixed $s$, the tails of the finitely many extended
		profiles tend to zero and hence the local limits exist on
		$[s,s+\tau_0]$. No supremum of those tails over $s<T_*$
		is taken. In particular this argument does not presuppose
		compactness of the terminal orbit in the top norm.
		
		Take $s$ with $T_*-s<\tau_0/2$. The restarted solution agrees
		with the original one on $[s,T_*)$ by uniqueness, applied first
		on short comparison collars and then on every compact portion
		of the overlap. Denote the restarted solution by $U_s$.
		In its own covering boxes the original profiles therefore
		converge strongly to $U_s(T_*)$ as $t\uparrow T_*$ by
		$C_t\mathbf H^N$ continuity. If a second restart time gives
		a solution through $T_*$, the two restarted solutions agree
		from the later starting time through their common interval by
		uniqueness. Hence the trace is independent of $s$.
		Proposition~\ref{prop:strong-chart} gives the same convergence
		in any transverse comparison atlas for this trace with margins.
		Using $U_s$ past $T_*$ gives the required extension.
	\end{proof}

	\medskip
	\noindent\textbf{Acknowledgments.}
	C. Hao was partially supported by the National Natural Science
	Foundation of China under Grant No.~12171460 and the CAS Project for
	Young Scientists in Basic Research under Grant No.~YSBR-031.

	\medskip
	\noindent\textbf{Disclosure Statement.}
	The author reports that there are no competing interests to declare.

	\medskip
	\noindent\textbf{Data Availability Statement.}
	Data sharing is not applicable to this article as no new datasets were generated or analyzed during the current study.
	
	\medskip
	\noindent\textbf{Disclosure on AI Use.}
	The author used AI tools to assist with checking estimates, editing the manuscript, and writing the TikZ code for figures. After using these tools, the author reviewed and edited the content as needed and takes full responsibility for the content of the article.

\end{document}